\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tikz,fancyhdr,microtype}
\definecolor{ink}{HTML}{174660}
\definecolor{sea}{HTML}{147C75}
\definecolor{gold}{HTML}{EAA347}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Klaus Jansen and Lis Pirotton},pdftitle={A tight approximation for strip packing with and without rotations}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\eps}{\varepsilon}
\newcommand{\A}{\mathcal A}
\newcommand{\V}{\mathcal V}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=1}
\allowdisplaybreaks
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\bb}{\mathcal B}

\newcommand{\ce}[1]{\left\lceil #1\right\rceil}

\title{\color{ink}\bfseries A tight $(3/2+\eps)$-approximation for\\ strip packing with and without rotations}
\author{Klaus Jansen \qquad Lis Pirotton\\[3pt]\small Department of Computer Science, Kiel University, Germany}
\date{18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study strip packing, in which a given list of rectangles must be placed in a strip of fixed width while minimizing the height. Each item may have a prescribed orientation or allow a quarter turn. We develop two deterministic constructions for an absolute approximation ratio of $3/2+\eps$. The first also gives a structural theorem: at any feasible trial height $T$, all items of chosen height at least $T/(100k)$, where $k=\lceil1/\eps\rceil$, can be packed in a number of rows depending only on $k$, together with stacks and shelf containers for the other items. The first construction runs in $f(k)L^{O(1)}$ time for binary input length $L$. The second construction improves the parameter dependence to $2^{k^{O(1)}}L^{O(1)}$ and retains the structural guarantee with at most $2^{k^{O(1)}}$ containers. It replaces the repeatedly nested choices of cutoffs by a constant number of size intervals, a dynamic program for short items, and a geometric construction that reserves a small fixed area within the approximation height. Both constructions use linear programming for aggregate assignments, followed by placement of whole rectangles. The approximation ratio matches, up to $\eps$, the known lower bound of $3/2$ for polynomial-time algorithms unless $\mathrm P=\mathrm{NP}$, both with and without rotations.
\end{abstract}
\section{Introduction}
Given a strip $[0,W]\times[0,\infty)$ and $n$ labelled rectangles, choose one allowed orientation and a lower left corner $(X_j,Y_j)$ for each rectangle $j$. For chosen physical dimensions $(u_j,v_j)$ the occupied set is
\[
 [X_j,X_j+u_j]\times[Y_j,Y_j+v_j].
\]
It must lie in the strip. Two such sets may touch along their boundaries but their interiors must be disjoint. For each label the input allows one or both orientations obtained by interchanging the sides. We minimize $\max_j(Y_j+v_j)$, with value zero for the empty input. Write $\OPT$ for the minimum on a feasible input. It exists because, below any feasible height bound, the coordinates lie in a compact box. Each pair must satisfy at least one of four closed separation inequalities. Intersecting these conditions and taking the finite union over orientations leaves a compact set on which the maximum top coordinate is continuous.

For a fixed height bound $Y$, area gives a quick necessary condition. The disjoint interiors imply that the sum of the areas of all rectangles is at most $WY$. Rotation keeps each area unchanged. Thus area divided by $W$ is a lower bound for every allowed choice of orientations.

All dimensions and $W$ are positive rationals. Let $L$ be the original binary encoding length, including the orientation rules. We count bit operations and supply the accuracy as the integer $k=\lceil1/\eps\rceil$ for $\eps>0$. Thus $1/k\le\eps$. Reading and converting a separately supplied rational accuracy costs an additional polynomial in its encoding length.

\begin{theorem}\label{main}
There is a deterministic algorithm that reports infeasibility or returns the allowed orientation and rational coordinates of every rectangle, with height at most $(3/2+\eps)\OPT$. Its running time is $f(k)L^c$ for a computable function $f$ and an absolute constant $c$.
\end{theorem}

\begin{theorem}[Improved running time]\label{r:main}
There is a deterministic algorithm with the same feasibility and approximation guarantees as Theorem~\ref{main} whose running time is $2^{k^{O(1)}}L^{O(1)}$. Both constants implicit in the exponents are absolute, independently of the input dimensions and the orientation rules.
\end{theorem}

Here $2^{k^{O(1)}}$ means a single exponential with a polynomial exponent in $k$, not necessarily $2^{O(k)}$. The polynomial is of very large degree in the present construction. In particular, the recursion for the width thresholds in Section~\ref{r:time} iterates a polynomial of degree $80$ in the preceding reciprocal threshold $D_0=2\cdot10^{12}$ times. The resulting elementary upper bound on the degree of the parameter dependence therefore involves $80^{2\cdot10^{12}}$, even before accounting for all subsequent fixed powers. Its absolute coefficients are also enormous. Thus this is a qualitative improvement from a tower of increasing height to the exponential of a fixed polynomial, not a practical implementation or a bound with a modest polynomial exponent. The explicit estimates are given in Section~\ref{r:time}. We retain the first construction and its proof as a separate route to the structural theorem; Theorem~\ref{r:structure} also establishes its container guarantee for the faster algorithm. The second construction does not call the first algorithm as a subroutine.

\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.27\linewidth}p{.31\linewidth}p{.32\linewidth}@{}}
\toprule
 & First construction & Second construction\\\midrule
Approximation ratio & $3/2+\eps$ & $3/2+\eps$\\
Running time & $f(k)L^{O(1)}$ & $2^{k^{O(1)}}L^{O(1)}$\\
Number of containers & $g(k)$ & $2^{k^{O(1)}}$\\
Size intervals & Nested cutoffs & Constant number of major intervals; fine grid processed by a dynamic program\\
Placement of rejected short items & Extra height $O(1/k)$ & Fixed small area within the repair height, plus a height reserve of $20a=2\cdot10^{-14}/k$\\
Geometry of the repair & Width transfer or exchange & Width transfer or exchange with protected intervals\\\bottomrule
\end{tabular}
\end{center}

The reason for giving two algorithms is that the simpler first proof exhibits the geometry without the additional constraints needed for the better running time. A reader interested primarily in the improvement can read Section~\ref{geometryintro}, the examples in Section~\ref{examples}, and then Part~\ref{part:fast}. All parameters in the second construction are defined afresh there.

\clearpage
\subsection{The geometric structure}\label{geometryintro}
A \emph{container} is a rectangle reserved for a group of whole input rectangles. A \emph{row} places its items side by side with their bottoms aligned. A \emph{stack} places them one above another with their left edges aligned. A \emph{shelf} is a row of height equal to its highest item. To pack several shelves, sort items by nonincreasing height and fill from the left. When the next item does not fit, close the current shelf and start a new one immediately above it with that same item. This is next-fit decreasing height (NFDH)~\cite{coffman}. A shelf container in our theorem uses this rule. We also use \emph{sequential filling} for a list of items and a list of compatible rows or stacks: insert the next item if it fits along the packing direction, and otherwise close the current container permanently and retry the same item in the next container. Stop when the list is exhausted or all containers have been tried. When items remain, each closed container has unused length strictly less than the size of the item refused there.

\begin{theorem}[Structure of a packing at a given height]\label{structure}
Fix $k\ge1$ and put $a=1/(100k)$. Suppose an instance fits in width $W$ and height $T>0$. There is a packing of height at most $(3/2+6a)T$ in at most $g(k)$ pairwise interior-disjoint containers, where $g$ is computable (an explicit tower bound is given in Section~\ref{growth}). Each container is a row, a stack or an NFDH packing. Every item whose chosen height is at least $aT$ belongs to a row. Given rational $T$, the algorithm constructs such a packing in $f_0(k)(L+\operatorname{bits}(T))^{O(1)}$ time without receiving the packing at height $T$. The parameter functions can be chosen with $f_0(k)\le f(k)$ by increasing $f$ if necessary.
\end{theorem}

\noindent
In particular, the number of rows needed for the items of height at least $aT$ is independent of $n$. The very short items inside a shelf container may use many shelves.

\step{The middle line}
Divide widths by $W$ and heights by $T$. A packing at the trial height now lies in the unit square. Call a rectangle \emph{tall} if its normalized height exceeds $1/2$. Its bottom is at most one minus its height, hence below $1/2$. Its top is at least its height, hence above $1/2$. All tall items therefore meet the horizontal middle line in their interiors. Any two overlapping in horizontal interior would overlap on that line, which is impossible.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[ink,thick] (0,0) rectangle (6,3);
\foreach \x/\y/\w/\h/\name in {0/0/1.6/2.3/1,1.9/.9/1.15/2.1/2,3.05/.25/1.3/2.5/3,4.7/0/1.3/1.85/4}{
 \draw[fill=ink!15,draw=ink] (\x,\y) rectangle ++(\w,\h);
 \node at ({\x+\w/2},{\y+.35}){$\name$};
 \draw[sea,very thick] (\x,-.18)--++(\w,0);
}
\draw[fill=gold!35,draw=ink] (4.7,1.85) rectangle (6,3);
\draw[thick,densely dashed,sea] (-.15,1.5)--(6.15,1.5);
\node[left] at (0,1.5){$1/2$};
\node[left] at (0,0){$0$};
\node[left] at (0,3){$1$};
\node[anchor=west,text width=6.2cm,align=left] at (6.6,1.5){The four blue rectangles all cross the dashed line. Their horizontal projections, shown below the square, have disjoint interiors. The gold rectangle uses the space between the top of rectangle 4 and the ceiling.};
\end{tikzpicture}
\refstepcounter{figure}\label{fig:cross}\par\smallskip
{\small\textbf{Figure~\thefigure.} A horizontal line turns the tall items into a one-dimensional width constraint.}
\end{center}

In particular, writing $w_j$ for normalized width, we obtain $\sum_{j\ {\rm tall}} w_j\le1$. The strict height inequality matters. Two rectangles of width one and height exactly $1/2$ can be placed one above the other. Counting both as tall would give total width two.

\step{The container classes in the first algorithm}
Choose a small cutoff $\delta\le a$. A height in $[\delta,1/2]$ is \emph{low} and one below $\delta$ is \emph{short}. The term \emph{vertical} includes tall and low items. These tests refer to an allowed orientation, so a rectangle may have two different classifications. A \emph{layout} is an arrangement of disjoint rectangular boxes with specified uses. Rounding up means replacing a length by a prescribed value at least as large as the original. A box intended for one row of tall items of equal rounded height is called a \emph{tall row box}. A \emph{lane} is a low container holding one row of equal rounded height. A layout specifies capacities. We must still decide which whole items go where.

\clearpage
\subsection{The first algorithm in nine steps}\label{nine}
\noindent
We combine \textbf{bounded guessing}, \textbf{linear programming} and \textbf{geometric reconstruction}. Two-dimensional knapsack permits selecting a profitable subset. In strip packing every rectangle must be placed. The unknown optimum proves that the search can succeed.

\step{1. Choose a trial height}
Start with the largest of the individual minimum heights among orientations fitting width $W$. Increase $T$ by a factor $1+a$ after each failed trial, where $a=1/(100\lceil1/\eps\rceil)$.

\step{2. Scale and classify}
Discard orientations wider than $W$ or higher than $T$ for this trial. Divide the remaining widths by $W$ and heights by $T$. Reject the trial if an item has no choice or total area exceeds one. A height above $1/2$ is tall. Of the other heights, those below a trial cutoff $\delta$ are short and the rest low.

\step{3. Group similar sizes}
Try the prescribed finite list of cutoffs. Round tall and low heights upward to a grid. Group sufficiently short, wide items by width and round each group to its largest width. The number of groups depends only on accuracy.

\step{4. Guess the boxes}
A box reserves space for a row, a stack or shelves of items. Enumerate the kinds of boxes and the order of their left, right, bottom and top edges, allowing ties. Include a bounded number of orientation decisions and initial destinations of selected wide tall items. There is no guess of $n$ individual positions.

\step{5. Compute the box coordinates}
For each valid order, solve a linear program (LP). It maximizes the minimum separation between distinct edge levels subject to linear constraints. It matches total widths to rows, heights to stacks, and area to space for small items. Accept the first solution with positive separation. If all branches fail, advance $T$.

\step{6. Place whole items}
Keep the aggregate totals and compute a vertex, an extreme feasible point of the LP for item choices. Only a bounded number of items still have split choices. Round them, update the affected capacities and fill rows and stacks in order. When an item does not fit, retry it in the next suitable box.

\step{7. Locate a row from which items can move}
If all tall items fit, place the remaining low items in one new row and go to Step 9. Otherwise find a tall row containing a movable block of whole items. We call this row the \emph{donor}. No other box has a left or right edge strictly inside the horizontal interval of a longer consecutive part containing this block.

\step{8. Repair the geometry}
Test whether the boxes spanning that part can be stacked with the low items that still need space there. We call this comparison the \emph{stacking test}. If yes, transfer width from the donor to other tall rows. If no, the obstructing boxes force a low row to overlap the donor in height. Open space at a level inside both rows and exchange items.

\step{9. Finish and check}
Pack the remaining short items on top. Restore true dimensions, multiply horizontal coordinates by $W$ and vertical coordinates by $T$, and check containment and pairwise disjointness. Return every orientation and lower left corner.

\medskip
\noindent\colorbox{ink!6}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
\smallskip
\textbf{\color{ink}The height budget.} Let the layout height be $H=1+2a$ and the donor height be $h$. In the width transfer the extra height is
\[
 \underbrace{(h-1/2)}_{\text{lift above tall rows}}+
 \underbrace{(H-h)}_{\text{stack of displaced boxes}}=H-1/2=1/2+2a .
\]
An exchange uses one lift of height $1/2$. With $2a$ for short items we get
\[
 2H-1/2+2a=3/2+6a,\qquad
 (1+a)(3/2+6a)\le3/2+8a\le3/2+\eps .
\]\par\smallskip}}

\clearpage
\subsection{Example 1. From edge order to coordinates}\label{simpletrial}
Take $W=10$ and four rectangles in the prescribed orientations
\[
 1:(6,8),\qquad 2:(4,7),\qquad 3:(6,2),\qquad 4:(4,3).
\]
Their total area is $48+28+12+12=100$. The area lower bound is $100/10=10$. Suppose we try $T=10$. We know the dimensions only. Rectangles 1 and 2 are tall because $8/10$ and $7/10$ exceed $1/2$. Try making each a separate row and placing item 3 over item 1 and item 4 over item 2.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\node[ink] at (2,3.8){\textbf{Guess the order}};
\draw[ink,thick] (0,0) rectangle (4,3);
\draw[ink,dashed,thick] (1.55,0)--(1.55,3);
\draw[ink] (0,2.4)--(1.55,2.4) (1.55,2.1)--(4,2.1);
\node at (.775,1.15){row box 1};
\node at (2.775,1.05){row box 2};
\node at (.775,2.7){3};
\node at (2.775,2.55){4};
\node[below] at (1.55,0){$x$ unknown};
\end{scope}
\begin{scope}[xshift=5.1cm]
\node[ink] at (2,3.8){\textbf{Solve for $x$}};
\draw[fill=ink!10,draw=ink] (0,0) rectangle (2.4,2.4);
\draw[fill=ink!10,draw=ink] (2.4,0) rectangle (4,2.1);
\draw[fill=sea!15,draw=ink] (0,2.4) rectangle (2.4,3);
\draw[fill=sea!15,draw=ink] (2.4,2.1) rectangle (4,3);
\node at (1.2,1.1){$.6$};
\node at (3.2,1.05){$.4$};
\node at (1.2,2.7){$.6$};
\node at (3.2,2.55){$.4$};
\node[below] at (2.4,0){$x=.6$};
\end{scope}
\begin{scope}[xshift=10.2cm]
\node[ink] at (2,3.8){\textbf{Return corners}};
\draw[fill=ink!14,draw=ink] (0,0) rectangle (2.4,2.4);
\draw[fill=ink!14,draw=ink] (2.4,0) rectangle (4,2.1);
\draw[fill=sea!20,draw=ink] (0,2.4) rectangle (2.4,3);
\draw[fill=sea!20,draw=ink] (2.4,2.1) rectangle (4,3);
\foreach \x/\y/\a/\b in {0/0/0/0,2.4/0/6/0,0/2.4/0/8,2.4/2.1/6/7}{
 \fill[ink] (\x,\y) circle (1.7pt);
 \node[anchor=south west,inner sep=2pt,font=\scriptsize] at (\x,\y){$(\a,\b)$};}
\node[below] at (2.4,0){$X=6$};
\end{scope}
\foreach \s in {0,5.1,10.2}{\draw[ink,fill=gold!30] (\s,3) rectangle ++(4,.06);}
\end{tikzpicture}
\refstepcounter{figure}\label{fig:lp}\par\smallskip
\begin{minipage}{.95\linewidth}\small
\textbf{Figure~\thefigure.} The dashed edge in the first panel is schematic. The right edges of row box 1 and box 3 coincide with the left edges of row box 2 and box 4. The middle panel gives widths. The last panel gives the four physical lower left corners. The thin top strip is unused.
\end{minipage}
\end{center}

\step{The order}
The first row box and box 3 have right edge $x$. The second row box and box 4 have left edge $x$. The guess says $0<x<1$ and ties these edges to one another. It does not specify $x=.6$.

\step{The equations}
The tall heights $.8$ and $.7$ are different. Each height has only one row box in this branch, so the two width equations are $x=.6$ and $1-x=.4$. They agree. The two upper boxes need widths $.6$ and $.4$ as well. Their tops are $.8+.2=1$ and $.7+.3=1$. For $k=1$ the middle level $m=H/2=.51$ lies in both $[0,.8]$ and $[0,.7]$. The unused space extends from one to $H$.

\step{A branch that fails}
Keep the two bottom items in place and interchange the upper items. The left column would need $x=.6$ for item 1 and $x=.4$ for item 4. No real number satisfies both equations. The algorithm discards this branch. Among the four ways to order the two lower and the two upper items, precisely two work. The other successful order reflects the picture in a vertical line.

\step{The output}
Place each item at its box's lower left corner. In normalized coordinates the four corners are $(0,0),(.6,0),(0,.8),(.6,.7)$. Multiplying both coordinates by ten gives the last panel. Rectangles in different columns are separated by $X=6$. In the left column the items meet at $Y=8$, and in the right column at $Y=7$. Their maximum top is ten. The lower bound is attained, proving $\OPT=10$.

\step{What this example leaves open}
The layout happened to fit the whole items exactly. Now imagine two row boxes of widths $.45$ and $.55$ and three items of the same tall height with widths $.30,.30,.40$. Total supply and demand are both one. But two items would require at least $.60$, larger than either row box. Splitting items would solve the equations while violating the packing problem. Examples 2 and 3 on pages~\pageref{exone} and~\pageref{extwo} show how to repair such discrepancies.

\clearpage
\subsection{The proof in one page}
Fix a trial height $T$ and use normalized dimensions. The two directions of the proof start from different information.
\begin{center}
\begin{tikzpicture}[font=\small,draw=ink]
\tikzset{box/.style={draw=ink,rounded corners=2pt,align=center,fill=ink!5,minimum height=1.05cm,text width=3.85cm}}
\node[box] (a) at (0,0){Feasible packing\\in the unit square};
\node[box] (b) at (4.9,0){A bounded tiling\\with aggregate demands};
\node[box] (c) at (9.8,0){One feasible order\\in the search};
\draw[->,thick] (a)--(b);\draw[->,thick] (b)--(c);
\node[box,fill=sea!9] (d) at (0,-1.65){Any accepted LP\\solution};
\node[box,fill=sea!9] (e) at (4.9,-1.65){Fill whole items\\and bound leftovers};
\node[box,fill=sea!9] (f) at (9.8,-1.65){Move a block if a tall\\item remains};
\draw[->,thick] (d)--(e);\draw[->,thick] (e)--(f);
\end{tikzpicture}
\end{center}
\step{Existence}
In a feasible packing the middle line separates the horizontal projections of tall items. Stretch the packing vertically to height $H=1+2a$. This allows the top and bottom of every sufficiently high item to be put on a grid. Along a horizontal or vertical line the remaining space now admits a description by counts of item types. Preserving the total length and these counts lets us retain only a bounded number of arrangements. The proof may cut short items and low items into pieces during this step. It keeps tall items whole so that a few wide ones can be assigned to specific boxes.

\step{Recovery}
The algorithm computes a layout by solving linear equations and inequalities. Even an exact solution may split the required width across several boxes in a way that prevents a whole item from fitting. Filling a row until the first refusal leaves less width than the refused item. This bounds the total unused width. If a tall item is still outside, the initial assignments guarantee a row containing a movable block. We choose a longer interval around it so that each other box meeting the interval spans it completely.

\step{The height calculation}
Let $h$ be the height of that row. The spanning boxes have total height at most $H-h$ because they are disjoint on a common vertical line. If they can be stacked with the necessary low items, moving the block to other tall rows needs at most $h-1/2$ extra height there. The two charges add to
\[
 H+(h-1/2)+(H-h)=2H-1/2.
\]
If stacking fails, the obstructing boxes force a low row and the donor to share an interior level. Opening a single gap of height $1/2$ at that level suffices for both sides of the exchange. This costs $H+1/2\le2H-1/2$. If no tall item remains outside, one row of height $1/2$ also suffices. The last short items add at most $2a$ in every case.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.79cm,y=.72cm,font=\small]
\node[font=\bfseries] at (3,3.55){Width transfer};
\draw[fill=ink!9] (0,0) rectangle (2.9,2.4);
\draw[fill=ink!25] (2.2,0) rectangle (2.9,2.4);
\draw[fill=sea!20] (3.4,0) rectangle (6,1.8);
\draw[dashed] (3.4,1.8)--(6,1.8);
\draw[<->] (6.2,1.8)--node[right]{$d$}(6.2,2.4);
\draw[->,thick] (2.55,2.62) to[bend left=22] (4.4,2.1);
\node[below] at (1.45,0){donor};
\node[below] at (4.7,0){receiving row};
\node at (2.55,1.2){$B$};
\node at (1.45,2.95){free width from $B$};
\begin{scope}[xshift=6.7cm]
\node[font=\bfseries] at (3,3.55){Exchange};
\draw[fill=ink!9] (0,0) rectangle (3,2.4);
\draw[fill=ink!25] (2.3,0) rectangle (3,2.4);
\draw[fill=sea!22] (3.5,.9) rectangle (6,2.05);
\draw[fill=gold!35] (5.3,.9) rectangle (6,2.05);
\draw[dashed] (0,1.35)--(6,1.35);
\draw[->,thick] (2.65,2.55) to[bend left=20] (5.65,2.2);
\draw[->,thick] (5.65,.72)--(5.65,.17);
\node[below] at (5.65,.17){to stack};
\node[below] at (1.5,0){donor};
\node[below] at (4.75,.9){low lane};
\node at (2.65,1.7){$B$};
\node at (5.65,1.7){low};
\node[above] at (4.75,2.6){common lift level};
\end{scope}
\end{tikzpicture}
\caption{The two geometric repairs, schematically. In the transfer, movable tall items from the donor are assigned to other rows whose capacity increases; the additional height $d=h-1/2$ accommodates their height. In the exchange, a common horizontal level intersects both selected rows; an opening of height $1/2$ makes room for the tall block in the low lane and the displaced low items are moved to the stack. The exact coordinates and nonoverlap proofs are in Section~\ref{repair}.}
\label{fig:repairs-intro}
\end{figure}

\clearpage
\subsection{Relation to previous work}
\step{Absolute bounds}
For prescribed orientations, Sleator~\cite{sleator} achieved $5/2$ and Schiermeyer~\cite{schier} and Steinberg~\cite{stein} obtained two. Harren and van Stee~\cite{hv} broke the factor of two with a bound of $1.9396$. Harren, Jansen, Pr\"adel and van Stee~\cite{harren} obtained $5/3+\eps$ in polynomial time for each fixed $\eps$. Their analysis uses a polynomial-time approximation scheme as a subroutine. Our running-time claim explicitly bounds the exponent of $L$ independently of $\eps$. The first bound leaves the parameter function unspecified; Theorem~\ref{r:main} bounds it by a single exponential with polynomial exponent.

For skewed instances, where each item is sufficiently narrow or sufficiently short, G\'alvez et al.~\cite{galvez} achieved $3/2+\eps$ and raised the possibility of the same guarantee in general. Theorem~\ref{main} removes the skewness condition. In particular it permits items large in both dimensions together with arbitrarily many narrow tall items.

\step{Two closely related objectives}
Khan et al.~\cite{khan} obtain $3/2+\eps$ under guillotine separability. A guillotine cut traverses the current rectangle from side to side without cutting an item, and the two pieces must themselves be separable. The benchmark for that algorithm is the best separable packing, which may have greater height than an unrestricted optimum. Our proof starts from an arbitrary feasible packing and needs no cutting sequence.

For demand strip packing, Eberle, Hommelsheim, Rau and Walzer~\cite{ehrw} obtain $3/2+\eps$ by producing a schedule with either a gap or a consecutive sorted arrangement of high-demand jobs. A demand bound controls the sum of active heights at each horizontal coordinate. A strip packing additionally requires a single vertical interval for each item throughout its width. Our exchange uses a common interior level to reserve this space simultaneously for two groups of whole rectangles. A bound on active heights alone would not justify the exchange.

\step{Asymptotic and pseudo-polynomial results}
Kenyon and R\'emila~\cite{kr} gave an asymptotic fully polynomial scheme for fixed orientations. Asymptotic guarantees allow an additive term that may matter when $\OPT$ is close to the height of one item. With integer dimensions and pseudo-polynomial time, Nadiradze and Wiese~\cite{nw} obtained $7/5+\eps$, G\'alvez et al.~\cite{ggik} obtained $4/3+\eps$, and Jansen and Rau~\cite{rau} obtained $5/4+\eps$. The latter two results include rotations. The hardness bounds $12/11$ and $5/4$ of Adamaszek et al.~\cite{ad} and Henning et al.~\cite{hen} concern the pseudo-polynomial regime. A running time polynomial in $W$ can be exponential in its encoding length when $W=2^b$.

\step{Rotations}
With rotations a polynomial-time baseline of two follows from Steinberg~\cite{stein}. Minimize each height subject to fitting the width. Let $v$ be the largest resulting height and $A$ the total area. Both $v$ and $A/W$ lower-bound $\OPT$. In a container of height $Y=2\max(v,A/W)$ the correction term $(2\max_j u_j-W)_+(2v-Y)_+$ in Steinberg's criterion vanishes, where $x_+=\max(x,0)$. Thus $2A\le WY$ suffices. Jansen and van Stee~\cite{stee} gave an asymptotic scheme for rotations. Jansen and Solis-Oba~\cite{solis} obtain an additive term of one maximum item height in their asymptotic guarantee. This term can be as large as the optimum in the prescribed case, so such a guarantee alone does not give the absolute ratio in Theorem~\ref{main}.

\clearpage\step{Known lower bound and tightness}
The absolute inapproximability threshold of $3/2$ is classical for strip packing without rotations; see Harren et al.~\cite{harren}, Jansen and Rau~\cite{rau}, and G\'alvez et al.~\cite{galvez}. G\'alvez et al.~\cite[Section~1.2]{ggik}, referring to Jansen and Solis-Oba~\cite{solis}, explicitly state that the same lower bound holds with rotations; see also Rau~\cite[Section~2.2, p.~13]{rauthesis}. For completeness, we recall the standard reduction from \textsc{Partition}, including a scaling that excludes rotations in the relevant height range.
\begin{theorem}[Known hardness bound]\label{hard}
For every fixed $\gamma>0$, an absolute polynomial-time $(3/2-\gamma)$-approximation implies $\mathrm{P}=\mathrm{NP}$, both for prescribed orientations and for unrestricted quarter turns.
\end{theorem}
\begin{proof}
Use \textsc{Partition}~\cite{gj}. Odd total and an element larger than half the total are immediate no instances. For positive integers $a_j$ summing to $2S$ with $a_j\le S$, use $W=3S$ and dimensions $(3a_j,1)$. The factor three ensures that turning even the smallest item would require height at least three. Two equal parts yield two rows of height one. Area $6S$ proves optimality. Conversely, below height three no rotated item fits, since $3a_j\ge3$. At most two horizontal interval interiors cover any point, since three would need three units of vertical space. Process intervals by increasing left endpoint, freeing a color at its right endpoint. At most one earlier interval is still active when a new one starts, as can be seen just to the right of that start. Thus two colors suffice. Each color has width at most $3S$, and their sum is $6S$. Both sums are therefore $3S$, giving a partition after division by three. The proposed ratio would return height below three on every yes instance and this is impossible on a no instance. The transformation has polynomial binary size.
\end{proof}

\step{Dependence on accuracy}
For each fixed accuracy the exponent of $L$ is the same. In particular we never spend $n^{g(k)}$ time choosing the identities of the exceptional items. Width tests and sorting determine the candidates before enumeration. The number of branches can nevertheless be enormous. Section~\ref{growth} gives a coarse upper bound by an exponential tower of height $O(k^4)$ for the first construction. Part~\ref{part:fast} replaces it by the second construction.

\step{Notation for the geometric argument}
All lengths below are normalized unless stated otherwise. The distinction between total unused width and the width still to be packed is essential after rotation.
\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.225\linewidth}p{.69\linewidth}@{}}
\toprule
Symbols & Meaning\\\midrule
$n,L,k$ & Original item count, binary input length and accuracy index.\\
$T,H,m$ & Trial height in physical units, stretched height $1+2a$ in normalized units and its midpoint $H/2$.\\
$K,J$ & Upper bound on the number of boxes and number of elementary horizontal grid rows.\\
$M$ & Upper bound on the width of an unlisted tall item after rounding decisions.\\
$S_{\rm free},U_0$ & Sum of unused widths of tall row boxes and sum of unplaced tall widths.\\
$D,h$ & Row supplying the movable block and its rounded height.\\
$R,b_2,b$ & Widths of the three consecutive parts in the chosen row.\\
$d,C$ & Height $h-1/2$ opened in a width transfer and height $H-h$ reserved for a stack.\\
$r,\ell,U(r)$ & Prefix width in the stacking test, height of its last item and total height of spanning boxes wider than $1-r$.\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\part{The structural theorem and the first algorithm}\label{part:first}
\section{The algorithm in execution order}\label{alg}
For reference, the main parameters of this part are listed below. The geometric quantities $D,R,b_2,b,S_{\rm free},U_0$ retain their meanings from the notation table preceding Part~\ref{part:first}. Detailed definitions and the choices of the parameters follow in Section~\ref{params}.
\begin{center}\small
\begin{tabular}{@{}p{.28\linewidth}p{.65\linewidth}@{}}
\toprule
Symbols & Meaning in Part I\\\midrule
$a,H,m$ & Internal accuracy $1/(100k)$, layout height and middle level.\\
$\tau,\delta,\sigma,\alpha$ & Lower and upper thresholds for the discarded height and width ranges.\\
$p,\Delta,J$ & Grid denominator, step $1/p$, and number $pH$ of rows.\\
$s,G$ & Bound on horizontal objects side by side and number of horizontal types.\\
$\lambda,\rho$ & Global and relative width limits for low items.\\
$N,K,F$ & Number of individual low items, box bound, and bound on split labels.\\
$z_{\rm phys}$ & Trial height divided by strip width, $T/W$.\\
$\xi$ & Common strict separation in the layout LP.\\
\bottomrule
\end{tabular}
\end{center}
Return height zero for $n=0$. Delete orientations wider than $W$. An empty orientation set certifies infeasibility. Otherwise let $v_j^*$ be the least remaining height of item $j$. Stacking these choices shows that
\[
 T_{\min}=\max_j v_j^*\le\OPT\le T_{\max}=\sum_j v_j^*\le nT_{\min}.
\]
Put $a=1/(100k)$, $H=1+2a$ and $m=H/2$. Try $T=T_{\min}(1+a)^t$ for integers $t=0,1,\ldots$ through the first value at least $T_{\max}$, stopping at the first successful construction.

\step{One trial}
Filter the width-feasible orientations by height at most $T$ and divide physical widths by $W$ and heights by $T$. Reject if any item has no orientation or the normalized area exceeds one. A \emph{feasible reference packing} is a packing of these items in the unit square. No coordinates of this packing are part of the input.

\step{Search and stopping rule}
For each pair of scales in Section~\ref{params}, compute the grid and types. When rotations are allowed, first enumerate the orientation decisions of Section~\ref{rotations}. For each resulting branch identify the individual low items and the listed tall items. Enumerate the boxes, the destinations of the listed items and the order of the box coordinates. Reject invalid orders and solve the linear program of Section~\ref{lp} on the others. If all branches fail, go to the next height.

On the first accepted branch fix the coordinates and the aggregate totals. Compute a basic feasible solution for the remaining assignment variables. Apply the rounding rules, fill the boxes, and record which items remain unplaced. If a tall item is left over, locate the movable block and apply the stacking test of Section~\ref{repair}. On failure perform the exchange. If all tests pass, transfer width. When all tall items already fit, put the remaining low items in one row on top. Finish with the short items and check the returned coordinates as in Section~\ref{end}.

\begin{center}
\begin{minipage}{.97\linewidth}\small
\hrule\smallskip
\textbf{Algorithm 1. First construction (prescribed orientations or rotations)}\par
\textbf{Input:} strip width $W$, rectangles with allowed orientations, integer $k\ge1$.\par
\textbf{Output:} allowed orientations and corners, or infeasibility.
\begin{enumerate}
\item \textsc{Initialize}: handle the empty input; remove width-infeasible orientations. If some set is empty, return infeasible. Compute $T_{\min},T_{\max}$, $a$ and $H$ as above.
\item \textbf{For} the increasing trial heights $T=T_{\min}(1+a)^t$, through the first $T\ge T_{\max}$:
  \begin{enumerate}
  \item \textsc{Classify}$(T)$: normalize, filter heights, and test the area. If the trial fails these tests, continue with the next $T$.
  \item \textbf{For each} scale pair, orientation branch, box description, listed destination and endpoint order (Sections~\ref{params}, \ref{rotations}, \ref{lp}):
    \begin{enumerate}
    \item \textsc{SolveLayoutLP} (Section~\ref{lp}). If infeasible or separation zero, continue with the next branch.
    \item \textsc{RoundAndFill} (Sections~\ref{round}, \ref{rotations}): fix aggregate totals, compute an assignment vertex, choose whole orientations, and fill the boxes.
    \item \textbf{If} all tall items are placed, put the low leftovers in a new row.
    \item \textbf{Else} \textsc{FindBlock} (Section~\ref{block} and, for rotations, Section~\ref{rotations}); \textsc{StackingTest} (Section~\ref{repair}).
    \textbf{If} a test fails, \textsc{Exchange}; \textbf{else} \textsc{Transfer}.
    \item \textsc{Finish} (Section~\ref{end}): pack the remaining short items, restore dimensions, verify and return the packing.
    \end{enumerate}
  \end{enumerate}
\end{enumerate}
The proofs guarantee that the loop returns no later than its last trial.
\smallskip\hrule
\end{minipage}
\end{center}

\step{Output coordinates}
A row starting at $(x,y)$ puts its $j$th item at $(x+\sum_{t<j} w_t,y)$ in row order. For a stack the formula is $(x,y+\sum_{t<j}h_t)$. A box move translates every corner by the same vector. Refilling a box recomputes the offsets. Finally return $(Wx_j,Ty_j)$ and the physical orientation of each label $j$.

\step{Correctness of the search}
We prove two implications, with different quantifiers.
\begin{align*}
 \text{A feasible reference packing exists}&\ \Longrightarrow\ \text{some branch is accepted},\\
 \text{a branch is accepted}&\ \Longrightarrow\ \text{its recovery succeeds}.
\end{align*}
The second implication must hold for every accepted branch, even if $T<\OPT$. This is why the algorithm can stop at its first success. If the value of $\OPT$ is supplied, the single trial $T=\OPT$ suffices. The construction still has to compute the coordinates.

\clearpage
\section{Choosing scales and identifying items}\label{params}
Until Section~\ref{rotations} assume that every item has a prescribed orientation. We give definitions that the extension will reuse. An \emph{option} is a choice of one allowed orientation together with a permitted kind of destination. There can be several options even for a single orientation, because a short item can be set aside for the final packing.

Let $z_{\rm phys}=T/W$ be the ratio of trial height to strip width. For normalized dimensions $(w,h)$, two admissible orientations with heights $y,y'$ have sizes
\begin{equation}\label{rot}
 (z_{\rm phys}y',y),\qquad (z_{\rm phys}y,y').
\end{equation}
Indeed, the physical sides are $Ty'$ and $Ty$. This identity explains why normalization must follow the physical rotation. Remove duplicates only for identical dimensions.

\subsection{Grid and types for a fixed choice of thresholds}
We first describe the computations for $0<\tau<\delta\le a$ and $0<\sigma<\alpha\le1/2$. The finite lists of these values are given below.
\begin{center}\small
\begin{tabular}{lll}
\toprule
Kind & Condition & Usual destination\\\midrule
Tall & $h>1/2$ & one row in a tall row box\\
Low & $\delta\le h\le1/2$ & individual box or row (lane)\\
Horizontal & $h<\tau,\ w\ge\alpha$ & vertical stack of one type\\
Small & $h<\tau,\ w<\sigma$ & shelves in empty boxes\\
Other short & $\tau\le h<\delta$ or $h<\tau,\ \sigma\le w<\alpha$ & final pile on top\\\bottomrule
\end{tabular}
\end{center}
Tall and low choices are called vertical. Every short choice may also go directly to the final pile, called the \emph{reserve}. Widths and heights in classification tests are unrounded.

Let $p$ be the least positive multiple of $200k$ satisfying $1/p\le a\delta$, and put $\Delta=1/p$. If $p=200kj$ for a positive integer $j$, then $p$ is even and $pm=100kj+2j$ is integral. Thus $1/2$, $m$, and $H=2m$ are grid points. Moreover $p<1/(a\delta)+200k$ because the previous multiple fails the defining inequality (or is zero). Put $J=pH\in\mathbb Z$. Round each vertical height to $i=\Delta\lceil h/\Delta\rceil$. Both $1/2$ and $1$ are grid points, so low items stay at most $1/2$ and tall items at most one.

Sort \emph{all} horizontal options by nonincreasing width, breaking ties by label and orientation. For option $j$ let $s_j$ be the sum of earlier heights. Its type is $\lfloor s_j/a^2\rfloor$. In the rotation branches the ranks still refer to the full sorted list of orientations, not just the orientations chosen in the branch. Replace its width by the maximum in its type. The area summed over all options is at most twice the input area, hence at most two. Horizontal widths are at least $\alpha$, so their total height is at most $2/\alpha$. There are at most $G=1+\lceil2/(\alpha a^2)\rceil$ types. This calculation precedes any orientation decisions.

\subsection{Bounding the number of individually treated low items}
The number of boxes must stay bounded while each lane refusal must cost little width. The next choice of two width cutoffs satisfies both requirements. Define
\begin{align*}
 s&=\lfloor1/\alpha\rfloor,\quad F=20(J+G+1),\quad c_0=10^{-6}\min(\delta,1/J),\\
 A_0&=\left\lceil100(1+J/\alpha)(1+J^2)
 \left(1+3J(J+1)+(s+1)(G+1)\right)\right\rceil+F .
\end{align*}
The expression for $A_0$ is an upper bound on the number of boxes per $1+N$ individual low items. Lemma~\ref{witness}, Step 5, derives the bound term by term. The two terms $3J(J+1)$ and $(s+1)(G+1)$ come from keeping at most $J+1$ low patterns per region and $G+1$ horizontal patterns per window, as proved in Section~\ref{sparse}. In particular this bound is polynomial in $J,G,1/\alpha$. We will use $K=A_0(1+N)$ boxes at most, where $N$ counts individual low items. $F$ will bound the number of items requiring fractional rounding.

\step{The two selection rules}
For given cutoffs $\lambda\le\rho$ first give every low item of width $>\lambda$ an individual box. At rounded height $i$ let $q_i^0$ be the total width still under consideration. Among these items give a separate box to each item of width $>\rho q_i^0$. Count each selected item once in $N$. The first rule bounds absolute widths, while the second bounds the width lost at a refusal relative to the total at that height.

\begin{lemma}\label{dyadic}
For any such list of total width at most $1/\delta$, the two rules admit thresholds with $K=A_0(1+N)$ satisfying
\[
 0<\lambda_{\min}\le\lambda\le\rho,\qquad K\rho\le c_0,\qquad K\le K_*,
\]
where $\lambda_{\min},K_*$ depend only on $a,\delta,\alpha$.
\end{lemma}
\begin{proof}
For positive numbers $x_j$ of sum at most $U$,
\[
 \sum_{t\ge0}2^{-t}\#\{j:x_j>2^{-t}\}\le 2U.
\]
Indeed, for each $j$ the largest counted dyadic is below $x_j$ and the remaining geometric series doubles it at most. Sum over $j$.

Put $\nu=c_0/A_0$, $N_{\rm dyad}=\lfloor4J/\nu\rfloor+1$ and $\beta=\nu 2^{-N_{\rm dyad}-2}$. Let $N_0(x)$ count widths above $x$. The purpose of searching dyadic values is to control the product of a cutoff with the number of exceptions it creates. Taking a very small cutoff blindly controls the first factor, but can make the second as large as $n$. Inspect the first $\lceil(2+2/\delta)/\beta\rceil+1$ dyadics starting at one. Some $\lambda$ has $\lambda(1+N_0(\lambda))\le\beta$, since the sum of these products is at most $2+2/\delta$. In detail, the terms for the extra one sum to at most $\sum_{t\ge0}2^{-t}=2$, and the terms for $N_0$ sum to at most $2/\delta$ by the preceding estimate. If every product exceeded $\beta$, the chosen number of products would exceed that bound when summed. Define $\lambda_{\min}$ to be the last candidate in this entire finite list, which depends only on $a,\delta,\alpha$, not on the input. Take the first candidate that satisfies the stated inequality as $\lambda$.

Divide each remaining width by its class total $q_i^0$, skipping empty classes. The ratios sum to at most $J$. Let $N_1(x)$ count ratios above $x$. The numbers $2^t\lambda$ for $0\le t<N_{\rm dyad}$ are distinct dyadics at most one since $\lambda\le\beta$. Some $\rho$ among them satisfies $\rho N_1(\rho)\le\nu/2$, since otherwise the sum exceeds $N_{\rm dyad}\nu/2>2J$. Also $\rho(1+N_0(\lambda))\le2^{N_{\rm dyad}}\beta=\nu/4$. Adding yields $\rho(1+N)\le\nu$ and multiplication by $A_0$ gives the claim. Since $\rho\ge\lambda_{\min}$, division by $\rho$ gives $1+N\le\nu/\lambda_{\min}$. We may take $K_*=A_0(1+\lceil\nu/\lambda_{\min}\rceil)$. The search evaluates the two counts by scanning the list and takes the first successful dyadic in each search.
\end{proof}

\step{Generating the lists without circular dependence}
For each $\delta$ start $\alpha$ at $1/2$. Compute the preceding constants through $K_*$ from the formulas alone. Set $\sigma=\min(\alpha/2,a^2/(HK_*))$ and use this $\sigma$ as the next $\alpha$. Generate $a^{-2}+1$ pairs. Set
\[
 \tau(\delta)=\min\left(\delta/2,\ \min_{\alpha\text{ in this list}}\frac{a^2}{2+2K_*}\right).
\]
Start $\delta$ at $a$ and use $\tau(\delta)$ as its successor, again for $a^{-2}+1$ values. For a feasible reference packing the height ranges $[\tau,\delta)$ are disjoint, so some range has area at most $a^2$, since $(a^{-2}+1)a^2>1$. For that $\delta$ apply the same argument to the pairwise disjoint half-open width ranges $[\sigma,\alpha)$ (including $\sigma$ and excluding $\alpha$). Only the proof selects a pair this way. The algorithm tries them all.

\clearpage\subsection{The constants in order of use}\label{guide}
The algorithm computes upper bounds before it inspects the individual widths. In particular $K_*$ is a bound for every possible result of the two selection rules. This distinction prevents a circular choice of thresholds.
\begin{center}
\begin{tikzpicture}[font=\small]
\tikzset{cell/.style={draw=ink,rounded corners=2pt,align=center,fill=ink!6,text width=3.9cm,minimum height=1.1cm}}
\node[cell] (a) at (0,0){$k,a,H,m$\\current $\delta$};
\node[cell] (b) at (4.9,0){$p,\Delta,J$\\current $\alpha$};
\node[cell] (c) at (9.8,0){$s,G,F,c_0,A_0$};
\node[cell] (d) at (9.8,-1.8){$\nu,N_{\rm dyad},\beta$\\$\lambda_{\min},K_*$};
\node[cell] (e) at (4.9,-1.8){$\sigma$ gives the next $\alpha$\\in this list};
\node[cell] (f) at (0,-1.8){after the list, $\tau$\\gives the next $\delta$};
\foreach \x/\y in {a/b,b/c,c/d,d/e,e/f}{\draw[->,thick,ink] (\x)--(\y);}
\end{tikzpicture}
\end{center}
\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.225\linewidth}p{.295\linewidth}p{.405\linewidth}@{}}
\toprule
Symbols & Determined by & Purpose in the proof\\\midrule
$a,H,m$ & accuracy $k$ & Stretch by $2a$ and retain the middle level $m$.\\
$\delta,p,\Delta,J$ & current height cutoff and $a$ & $\Delta\le a\delta$ pays for two rounded endpoints. There are $J$ elementary grid rows.\\
$\alpha,s,G$ & width cutoff and $a$ & A horizontal line in a window meets at most $s$ items of at most $G$ types.\\
$F$ & $J,G$ & $F\ge J+G+2$ bounds the number of split assignments.\\
$c_0,A_0$ & $\delta,J,G,s,\alpha,F$ & $K\rho\le c_0$ controls refusals. $A_0$ counts boxes per individual low item and one extra group.\\
$\nu,N_{\rm dyad},\beta$ & $c_0,A_0,J$ & The two dyadic searches ensure $\rho(1+N)\le\nu$.\\
$\lambda_{\min},K_*$ & dyadic search lengths & A lower bound for $\lambda$ and upper bound for $K$ valid before processing the list.\\
$\sigma,\tau$ & current scales and the bounds $K_*$ & $KH\sigma\le a^2$ and $(2+2K)\tau\le a^2$ control unused area.\\\midrule
$\lambda,\rho,N,K$ & actual low widths & At most $K=A_0(1+N)$ boxes, possibly fewer.\\
$P$ & $K$ & $P=(2K+1)16K^2$ permits $2K+1$ disjoint candidate intervals.\\
\bottomrule
\end{tabular}
\end{center}
Only the last two rows depend on the input within a branch. The extra parameters for rotations are collected in Section~\ref{rotations}.

\subsection{Items assigned individually}
A vertical item whose orientation has been determined is called \emph{known}. For prescribed orientations this includes every vertical item. Apply Lemma~\ref{dyadic} to the known low items. Their widths sum to at most $1/\delta$ by the area test. Call an individually assigned low item \emph{fixed}. Mark each known low item of width at most $\lambda$, including those fixed by the second rule. A fixed marked item counts as a one-item low row when looking for an exchange. A fixed unmarked item stays in its own box throughout.

\begin{center}\small
\begin{tabular}{@{}p{.17\linewidth}p{.4\linewidth}p{.35\linewidth}@{}}
\toprule
Term & Meaning & Consequence for the search\\\midrule
Known & Orientation already determined & Use its known dimensions\\
Individual (fixed) low item & Chosen by one of the two width tests & Guess its own box\\
Marked low item & Width at most $\lambda$; may be individual & Can supply an exchange lane\\
Listed tall item & One of the computed widest items of its height & Guess a specific tall row box\\
Unlisted tall item & All remaining tall items & Fill compatible row capacities sequentially\\\bottomrule
\end{tabular}
\end{center}
These designations record different properties; for example, a marked item can also be individual. They are not mutually exclusive new size classes.

A short item of area greater than $a^2/F$ must go into the final pile, because its height is at least its area and $\tau<a^2/F$. In particular no short item of that size can be eligible for a horizontal or small box.

Put $P=(2K+1)16K^2$. For each rounded tall height list the widest $PK$ known items of the class, or all if fewer. Break ties by label. The search prescribes a row box to every listed item. 

\section{Computing the fractional layout}\label{lp}
\subsection{Variables, orders and constraints}
Use one variable $x_{jo}\ge0$ for every remaining option $o$ of item $j$, with $\sum_o x_{jo}=1$. A vertical orientation gives one option. A short orientation gives a reserve option and, if eligible, one horizontal or small option. Enforce all previous decisions. For each option sum, multiply the indicated quantity by $x_{jo}$ and add over the indicated options. Use original normalized area for the small sum $S$ and reserve sum $Z$. Require $Z\le3a^2+2\tau$: the two discarded size ranges cost at most $2a^2$ area, and the removed prefix of horizontal items costs at most $a^2+2\tau$ (Lemma~\ref{witness}, Steps 1 and 2).

Enumerate $1$ through $K$ labelled boxes tiling $[0,1]\times[0,H]$. Each box $b$ has variables for left, right, bottom and top edges. Write $w_b,h_b$ for the corresponding differences. Enumerate the kinds below, their class labels, vertical grid intervals for vertical items and all listed destinations of matching height.
\begin{itemize}
\item Each fixed low item has exactly one box of its width and rounded height.
\item Every other low box is a lane of width at most $1/2$. For each height $i$ the sum of these lane widths equals the option width sum for nonfixed low choices at $i$.
\item Each tall row box has a grid interval of its class height containing $m$ in its closure. Tall row boxes have disjoint horizontal interiors. For each height their widths sum to the option width sum of that height. Each row box width is at least the sum of widths prescribed to it.
\item A horizontal box has the rounded width of its type. Within each type the box heights sum to its option height sum.
\item Empty boxes reserve space for small items. Require
\begin{equation}\label{empty}
 S+\sum_{b\text{ vertical}} h_b w_b+\sum_{b\text{ horizontal}}w_b h_b\le H .
\end{equation}
\end{itemize}
Here vertical boxes include fixed boxes, lanes and tall row boxes. In the first sum each height is prescribed and in the second each width is prescribed. Thus~\eqref{empty} is linear. Tiling ensures that $H$ minus the two sums is exactly the empty area. Include equations with empty left sides, so a missing class cannot have positive demand.

\step{The linear program for a fixed discrete branch}
Denote the sets of nonindividual low row boxes of height $i$, tall row boxes of height $i$, horizontal boxes of type $t$, and individual low boxes by $\mathcal L_i$, $\mathcal T_i$, $\mathcal H_t$, and $\mathcal I$, respectively. Let $\mathcal O_{\rm low}(i)$ and $\mathcal O_{\rm tall}(i)$ consist of label--option pairs for the corresponding classes (exclude individual items from the first set). Define $\mathcal O_{\rm hor}(t)$, $\mathcal O_{\rm small}$ and $\mathcal O_{\rm res}$ analogously. With $w_{jo},h_{jo}$ the true normalized dimensions of option $o$, abbreviate the following linear forms: $D_i^{\rm low}=\sum_{(j,o)\in\mathcal O_{\rm low}(i)}w_{jo}x_{jo}$, $D_i^{\rm tall}=\sum_{(j,o)\in\mathcal O_{\rm tall}(i)}w_{jo}x_{jo}$, $D_t^{\rm hor}=\sum_{(j,o)\in\mathcal O_{\rm hor}(t)}h_{jo}x_{jo}$, $S=\sum_{(j,o)\in\mathcal O_{\rm small}}w_{jo}h_{jo}x_{jo}$ and $Z=\sum_{(j,o)\in\mathcal O_{\rm res}}w_{jo}h_{jo}x_{jo}$. Let $P_b$ be the listed items prescribed to tall row box $b$, and let $\bar w_t$ be the rounded width of horizontal type $t$. Write $j(b)$ for the label of an individual box and $i(b)$ for its prescribed rounded height (or that of a low or tall row box). All coefficients and index sets are determined by the instance and branch. The maximization problem is
\begin{align*}
 \text{maximize}\quad &\xi\\
 \text{subject to}\quad
 &\sum_o x_{jo}=1,\quad x_{jo}\ge0 &&(j=1,\ldots,n),\\
 &\text{endpoint constraints (see below)},\\
 &w_b=w_{j(b)},\quad h_b=i(b) &&(b\in\mathcal I),\\
 &h_b=i,\quad 0<w_b\le1/2 &&(b\in\mathcal L_i),\\
 &\sum_{b\in\mathcal L_i}w_b=D_i^{\rm low} &&(\text{each low height }i),\\
 &h_b=i,\quad w_b\ge\sum_{j\in P_b} w_j &&(b\in\mathcal T_i),\\
 &\sum_{b\in\mathcal T_i}w_b=D_i^{\rm tall} &&(\text{each tall height }i),\\
 &w_b=\bar w_t &&(b\in\mathcal H_t),\\
 &\sum_{b\in\mathcal H_t} h_b=D_t^{\rm hor} &&(\text{each horizontal type }t),\\
 &S+\sum_{b\text{ vertical}} h_bw_b+\sum_{b\text{ horizontal}}w_bh_b\le H,\\
 &Z\le3a^2+2\tau,\quad 0\le\xi\le1 .
\end{align*}
Every forbidden choice is omitted from the item variables. The notation $0<w_b$ is implemented by the weak-order branch and positive separation $\xi$, rather than as an open LP constraint. Tall grid intervals containing $m$ and the disjointness of tall projections are checked in the discrete branch. The area products in the last constraints are linear, because for each such box one factor is a fixed constant. Thus none of the constraints above is a quadratic-programming constraint.

\step{Encoding a tiling}
On each axis enumerate an ordered partition (a weak order, allowing ties) of the endpoint symbols, including the two walls on that axis and all grid levels on the vertical axis. Symbols in one part have equal values. Reject any order inconsistent with constants, containment, positive dimensions or tall-row box disjointness. For consecutive distinct parts require a difference at least $\xi$ with a common $0\le\xi\le1$. Between any two consecutive parts on each axis lies an open cell. Membership of this cell in a box is determined solely by the order. Demand exactly one covering box per cell, discarding the order otherwise. Maximize $\xi$ by rational linear programming and accept precisely when the optimum is positive.

\begin{lemma}[Order and geometry]\label{order}
For a fixed choice of boxes, class labels, prescriptions and coordinate order, the branch is accepted if and only if there is a tiling with this order and feasible fractional assignments satisfying the capacity constraints.
\end{lemma}
\begin{proof}
Suppose first that the optimum is positive. Equalities put tied sides on the same line, and the separation constraints put distinct lines in the prescribed strict order. Every box has positive dimensions. Its interior contains precisely the open cells assigned to it, apart from grid lines. If two interiors met, their intersection would contain an open rectangle. Finitely many grid lines cannot cover this rectangle, so some cell would be covered twice. Conversely every open cell is covered. Their union is dense in the full rectangle, and the union of the finitely many closed boxes is closed. Coverage therefore includes all boundary points. The assignment constraints supply exactly the stated demands.

Conversely, evaluate the variables at a tiling and its assignments. Every open cell belongs to exactly one box since no box edge crosses a cell. On each axis consider all distances between consecutive distinct levels. There are finitely many, and each is positive. Their minimum, capped at one, is a feasible positive value of $\xi$. Maximization can only increase it.
\end{proof}
\step{Checking Example 1 against the formal search}
Return to Figure~\ref{fig:lp}. Choose $k=1$ and $T=10$ for this individual trial. The first pair has $\delta=.01$ and $\alpha=.5$. We have $H=1.02$, $m=.51$ and $p=10{,}000$. Indeed $1/p\le 0.0001=10^{-4}$ requires $p\ge10{,}000$; the value $10{,}000$ is a multiple of $200k=200$ and gives $pm=5{,}100$. No height changes on this grid. Both tall items are listed. Both low items use individual boxes since $\lambda\le c_0/K<.4$. Try exactly the four indicated boxes and the empty cap. The equations of Section~\ref{simpletrial} hold and the optimum separation is $.0001$. Indeed the vertical grid levels enforce this upper bound, and the proposed coordinates attain it. All options have weight one. Thus this is a genuine accepted branch at the supplied trial height. The geometric progression in Section~\ref{alg} need not visit exactly ten.

\subsection{Preserving type totals with few patterns}\label{sparse}
The unknown packing could have a different arrangement along each of thousands of horizontal or vertical lines. Storing all arrangements would make the box bound depend on the input. Counting all \emph{possible} arrangements gives a bound in terms of the scales, but this count can be exponential even for a single window. The following basic feasible solution argument~\cite{schrijver}, equivalently convex Carath\'eodory reduction after normalization, gives a smaller bound.

\begin{lemma}[Preserving totals with few patterns]\label{compress}
Suppose pattern $t$ is used for a length $x_t>0$ and has a vector $v_t$ of $d_0$ counts. There are nonnegative new lengths, positive on at most $d_0+1$ of the original patterns, with the same total length and the same vector of weighted counts.
\end{lemma}
\begin{proof}
Append a coordinate one to each $v_t$, obtaining $z_t=(v_t,1)$. The last coordinate of $\sum_t x_tz_t$ is $\sum_t x_t$, so preserving this one vector preserves all desired quantities. If more than $d_0+1$ lengths are positive, the corresponding $z_t$ are linearly dependent in dimension $d_0+1$. Choose coefficients $\gamma_t$, not all zero, with $\sum_t\gamma_tz_t=0$. The last coordinate gives $\sum_t\gamma_t=0$. Thus both signs occur. Set
\[
 \theta=\min_{\gamma_t>0}\frac{x_t}{\gamma_t},\qquad x'_t=x_t-\theta\gamma_t .
\]
For $\gamma_t>0$ the minimum guarantees $x'_t\ge0$, with equality at a minimizing index. For $\gamma_t\le0$ we have $x'_t\ge x_t$. Finally
\[
 \sum_t x'_tz_t=\sum_t x_tz_t-\theta\sum_t\gamma_tz_t=\sum_t x_tz_t.
\]
Delete all zero terms and repeat on the smaller set. At least one index disappears each time, so the procedure stops.
\end{proof}

\step{An example of the last coordinate}
Suppose two types can be put side by side. Four bands have counts $(0,0),(1,0),(0,1),(1,1)$ and heights $1,2,3,4$ in arbitrary units. Total height is ten, and type heights are $2+4=6$ and $3+4=7$. Replace the heights by $0,3,4,3$. Total height is still ten, the first type has $3+3=6$, and the second has $4+3=7$. One band disappeared. This change is allowed only because the proof is constructing a fractional layout and each remaining pattern is known to fit.

We will use this observation twice. Within a horizontal window the count coordinates are horizontal types. Within a region of constant tall interval the count coordinates are low heights. The second use changes only the low patterns. It never requires cutting a tall item.

\subsection{Existence of a feasible order}
We must still show that restricting the number of boxes does not exclude every solution. The next proof starts from an unknown packing. None of the rearrangements in this proof is a search over input coordinates.

\begin{lemma}\label{witness}
If a feasible reference packing exists, some enumerated branch admits a tiling with integral option variables and positive separation.
\end{lemma}
\begin{proof}
\step{1. Choose the ranges and snap the heights}
Use the two low-area ranges of Section~\ref{params} and follow the reference packing in all orientation decisions. Send short items in either discarded range to the reserve at cost at most $2a^2$ area. All other short items are horizontal or small. Dilate the reference packing vertically by $H$. For a vertical item of original height $h$, round its dilated bottom up and top down to grid lines. The remaining length is at least
\[
 Hh-2\Delta\ge h+2ah-2a\delta\ge h.
\]
It is a grid multiple, hence at least the rounded height $i$. Use a subinterval of length $i$. A tall interval originally crossed $1/2$ strictly, so its dilated interval contains $m=H/2$ strictly. The definition of $p$ guarantees that $m$ is a grid point. Consequently snapping the endpoints inward leaves $m$ in the closed interval $[u,v]$. Starting at $\max(u,m-i)$ keeps the subinterval inside $[u,v]$ and retains $m$. Tall projections were disjoint in horizontal interior in the reference packing and are unchanged. Restore short items to original height at their dilated bottoms. All these operations stay within disjoint dilated rectangles.

\step{2. Make horizontal rounding possible}
We adapt the shifting idea of linear grouping~\cite{kr}. Restrict the precomputed option order to the remaining selected horizontal choices. View their heights as consecutive intervals of a line starting at zero. Remove the shortest initial list of whole items reaching height $\omega=a^2+\tau$, or all if their height is smaller. Each height is below $\tau$, so this costs at most $a^2+2\tau$ in height and hence area. Thus $Z\le3a^2+2\tau$.

For a retained item starting at rank $s'$ with height $h'$, use the interval $[s'-\omega,s'+h'-\omega)$ as its source. Its left endpoint is nonnegative. Its right endpoint is strictly below $s'-a^2$ because $h'<\tau$. Every contributing source item therefore started more than $a^2$ earlier. To compare types, put back the options omitted from the sorted list. Options before both starts increase both ranks equally. Options between the two starts increase only the later rank. Thus if $s_i,s_j$ are the original ranks of a source and its target, then $s_j-s_i>a^2$. Therefore $s_j-s_i>a^2$ implies $\lfloor s_i/a^2\rfloor<\lfloor s_j/a^2\rfloor$: two numbers in the same half-open interval of length $a^2$ differ by less than $a^2$. Since the full list is sorted by nonincreasing width, every source in an earlier type has width at least the maximum width in the retained item's type. Cut the source at the indicated ranks and use those horizontal slices at the source positions, reducing their widths to the required rounded width. All sources are taken from the old list simultaneously, including the removed prefix. Translation by $-\omega$ preserves disjoint rank interiors. Thus the retained rounded area is at most the pre-removal horizontal area. This argument allows several slices for one selected item.

\par\noindent\begin{minipage}{\linewidth}\begin{center}
\begin{tikzpicture}[x=1.04cm,y=1cm,font=\small]
\draw[->] (0,0)--(12.7,0) node[right]{rank};
\draw[fill=ink!12] (0,.2) rectangle (12,.8);
\foreach \x in {1.8,3,4.6,6.1,7.6,9.4,11.2}{\draw (\x,.2)--(\x,.8);}
\fill[sea!55] (2.6,.21) rectangle (4.4,.79);
\draw (3,.2)--(3,.8);
\fill[gold!80] (7.61,.21) rectangle (9.39,.79);
\draw[<->,ink] (2.6,1.22)--node[above]{$\omega=a^2+\tau$}(7.6,1.22);
\foreach \x in {2.6,7.6}{\draw[dashed] (\x,.1)--(\x,1.35);}
\node[below] at (2.6,0){$s'-\omega$};
\node[below] at (7.6,0){$s'$};
\node[below] at (9.4,0){$s'+h'$};
\node[font=\scriptsize] at (3.74,.51){source};
\node at (8.5,.51){target};
\end{tikzpicture}
\refstepcounter{figure}\label{fig:shift}\par
\begin{minipage}{.95\linewidth}\small
\textbf{Figure~\thefigure.} Ranks measure cumulative height in the selected list. The green interval straddles two earlier items. Their slices together supply exactly the orange height. Every target moves back by the same rank distance, so two targets cannot claim the same source slice.
\end{minipage}
\end{center}\end{minipage}\par
\step{3. Group horizontal slices}
Temporarily remove small items. In each of the $J$ elementary grid rows the vertical boxes present are constant through its open height. Take the complementary horizontal intervals of width at least $\alpha$ as windows of full row height. There are at most $J/\alpha$ windows since their widths per row sum to at most one. Cut horizontal slices at row boundaries. Each piece lies in a window because its width is at least $\alpha$.

Within one window cut at every horizontal slice edge. In an open band record for each type its number of occurrences on a horizontal line. At most $s=\lfloor1/\alpha\rfloor$ occurrences fit, since each has width at least $\alpha$. This gives one vector of $G$ counts per band, using zeros for absent types. Weight each vector by the band's height. An occurrence of type $t$ across height $y$ supplies $y$ units of its stack capacity. Therefore coordinate $t$ of the weighted sum is exactly the required type height in the window.

Apply Lemma~\ref{compress} to the bands, including the zero vector if a band is empty. The window height and each required type height are unchanged. Stack the at most $G+1$ remaining bands, and in each place one box per occurrence side by side with any remaining width an empty box. The widths still fit because each used pattern occurred in this very window. Thus the number of boxes per window is at most $B=(s+1)(G+1)$. No constraint requires the old vertical order of the horizontal slices.

\step{4. Keep tall rectangles whole}
Cut at both walls and the horizontal endpoints of windows and fixed low items. By the middle-line property from Section~\ref{geometryintro}, the tall horizontal projections have disjoint interiors. Thus each interior cut crosses at most one tall projection strictly. Give each crossed tall item its own row box and add its endpoints to the cuts. These endpoints cross no other tall interior. The initial $2(N+J/\alpha)$ possible internal cuts add at most twice as many new cuts. Hence there are at most $6(1+N+J/\alpha)$ columns.

Within a column the rows reserved by windows, fixed items and already separated row boxes are constant across its width. If a separate row box crosses the column, keep that row box intact across all its columns. Otherwise label each horizontal position by its unique tall grid interval or by absence. Group equal labels side by side, moving whole tall items of each label together. This is possible because no remaining tall item crosses a column boundary and the reserved rows are constant. Slice nonfixed low rectangles vertically to carry their portions along. Each present tall label gives one row box. There are at most $1+J^2$ labels since a nonempty interval is determined by its two distinct grid endpoints.

More explicitly, subdivide the column into vertical strips at every remaining tall side and every low side. A reserved window or fixed rectangle either covers the full width of this column at a given grid row or is absent there. A horizontal permutation of the strips therefore preserves all reserved cells. Move the strips of a single tall item as one consecutive group in their original order. Only the low slices in those strips may change their neighbours. A region with no tall item is treated as one further label.

\par\noindent\begin{minipage}{\linewidth}\begin{center}
\begin{tikzpicture}[x=.87cm,y=.77cm,font=\small]
\foreach \offset/\title in {0/Before,8/After}{
 \begin{scope}[shift={(\offset,0)}]
 \draw (0,0) rectangle (6,5);
 \filldraw[fill=gold!30] (0,4) rectangle (6,5);
 \node at (3,4.5){reserved window};
 \node[above,ink] at (3,5.1){\title};
 \end{scope}}
\foreach \x/\t in {0/1,4/2,8/1,10/2}{
 \draw[fill=ink!16] (\x,0) rectangle ++(2,3);
 \node at (\x+1,1.5){$A_{\t}$};
 \draw[fill=sea!19] (\x,3) rectangle ++(2,1);
 \node at (\x+1,3.5){$u_{\t}$};}
\foreach \x in {2,12}{
 \draw[fill=ink!30] (\x,1) rectangle ++(2,3);
 \node at (\x+1,2.5){$B$};
 \draw[fill=sea!19] (\x,0) rectangle ++(2,1);
 \node at (\x+1,.5){$v$};}
\draw[->,thick,ink] (6.25,2.4)--(7.75,2.4);
\end{tikzpicture}
\refstepcounter{figure}\label{fig:column}\par\smallskip
\begin{minipage}{.95\linewidth}\small
\textbf{Figure~\thefigure.} Within one column the tall items $A_1,A_2$ use the same vertical interval. Moving the group containing $A_2$ next to $A_1$ carries the slice $u_2$ with it. The item $B$ and slice $v$ move together. The window stays fixed. Each blue rectangle remains whole.
\end{minipage}
\end{center}\end{minipage}\par
\step{5. Count lanes and verify area}
Within one label record the set of nonfixed low grid intervals crossed by a vertical line away from item sides. This set, called a pattern, is constant between consecutive sides. Give it a vector of counts, one count for each possible low height, at most $J$ coordinates. For example, two disjoint intervals of the same height contribute two to that coordinate. The pattern also retains the positions of all its intervals. Weight each vector by the width over which the pattern occurs. Each weighted count is exactly the fractional width to be supplied at its height.

Use Lemma~\ref{compress} to preserve these widths and the total width of this label using at most $J+1$ patterns. Concatenate the patterns with their new widths. Each one uses its own original grid positions. The reserved rows for fixed items, windows and the tall interval are constant throughout the label. Thus a surviving pattern is legal everywhere in the label. The tall items keep their original order within the label and their full widths. A new pattern boundary may lie below or above the interior of a tall item, but it does not subdivide that item or its row box. A tall row box already spanning several columns is also unchanged. In a column crossed by such a row box, use its grid interval as the single label throughout and perform the same low-pattern compression below and above it. This is the reason for compressing separately inside each label.

Each occupied low interval in a pattern yields a lane. Split its width into equal halves if it exceeds $1/2$. Tile all remaining unreserved elementary rows with empty boxes. At most $2J+J=3J$ boxes result per pattern. Counting a spanning row box in every column only increases the bound. The total is at most
\[
 N+(J/\alpha)B+
 6(1+N+J/\alpha)(1+J^2)\bigl(1+3J(J+1)\bigr)\le K .
\]
The first summand counts the individual low boxes, the second the windows times the number of boxes per window, and the third the number of columns times the number of tall-interval labels per column times the number of boxes per label. In the last factor the one counts the tall row box, and $3J(J+1)$ counts at most $J+1$ patterns with at most $3J$ boxes each. For the last inequality put $X=(1+N)(1+J/\alpha)(1+J^2)$ and $Y=1+3J(J+1)+B$. Then $N\le XY$ and $(J/\alpha)B\le XY$. Since $1+N+J/\alpha\le(1+N)(1+J/\alpha)$, the last summand is at most $6XY$. The sum is at most $8XY\le100XY\le A_0(1+N)$. A tall item belongs to a single row box, so each listed item can be prescribed to that row box.
If the original vertical, horizontal before prefix removal, and small areas are $A_v,A_h,A_s$, respectively, their sum is at most one. Step 1 bounds the rounded vertical area by $HA_v$ and Step 2 bounds the rounded horizontal area by $A_h$. Hence $HA_v+A_h+A_s\le H(A_v+A_h+A_s)\le H$. This proves~\eqref{empty}. All demands came from whole choices, although the proof rearranged slices. The tiling determines an enumerated order of positive separation.
\end{proof}

\section{From fractional choices to whole rows}\label{round}
From here on we use \emph{any} accepted solution. A feasible reference packing is no longer assumed. This change of quantifier is essential because the linear program may find a layout unrelated to the one in Lemma~\ref{witness}.

\subsection{Computing a basic feasible solution}
Freeze all box coordinates and the option totals for vertical width at each height, horizontal height at each type, small area and reserve area. Fixed low widths are constants and can be subtracted. These are at most $J+G+2\le F$ equalities in addition to the $n$ item equations. With the coordinates frozen, all order and prescription constraints are constant. The class equations are preserved by the fixed totals. The only other constraints involving assignments are the small area inequality and the upper bound on the final pile, and their left sides too are fixed. Delete forbidden variables. What remains is a system of equalities and nonnegativity constraints. We seek a basic feasible solution, that is, a vertex of this system~\cite{schrijver}.

\begin{lemma}[Computing an assignment vertex]\label{vertex:common}
Let a nonempty bounded rational polytope be described in $d_{\rm LP}$ variables by linear equalities and inequalities. A vertex can be computed by at most $d_{\rm LP}$ successive linear optimizations over faces, in polynomial time in the binary description length. If the polytope is given by nonnegativity, one item equation per label (each variable belongs to exactly one label), and at most $F$ additional aggregate equalities, at most $F$ labels have more than one positive variable at any vertex.
\end{lemma}
\begin{proof}
Minimize the coordinates successively, fixing the optimum of each before proceeding. The minimizers of a linear functional on a polytope form a face: if a convex combination of two feasible points minimizes the functional, each point with positive coefficient also minimizes it. After fixing all coordinates the face is a singleton, which is therefore a vertex of the original polytope. Each successive optimum is a coordinate of that final vertex. Clear denominators in each row of the original system, and denote by $b_{\rm LP}$ the maximum binary length of its resulting integer coefficients. By Cramer's rule a vertex coordinate has binary length bounded by $O(d_{\rm LP}(b_{\rm LP}+\log(d_{\rm LP}+1)))$, using a linearly independent set of tight equations. This is polynomial in the original binary description length; the successive optima do not cause repeated increases of this bound. Rational LP is polynomial-time solvable~\cite{schrijver}.

For the assignment polytope, suppose that more than $n+F$ variables at a vertex $x$ are positive. Their columns in the equality matrix are linearly dependent, since the rank of the matrix is at most $n+F$. Extend a nonzero dependence vector $v$ by zeros on all nonpositive coordinates of $x$. Then $x\pm\theta v$ satisfy every equality, and for $\theta=\tfrac12\min_{j:v_j\ne0}x_j/|v_j|$ both are nonnegative. They are distinct and have midpoint $x$, a contradiction. Each item equation needs at least one positive variable. Hence at most $F$ labels have multiple positive variables.
\end{proof}
Apply Lemma~\ref{vertex:common} to the frozen assignment system. It gives the desired vertex and at most $F$ split labels.

For prescribed orientations every vertical item has a unique option. Keep every integral choice. If a short item is split, assign it completely to the final pile. This adds at most $F(a^2/F)=a^2$ area, because a larger short item was already required to go there. The demand on each horizontal type and on the empty area can only decrease.

The rotation extension also removes certain short-item demands. Section~\ref{rotations} will establish the same $a^2$ rounding charge and a further charge of at most $a^2$ for changes of orientation. We reserve that further allowance here. Its actual cost is zero for prescribed orientations.
\subsection{Packing short items}
Use the sequential filling rule defined in Section~\ref{geometryintro}. When boxes run out, record the remaining items. Each closed box while items remain has slack strictly below the refused size.

Demand for each horizontal type and small space has only decreased, since fractional short choices went to the reserve and switches created no demand there. Fill horizontal boxes by type in stacks. If a type has leftovers, unused height is below $\tau$ per box of the type. The leftover height is at most this unused height by the demand bound. Since widths are at most one, the lost area summed over types is at most $K\tau$.

Apply the NFDH rule~\cite{coffman} to the small items in nonincreasing height order. In each empty box start a shelf at the bottom, adding items from the left. On horizontal refusal start a new shelf immediately above the previous shelf. If the first item of a shelf cannot fit, advance to the next box with that item. If items remain at the end, a box of width $w$ and height $y$ wasted at most $\sigma y+\tau w$. For $w\le\sigma$ or $y\le\tau$ this covers its area. Otherwise each closed shelf used width at least $w-\sigma$ in items at least as high as the first of the next shelf. The sum of shelf heights including the refused shelf exceeds $y$. Subtracting the first height, below $\tau$, leaves a sum above $y-\tau$. Multiplication gives used area at least $(w-\sigma)(y-\tau)$. Subtract this from $wy$ to obtain the bound. The total remaining area is at most the total waste by~\eqref{empty}.

Send all short leftovers to the reserve. Adding the initial bound, rounding, the reserved orientation allowance and both packing losses gives
\begin{align}
 A_{\rm reserve}
 &\le 3a^2+2\tau+a^2+a^2+K\tau+K(H\sigma+\tau)\notag\\
 &=5a^2+(2+2K)\tau+KH\sigma\le7a^2 .\label{reserve}
\end{align}
For the last two terms, our choice of $\tau$ gave $(2+2K)\tau\le (2+2K_*)a^2/(2+2K_*)=a^2$. The choice of $\sigma$ gave $KH\sigma\le KH a^2/(HK_*)\le a^2$.

\subsection{Width bounds for prescribed orientations}\label{fixedroute}
Place each fixed item in its own box and use sequential filling separately for each other low height. Place the listed tall items first, then fill the residual capacities at each tall height. Call the low and tall items still outside their boxes \emph{leftovers}. Their total areas alone would give insufficient information. We need the following width bounds.

\step{Low items}
At a rounded low height $i$ let $q_i$ be the sum of the widths of all items of width at most $\lambda$, including the ones subsequently fixed by the second test. In the notation of the selection rules $q_i=q_i^0$, because all orientations are prescribed. Wider items at $i$ were placed individually. Each nonfixed item has width at most $\rho q_i$. The sum of the lane capacities for these items equals their total width. Consequently, if items of total width $e_i$ are left over, exactly $e_i$ space is unused in the lanes. If $e_i>0$, every lane was closed on a refusal of width at most $\rho q_i$. Since there are at most $K$ lanes,
\[
 e_i\le K\rho q_i\le \frac{10^{-6}}{J}q_i\le\frac{q_i}{100J}.
\]
This holds also for $e_i=0$. The marked width already placed is $p_i=q_i-e_i$. From $q_i\ge100Je_i$ we obtain $p_i\ge(100J-1)e_i$. Every leftover width is at most $\lambda$. Finally $\delta\sum_i q_i\le1$ by area, since each such rectangle has height at least $\delta$. Hence $\sum_i e_i\le K\rho/\delta\le10^{-6}$. There are no exceptional leftovers.

\step{Tall items}
Let $M$ be the widest unlisted tall width, with value zero when all are listed. After placing the listed items, the sum of residual capacities at each height equals the width of the remaining items of that height. In a class that finishes, no space remains. In every other class, each refused item has width at most $M$, so less than $M$ remains in each closed row box. Let $S_{\rm free}$ be total unused row box width and $U_0$ total width of unplaced tall items. Summing the equalities over heights gives $U_0=S_{\rm free}\le KM$. If this is zero, put all low leftovers side by side above the layout. If it is positive, there must be at least two row boxes. In one row box the equality of capacity and total width would let the entire list fit. Moreover $M$ is positive and is attained by a known unlisted item, which is exactly the hypothesis of Lemma~\ref{donor}.

When there is no tall leftover, the low leftovers have total width less than one and height at most $1/2$ each. They fit in a single row starting at height $H$. This case is complete apart from the final pile of short items. In the rest of the geometric proof suppose $U_0>0$.
\section{Finding a block of whole tall items}\label{block}
Assume $U_0>0$. A \emph{run} is a consecutive list of items in a row placed side by side without gaps. Its horizontal interval extends from the left edge of the first item to the right edge of the last. Then $M>0$ and there are at least two row boxes. We need a row with enough items to fill unused width in other row boxes and enough space nearby to move boxes vertically. Call this row the donor $D$. A box endpoint below means a left or right coordinate of a box, including boxes containing packed small items. Interior edges of individual items inside a box do not count. The reason is that those items travel together with their box.

\step{Roles of the three parts}
In the width transfer the first part is lowered to the floor and supplies space for low leftovers. The last part consists of whole items that can be sent elsewhere. If the donor already has unused space, we may have to take a little more width than the last part alone occupies. The middle part lets us move a boundary farther without touching the first part. We will recompute all positions in the affected suffix. No item of the middle part is shortened.

\par\noindent\begin{minipage}{\linewidth}\begin{center}
\begin{tikzpicture}[x=.94cm,y=.75cm,font=\small]
\draw[ink] (0,0) rectangle (14,1.3);
\fill[ink!20] (2,0) rectangle (7.5,1.3);
\fill[sea!24] (7.5,0) rectangle (10.4,1.3);
\fill[gold!55] (10.4,0) rectangle (12.1,1.3);
\draw[ink] (0,0) rectangle (14,1.3);
\foreach \x in {1,2,3,4.1,5,6.3,7.5,8.35,9.5,10.4,11.3,12.1,13.2}{\draw[ink] (\x,0)--(\x,1.3);}
\draw[fill=ink!6,draw=ink] (1.5,1.65) rectangle (12.8,2.45);
\node at (7.15,2.05){a box spanning the entire run};
\draw[fill=ink!6,draw=ink] (0,1.65) rectangle (1.25,2.45);
\draw[fill=ink!6,draw=ink] (13.05,1.65) rectangle (14,2.45);
\foreach \x in {2,12.1}{\draw[sea,thick,dashed] (\x,-.15)--(\x,2.76);}
\foreach \a/\b/\n in {2/7.5/R,7.5/10.4/b_2,10.4/12.1/b}{
 \draw[<->,ink] (\a,-.27)--node[below]{$\n$}(\b,-.27);}
\node[above,sea] at (7.05,2.5){no other box has a left or right edge inside this interval};
\end{tikzpicture}
\refstepcounter{figure}\label{fig:run}\par\smallskip
\begin{minipage}{.95\linewidth}\small
\textbf{Figure~\thefigure.} The donor is the bottom row. The three colored parts form the run. Fine vertical lines in this row are item sides. Only the left and right sides of other boxes constrain our selection. The gold items form the movable block $B$. The sizes are schematic.
\end{minipage}
\end{center}\end{minipage}\par

The donor may be completely full and may have a different height from every unplaced item. It is chosen for the supply of whole items it can release. We call a requested amount of width a \emph{slack target}. Covering several targets means giving each one a disjoint subset of the block whose total width reaches that target. Overshooting a target is allowed.

\begin{lemma}\label{donor}
Assume $M>0$ is attained by a known unlisted tall item. There exists a row box $D$ in which we can order the initially assigned items so that a consecutive run has no other box endpoint strictly inside its horizontal interval. All its items have the row box height. The run has three successive parts of widths $R,b_2,b$. Denote the last block by $B$. Then
\begin{equation}\label{run}
 b_2\ge b\ge4KM,\qquad R\ge(4K-2)b_2,\qquad R\ge4KJM.
\end{equation}
Whole members of $B$ can cover any list of at most $K$ positive slack targets of total at most $2KM$, allowing overshoot.
\end{lemma}
\begin{proof}
\step{Finding enough wide items in one row box}
Choose a known unlisted item of width $M$. Its class must have more than $PK$ known items, since otherwise every one of them would be listed. The $PK$ listed ones precede it in decreasing width order and therefore have width at least $M$. One row box contains at least $P$ of them since there are at most $K$ row boxes. Put these first, flush left. Form $2K+1$ successive runs of $16K^2$ items. Their interiors are disjoint, and the other boxes have at most $2K$ horizontal endpoints in total. Each endpoint can lie strictly inside at most one run. Even if every endpoint rules out a different run, at least $(2K+1)-2K=1$ remains. Scan the runs and choose the first such interval. Reordering within it preserves its endpoints.

Use the $4K$ narrowest members for $B$, the next $4K$ narrowest for the middle part and all others for the first part. Each of the remaining $16K^2-8K$ widths is at least the largest middle width and therefore at least the middle average $b_2/(4K)$. Multiplying gives
\[
 R\ge(16K^2-8K)\frac{b_2}{4K}=(4K-2)b_2.
\] Also $b_2\ge b\ge4KM$, giving $R\ge4KJM$ because $4K-2\ge J$. To cover slack target $x$, take members until reaching $x$. At most $\lceil x/M\rceil$ are needed. Each such item has width at least $M$, so even the smallest possible choices reach the target in that many steps.

If the positive targets are $x_1,\ldots,x_t$, then
\[
 \sum_{\ell=1}^t\lceil x_\ell/M\rceil
 \le \frac{\sum_\ell x_\ell}{M}+t\le 2K+K=3K<4K.
\]
At every step the number of items needed so far is therefore smaller than the original supply. This proves the simultaneous covering property.
\end{proof}
\clearpage\section{Reconstructing the two-dimensional packing}\label{repair}
\subsection{Sufficient conditions for a repair}
The next theorem separates the geometry from the scale choices. One can start here with a drawing of a partial packing. In this section the word \emph{width} of a set of items means the sum of their widths, even when they are in different rows.

\begin{theorem}[Repair of a partial packing]\label{repairtheorem}
Let $K\ge2$ and $H\ge1$. Consider a partial packing in at most $K$ disjoint boxes inside $[0,1]\times[0,H]$. All disjointness conditions concern interiors. The items to be packed by this theorem consist precisely of the contents of the boxes, the unplaced tall items and the unplaced low items (the low leftovers). Any separate short-item pile will be handled later. Here $h_D$ denotes the height of the donor row box $D$ identified in the second condition. Write $w_D$ for its original width. The following hypotheses suffice.
\begin{enumerate}
\item \textbf{Tall rows.} There are at least two tall row boxes. Each is a row of items of its row box height in $(1/2,1]$. The row box projections on the horizontal axis are disjoint, and the closed vertical interval of each contains $m=H/2$. Every unplaced tall item has the height of some row box. The total unplaced tall width $U_0$ is at most the sum $S_{\rm free}$ of unused row box widths.
\item \textbf{Donor and block.} In one row box $D$, called the donor, the assigned items have been ordered flush left without internal gaps. Some consecutive run has no left or right endpoint of another box strictly inside its horizontal interval. It consists, in order, of a first part of width $R$, a middle part of width $b_2$ and a last block $B$ of width $b$. We have $b_2\ge S_{\rm free}$ and $b\ge S_{\rm free}>0$. If there are $n_B$ tall row boxes, whole members of $B$ can be distributed to cover up to $n_B-1$ positive slack targets of sum at most $S_{\rm free}$, with overshoot allowed. A target is the unused width $(g_j-a_j)_+$ in a different row box after appending width $a_j$ to a row with unused width $g_j$.
\item \textbf{Low leftovers.} The low leftovers have heights at most $1/2$, individual widths at most $\lambda$, and total width $E\le10^{-3}$. Assume $20K\lambda\le1/10$. Designate some low leftovers, of total width $e^*$, as exceptional. Call all other low leftovers ordinary. Assume $R-e^*>Kb$.
\item \textbf{Marked lanes.} Certain other boxes are marked lanes of width at most $1/2$. Each contains one row of items of its lane height, at most $1/2$, of individual widths at most $\lambda$. For some integer $J\ge1$, at most $J$ marked lanes meet any vertical line away from their endpoints. For each ordinary leftover height $i>h_D-1/2$, the packed width $p_i$ in marked lanes of that height is at least $(2J+1)e_i$, where $e_i$ counts the ordinary leftover width there.
\end{enumerate}
All the items, including those outside the boxes, can then be packed in width one and height at most $2H-1/2$. Boxes other than tall row boxes and the selected exchange lane, if any, may be moved intact. For rational inputs, given the run and its greedy covering rule as in Lemma~\ref{donor}, the construction is polynomial in the description of the partial packing.
\end{theorem}

The hypothesis on covering several targets is stronger than merely having enough total block width. Lemma~\ref{donor} proves it for at most $K$ targets of sum at most $2KM$. Sections~\ref{fixedroute} and~\ref{balancepart} prove $S_{\rm free}\le2KM$, while the number of other tall row boxes is at most $K$. Thus the hypotheses match in both orientation models. The inequality $b\ge S_{\rm free}$ provides space for the unplaced tall items in the exchange. The further bound $b_2\ge S_{\rm free}$ allows the donor to shrink by as much as $b+S_{\rm free}$ in the transfer.

\step{Application to prescribed orientations}
Section~\ref{fixedroute} gives at least two row boxes and $U_0=S_{\rm free}\le KM$. Lemma~\ref{donor} supplies the block and its covering rule, since $n_B-1\le K$ and $S_{\rm free}\le2KM$. Here all low leftovers are ordinary, so $e^*=0$ and $R\ge(4K-2)b_2>Kb$. We have $20K\lambda\le20K\rho\le20c_0<1/10$ and $E\le10^{-6}$. The marked boxes are the nonfixed low rows and the marked individual boxes. Each occupies at least one grid row. Since their interiors are disjoint, at most $J$ meet a vertical line away from endpoints. Finally $p_i\ge(100J-1)e_i\ge(2J+1)e_i$. This verifies every condition for the prescribed case. Allowing nonzero $e^*$ and $S_{\rm free}>U_0$ will be useful with rotations.

Write $h=h_D$, $d=h-1/2$ and $C=H-h$. Thus $0<d\le1/2$. We use an opening of height $d$ in the width transfer and $1/2$ in the exchange.

\subsection{Opening space at a horizontal level}
Choose a level $y_0$ strictly inside the layout away from horizontal box edges. Shift every box beginning above it upward by $s_0$. On a vertical line away from box sides, if a box crosses $y_0$, use as gap bottom its old top. Otherwise use $y_0$. In the first case boxes higher on this line began at or above the crossing box's top and moved up. In the second case every box above the level moved up. Thus the interval of height $s_0$ from the stated bottom is free. Its top is at most $H+s_0$. Checking open horizontal intervals between box edges suffices, because any two-dimensional interior overlap would have positive horizontal length. No old vertical separation is reversed, since the higher box moves at least as far as the lower one on any common vertical line.

At $y_0=m$ use a special convention. Keep all tall row boxes stationary and shift all other boxes beginning at or above $m$. On a line meeting a tall row box take its top as gap bottom, even if the row box only touches the level. All boxes above it move since its top is at least $m$. All boxes below it end at or below its bottom, which is at most $m$, so none move. No second tall row box meets this line. This proves validity also for row boxes beginning or ending exactly at $m$. Elsewhere use the strictly crossing box or $m$ itself as before.

\step{Using disconnected gaps}
Sort the horizontal box endpoints together with $0,1$. Between consecutive endpoints the gap bottom is constant and can be found by testing the midpoint. Excluding at most $K+1$ additional intervals introduces at most $2(K+1)$ more endpoints. The resulting at most $4K+4$ endpoints define at most $4K+3\le20K$ elementary intervals, using $K\ge2$. If the remaining width is at least $1/2$, items of heights at most $s_0$, widths at most $\lambda$ and total width at most $1/10$ fit by sequential filling. Indeed, failure would leave less than $20K\lambda\le1/10<1/2-1/10$ unused, requiring more than $1/10$ packed width. Use each interval's left endpoint and computed gap bottom for its row.

\subsection{The stacking test}
Let $\A$ contain every box other than $D$ whose horizontal interval meets the chosen run in positive length. To check that each spans the whole run, call the run $[x_1,x_2]$ and one such box projection $[l,u]$. Positive intersection means $l<x_2$ and $u>x_1$. If $l>x_1$ or $u<x_2$, a box endpoint would lie strictly inside the run. Hence $l\le x_1$ and $u\ge x_2$. On a line through the run their vertical interiors are therefore disjoint from one another and from $D$. Their heights sum to at most $C$. Imagine stacking them left justified by nonincreasing width from bottom to top in a rectangle of width one and height $C$. For $0<r\le10^{-3}$ put
\[
 U(r)=\sum_{A\in\A:\ w_A>1-r}h_A .
\]
The wider boxes occupy the bottom $U(r)$ units of the stack. All others end at or before $1-r$. Hence the top right rectangle of width $r$ and height $C-U(r)$ is free.

Write $E$ for the width of all low leftovers. If $E\le R$, go directly to the width transfer. Otherwise reserve width $e^*$ in the first part for exceptional leftovers. Put $R'=R-e^*>Kb$ by the third hypothesis. In this case $b<R<E\le10^{-3}$.

Sort ordinary leftovers of rounded height above $d$ by nonincreasing height. Reserve the longest prefix fitting in width $R'$. For every subsequent item let $\ell$ be its height and $r$ the sum of widths from the start of this sorted list through that item, including the reserved prefix. Then $R'<r\le10^{-3}$. Test
\begin{equation}\label{test}
 U(r)+\ell\le C .
\end{equation}
If all tests pass, possibly vacuously, use the width transfer. On failure retain the original partial assignment and use the failing pair in the exchange.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[fill=ink!10] (0,0) rectangle (6,3);
\draw[fill=white] (0,0) rectangle (5.7,.6);
\draw[fill=white] (0,.6) rectangle (5.2,1.25);
\draw[fill=white] (0,1.25) rectangle (3.4,1.95);
\draw[fill=white] (0,1.95) rectangle (2.5,2.55);
\draw[fill=gold!35] (4.2,1.25) rectangle (6,3);
\draw[dashed] (4.2,0)--(4.2,3);
\draw[<->] (4.2,3.2)--node[above]{$r$}(6,3.2);
\draw[<->] (-.18,0)--node[left]{$U(r)$}(-.18,1.25);
\node at (5.1,2.15){free};
\node at (3,-.4){Stack of boxes in $\A$};
\begin{scope}[xshift=7.5cm]
\draw (0,0) rectangle (6,3);
\draw[fill=gold!35] (.25,.3) rectangle (2.5,2.1);
\draw[fill=sea!20] (3.1,1.5) rectangle (5.2,2.4);
\draw[fill=ink!15] (.12,2.5) rectangle (5.9,3);
\draw[dashed,thick,ink] (0,1.8)--(6,1.8);
\node at (1.35,1){$D$};
\node at (4.15,2.08){$L'$};
\node at (3,2.75){wide box};
\node at (3,-.4){Common level after a failed test};
\end{scope}
\end{tikzpicture}
\refstepcounter{figure}\label{fig:test}\par\smallskip
\begin{minipage}{.95\linewidth}\small
\textbf{Figure~\thefigure.} The left picture shows a possible stack with enlarged margins. The right picture uses the original positions before any stacking. The dashed line lies inside both rows.
\end{minipage}
\end{figure}

\subsection{Exchanging two rows after a failed test}
\begin{lemma}[Exchange]\label{exchange}
Under the hypotheses of Theorem~\ref{repairtheorem}, if a test fails at $(r,\ell)$, a marked lane of width greater than $b$ and height at least $\ell$ overlaps the donor in vertical interior. All items of the theorem can then be placed within height $H+1/2$.
\end{lemma}
\begin{proof}
\step{1. Find a lane using the failed test}
Now $U(r)+\ell>C$. Ordinary leftovers of height at least $\ell$ have total width at least $r$, because the sorted prefix through the failing item has this width. Sum the fourth hypothesis of Theorem~\ref{repairtheorem} over the distinct heights occurring in that prefix. For each height the count $e_i$ includes every prefix item of that height, and may include later items of the same height as well. The packed marked width there is at least $(2J+1)r$. At most $J$ marked lanes occur on almost every vertical line. Counting just portions of packed marked items of height at least $\ell$ lying in the two margins of width $r$, their total width is at most $2Jr$ by integration of this count. Equivalently, cut a margin at every item endpoint. On each resulting interval of length $s$ the contribution is at most $Js$. Adding over the two margins gives $J(r+r)=2Jr$. Consequently at least $(2J+1)r-2Jr=r$ remains in $(r,1-r)$. Among at most $K$ lanes one lane $L'$ contains at least $r/K$ of this width. Find it by summing the lengths of intersections of packed marked items with the middle interval, grouped by lane. It has height $\ell'\ge\ell$ and
\[
 w_{L'}\ge r/K>R'/K>b .
\]

\step{2. Find a common level}
Every box counted in $U(r)$ begins to the left of $r$ and ends to the right of $1-r$, as its width exceeds $1-r$ in a unit strip. It is distinct from $L'$ because every marked lane has width at most $1/2$, including each fixed marked item. It meets $L'$ horizontally in positive length and also meets $D$ by definition of $\A$. Its vertical interior avoids both. These wide boxes have mutually disjoint vertical interiors as well. If $I_D,I_{L'}$ denote the vertical intervals, then
\[
 H\ge U(r)+|I_D\cup I_{L'}|
 = U(r)+h+\ell'-|I_D\cap I_{L'}| .
\]
Rearranging and using $\ell'\ge\ell$ gives
\[
 |I_D\cap I_{L'}|\ge U(r)+h+\ell'-H
 \ge U(r)+\ell-C>0 .
\]
Since the boxes have disjoint interiors and we have just proved positive vertical overlap, their horizontal interiors are disjoint. Sort the horizontal edge heights in the overlap together with its ends and take the midpoint between two successive distinct values. This is a common interior level away from every edge.

\step{3. Perform the exchange}
Use the original partial assignment, without appending or changing widths. Open gaps of height $1/2$ at the common level. Both rows stay stationary. Justify the items in $L'$ to the left. Clear its rightmost strip of width $b$ by removing all items intersecting that strip in positive width. Any removed item extending to the left of the strip crosses its left boundary in its interior. Since the row has disjoint horizontal interiors, at most one item can do so. The portions inside the strip have total width at most $b$ and the single outside portion has width at most $\lambda$. Hence the removed width is at most $b+\lambda$. This also applies to a fixed marked lane. Put $B$ at the bottom of the cleared strip. Since $\ell'\ge\ell>d$, its height allowance $\ell'+1/2$ exceeds $h$. In the old position of $B$ in $D$ place all previously unplaced tall items side by side at the donor bottom. Their total width is $U_0\le S_{\rm free}\le b$ and each height at most $1<h+1/2$. The gaps supply both extensions.

Exclude these two strips from the gaps. Since $b<r\le10^{-3}$, remaining width is at least $1-2b>1/2$. Removed marked items and low leftovers together have width at most $b+\lambda+10^{-3}<1/10$ and individual widths at most $\lambda$. To verify the numerical bound, $20K\lambda\le1/10$ and $K\ge2$ imply $\lambda\le1/400$. Adding $2\cdot10^{-3}$ still gives less than $1/10$. Their heights are at most $1/2$. Compute the gap bottoms from the original box tops at the chosen level and reserve those gaps during the lift. Ignore any newly vacated parts. Apply the gap rule. This construction uses height at most $H+1/2\le2H-1/2$, since $H\ge1$.

\end{proof}
\step{Remark: the equivalent order of the two repairs}
The failed test can also be understood by reasoning in the opposite direction. Suppose $E>R$, so $b<R<10^{-3}$. Inspect the marked lanes for one of width at least $b$, height at least $d$ and positive vertical overlap with $D$. Any such lane already allows the exchange, since $d+1/2=h$ and $1-2b>1/2$. If there is none, every stacking test must pass. To see this directly, take any tested prefix. The width count from Step 1 of the exchange produces a lane of width greater than $b$ meeting the middle interval, of height $\ell'\ge\ell>d$. By the assumption it cannot overlap $D$ vertically. The wide boxes avoid both, so $U(r)+h+\ell'\le H$. Subtract $h$ and use $\ell\le\ell'$ to obtain $U(r)+\ell\le C$. Thus one can search for the exchange first. The two orders can give different packings with the same guarantee.

\subsection{Transferring width when every test passes}
\step{1. Compute new widths}
Append every unplaced tall item to any row box of its height. This step modifies a list of labels only. No rectangle has yet been placed outside its row box. Write $a_j$ for the appended width in row box $j$ and $g_j$ for its previous unused width. Thus the new load minus the old capacity is $a_j-g_j$. Put $u=a_D-g_D$. Since $0\le a_D\le U_0\le S_{\rm free}$ and $0\le g_D\le S_{\rm free}$, we have $|u|\le S_{\rm free}$.

The only horizontal interval we can safely shorten lies in the donor. Every other row box must retain at least its original width. We therefore assign block items to fill any slack left after appending, and use any overshoot as a nonnegative width increase.

In row boxes other than $D$ cover the positive slack targets $(g_j-a_j)_+$ with members of $B$. Their sum is at most $\sum_{j\ne D}g_j\le S_{\rm free}$. Give any unused members to an arbitrary other row box. Write $\beta_j$ for the width sent to row box $j\ne D$. Then
\[
 \sum_{j\ne D}\beta_j=b,\qquad
 v_j=a_j-g_j+\beta_j\ge0 \quad (j\ne D).
\]
Row box $j$ needs exactly $v_j$ extra width. A row box with $v_j=0$ can still receive members of $B$.

The width removed from the donor must equal the total growth $t$ of the other row boxes, since we keep the strip width unchanged. From $\sum_j a_j=U_0$ and $\sum_j g_j=S_{\rm free}$ we obtain
\begin{align}
 t=\sum_{j\ne D}v_j
 &= (U_0-a_D)-(S_{\rm free}-g_D)+b\notag\\
 &= b-(a_D-g_D)-(S_{\rm free}-U_0)=b-u-S_0,\label{balance}
\end{align}
where $S_0=S_{\rm free}-U_0\ge0$. This gives two independent checks.
\begin{itemize}
\item The donor load after removing $B$ is $w_D+u-b=w_D-t-S_0$. It fits into width $w_D-t$ with exactly $S_0$ left empty. All previous slack in the complete system has been concentrated in one row box.
\item We have $t\ge0$ by definition and $t\le b-u\le b+g_D\le b+b_2$. A shortage in the donor can require a collapse longer than the block itself. The middle part supplies this extra length.
\end{itemize}
The identity with $S_0=0$ is the special case in which total capacity and total item width agree. In particular no artificial items are needed.

\step{2. Compute horizontal coordinates}
Remove $\A$ with its contents for the stack. If the run ends at $x_R$, take $I=[x_R-t,x_R]$. By~\eqref{balance} it lies in the last two parts. For each $v_j>0$ choose $x_j$ in the interior of row box $j$ distinct from all box endpoints, for example the midpoint of a consecutive endpoint interval inside it. Map old horizontal endpoints $x$ to
\begin{equation}\label{map}
 \phi(x)=x-|I\cap[0,x]|+\sum_{j\ne D:\ v_j>0,\ x_j<x}v_j .
\end{equation}
Here $|\cdot|$ denotes length. For $x<y$ the difference is
\[
 \phi(y)-\phi(x)=(y-x)-|I\cap[x,y]|+
 \sum_{j:\ x\le x_j<y}v_j\ge0 ,
\]
where the sum uses only chosen points. This follows by subtracting the two prefix lengths and cancelling insertions before $x$. Also $\phi(0)=0$ and $\phi(1)=1-t+\sum v_j=1$.

The donor loses $t$ and has no insertion. Its width remains positive since $w_D\ge R+b_2+b$ and $t\le b_2+b$. Every other row box gains exactly $v_j$ since tall projections are disjoint. The case $t=0$ simply leaves all coordinates unchanged. No remaining non-row box meets $I$ in positive length, since it would have belonged to $\A$. Thus each non-row box fits at its old width starting at its mapped left endpoint. Monotonicity preserves horizontal separation, and vertical coordinates have not changed. The map acts on box boundaries. It never stretches an input item.

\step{A numerical check of the signed change}
Suppose the old row box intervals are $[0,.40]$, $[.40,.70]$ and $[.70,1]$. After appending, their loads are $.39,.28,.33$. Moving a block of width $.04$ from the first to the second gives loads $.35,.32,.33$. Here $u=-.01$, so $t=.05$. Collapse $[.35,.40]$ and insert $.02$ at $.55$ and $.03$ at $.85$. Formula~\eqref{map} gives boundaries $0,.35,.67,1$. Collapsing only $.04$ would leave the donor too wide by $.01$. These numbers illustrate the map alone. The examples on pages~\pageref{exone} and~\pageref{extwo} also track all the vertical coordinates.

\step{3. Place the tall items}
Open gaps of height $d$ at $m$. In each other row box, even when $v_j=0$, place all its own-height items, including appends, along its bottom and the received members of $B$ together at the right end. These members have height $h=1/2+d$, while the receiving row box has height greater than $1/2$. If its own height is $h_j$, the highest new top relative to the row box bottom is $\max(h_j,h)$. Since $h_j>1/2$, we have $h-h_j<h-1/2=d$. The gap directly above the row box supplies the difference wherever it is needed.

In $D$ keep all items preceding the run in order, followed by its first part. These intervals are unchanged in length since they precede $I$ and no insertion lies in $D$. Place the middle part and all other remaining items, including appends, in the suffix. Their total is the new donor width minus the retained prefix, the first part and $S_0$, by~\eqref{balance}. Put the spare width $S_0$ at the far right. To be explicit, if the old first part began at $x_F$ and the donor began at $x_D$, its new start is $\phi(x_D)+(x_F-x_D)=\phi(x_F)$. This equality uses the absence of a collapse or insertion between $x_D$ and $x_F$. Even if $I$ cut across a middle item, this refilling uses its full width. Every other box meeting the first part was removed, and separated boxes stay separated under~\eqref{map}. Lower the first part to the floor. Across its width $R$ the available height above it up to $H+d$ is
\[
 H+d-h=H+(h-1/2)-h=H-1/2\ge1/2 .
\]

\step{4. Place the low leftovers and the stack}
Stack $\A$ at $(0,H+d)$ in the tested order. If all low leftovers fit over the floor row, put them side by side there at bottom $h$. Otherwise put the exceptional items and reserved prefix there. For later tested items of widths $w_j$ in test order put the lower left corner at
\[
 \left(1-\sum_{t\le j}w_t,\ H+d+C-\ell_j\right),
\]
where the sum includes only later tested items. It is at most the $r$ used for item $j$. Thus its left edge is at least $1-r$ and its bottom is at least $H+d+U(r)$ by~\eqref{test}. The free rectangle in Figure~\ref{fig:test} contains it. Consecutive placements have disjoint horizontal interiors.

The remaining low items have height at most $d$. Exclude the floor row and each receiving interval of members of $B$ from the gaps. In this case $R<10^{-3}$ because the leftovers did not all fit, and $b<R$ since $R-e^*>Kb$. The available width is at least $1-R-b>1/2$. Recompute the gap intervals from the actual endpoints after the width changes, including the endpoints of the excluded regions. Original non-row box widths can introduce ends different from the mapped right edges. The intervals excluded here are just the first part and at most one received block per other row box. Even if a row box has zero growth, a received item can extend into its gap, which is why its interval is excluded as well. The third hypothesis bounds the total remaining width by $10^{-3}$, so the gap rule applies. The final height before packing the reserve is at most
\[
 H+d+C=H+(h-1/2)+(H-h)=2H-1/2 .
\]

\step{Exhaustion of the cases}
If $E\le R$ there is no test to perform and all low leftovers fit above the lowered row. If $E>R$, the tested list can be empty, in which case every remaining ordinary item outside the reserved prefix has height at most $d$. Otherwise either a strict failure invokes Lemma~\ref{exchange} or every inequality used in the width transfer holds. In each branch every displaced group was assigned once. This proves Theorem~\ref{repairtheorem}.\hfill$\square$

The exchange bound $H+1/2$ is smaller than the transfer bound by $H-1=2a$ in our application. The argument allows the full height $H-h$ for the displaced stack. A uniform improvement would require saving space when this stack is full or avoiding that stack.
\paragraph{Remarks on the hypotheses.} Appendix~\ref{app:counterexamples} gives small examples showing why the covering, margin and signed residual-width assumptions cannot simply be omitted.

\step{Conditions needed when orientations change}
The geometric proof uses the chosen dimensions and the actual partial packing. It makes no reference to the original orientation lists. To apply it after rotations it suffices to check the following facts again.
\begin{enumerate}
\item Every leftover tall height is represented by a surviving row box. When a tall item is left over, there are at least two row boxes and the total unused width covers all unplaced tall widths.
\item A donor can supply the three parts and whole pieces for the slack targets. The proof must also work if the largest relevant width bound comes from a fractional choice.
\item The total width of low leftovers is small. At each ordinary height there is enough packed marked width to find an exchange lane. The exceptional part fits in the first part of the run and leaves more than $Kb$ width there.
\end{enumerate}
The additional area for changes to short orientations must also stay within the allowance in~\eqref{reserve}. This separates the four numerical obligations from the two-dimensional placement.

\clearpage
\section{Allowing quarter turns}\label{rotations}
A rotation can change an item's height class, its width and even the kind of box that can hold it. We keep the grid, the tiling LP and both geometric repairs unchanged. The additional task is to verify the hypotheses of Theorem~\ref{repairtheorem} after choosing one orientation for each item.

At each trial filter the physical orientations before normalization, as in Section~\ref{alg}. Equation~\eqref{rot} relates their two widths to their heights. Build all horizontal types on the full sorted list of eligible orientations before making decisions. An item has at most two orientations of equal area. The area bound of two used to count types therefore remains valid. Identical square orientations are counted once.

\subsection{Choosing which orientations to enumerate}
An \emph{orientation decision} fixes the physical dimensions of an item. A \emph{placement decision} chooses the kind of space in which to pack it. Even after an orientation is fixed a short item can have a choice of placements.

An undecided item with one short and one vertical orientation will be called \emph{mixed} if it passes the width test below. A large number of very narrow items with two vertical choices can also be handled together. We use \emph{count} for the sum of their assignment weights, so a group of $m_G$ items has total count $m_G$ across its choices.

The following constants separate groups whose individual choices can be enumerated from groups that supply enough total width for a repair.
\begin{align*}
 L_0&=10^6K_*^5,& \eta&=a^2/(J+1),& \zeta&=\min(\eta/L_0,\lambda_{\min}\eta),\\
 B_0&=\lceil2L_0/\delta\rceil,& C_0&=\lceil10^5JK_*/\delta\rceil,& E_0&=B_0+JC_0+F,\\
 N_{\rm group}&=\left\lceil10^6J(E_0+K_*+C_0)/\delta\right\rceil.&&&&
\end{align*}
Set $Q_0=\max(1/\lambda_{\min},10^8(E_0+JK_*+K_*))$. Enumerating an item branches over its remaining choices. Never reopen a decision in this enumeration.

\begin{center}\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.17\linewidth}p{.37\linewidth}p{.39\linewidth}@{}}
\toprule
Parameter & What it controls & Inequality needed later\\\midrule
$L_0$ & Width supply for finding a block from narrow items & $(L_0-3K)/K\ge10^6K^4-3$\\
$\eta$ & Total cost of removing small mixed contributions & $J\eta\le a^2$\\
$\zeta$ & Maximum mixed vertical width & $\eta\ge L_0\zeta$ and $\zeta\le\rho\eta$\\
$B_0$ & Tall count sufficient to keep a group & $\delta B_0\ge L_0$\\
$C_0$ & Low count sufficient to pay for rounding & $\delta C_0\ge10^5JK_*$\\
$E_0$ & Number switched to low leftovers & $B_0+JC_0+F=E_0$\\
$N_{\rm group}$ & Size above which one alternative survives & $N_{\rm group}/2>\max(B_0,C_0)$ and $2E_0/(\delta N_{\rm group})\le2\cdot10^{-6}/J$\\
$Q_0$ & Aspect ratio above which both vertical widths are tiny & $1/Q_0\le\lambda_{\min}$ and $(2KJ+E_0)/Q_0\le2\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\end{center}
We spend the area budget first, then control items with a short alternative, and finally use multiplicities when neither alternative is short.
\begin{enumerate}
\item Fix unique orientations. Enumerate undecided items of area greater than $a^2/F$. There are at most $F/a^2$ such items by area. Any short orientation above this area threshold must go to the reserve, even if unique, since $w\le1$ and $\tau\le a^2/(2+2K_*)<a^2/F$.
\item For items with one short and one vertical orientation, enumerate those of vertical width greater than $\zeta$. Each has area greater than $\delta\zeta$, so there are at most $1/(\delta\zeta)$. Call the remaining undecided items of this form \emph{mixed}.
\item For undecided items with two vertical options, if $z_{\rm phys}\ge1/Q_0$ enumerate all. By~\eqref{rot} each has area at least $\delta^2/Q_0$. Otherwise group them by the unordered pair of rounded heights, allowing equal heights. Enumerate all groups of size at most $N_{\rm group}$, covering at most $J^2N_{\rm group}$ items. Let $\V$ consist of the remaining groups. Both widths in $\V$ lie in $[\delta z_{\rm phys},z_{\rm phys}]$ by~\eqref{rot}.
\end{enumerate}

\begin{lemma}[Orientation enumeration]\label{orientation}
The rules branch on at most
\[
 F/a^2+1/(\delta\zeta)+Q_0/\delta^2+J^2N_{\rm group}
\]
items. Every feasible reference packing agrees with one branch. After the decisions, every undecided item has area at most $a^2/F$ and belongs to exactly one of three classes. It has two short orientations, it is mixed, or it belongs to $\V$. Every remaining vertical orientation of an undecided item has width at most $\lambda_{\min}$.
\end{lemma}
\begin{proof}
Each orientation has the same area as its original rectangle. Since total area is at most one, dividing by the minimum area in each of the first two rules gives the first two summands. In the third rule both heights in~\eqref{rot} are at least $\delta$, so the area is $z_{\rm phys}yy'\ge\delta^2/Q_0$ when $z_{\rm phys}\ge1/Q_0$. Otherwise there are at most $J^2$ height pairs and we enumerate at most $N_{\rm group}$ items per small group. These are counts of items selected by deterministic tests. There is no search over subsets of labels. At each decision the orientation used by a feasible packing is among the alternatives, so following it preserves one branch. The three remaining cases correspond to zero, one and two vertical orientations. The last two have widths bounded by $\zeta\le\lambda_{\min}$ and $z_{\rm phys}<1/Q_0\le\lambda_{\min}$ respectively.
\end{proof}

Apply the two low selection rules and the tall listing rule to the known items only, including those just decided. Mark all undecided low options as well. Each has width at most $\lambda$. The tiling proof of Lemma~\ref{witness} now follows the reference orientations in the chosen branch. Its prefix shift uses the full order as proved there. All fixed and listed labels are known, so a variable orientation never has an individual prescription.

\subsection{Rounding and changing orientations}
Freeze the same aggregate totals as in Section~\ref{round}. In particular the individual low boxes still contain their fixed items and listed widths still fit their prescribed row boxes. There is one extra issue. A fractional contribution can be so small that keeping its row gives no useful supply for an exchange. We remove just such contributions according to the rules below.

The low leftovers now include items deliberately set aside during a change of orientation.

If an item has only one positive assignment, keep it. For an item with several positive choices take an assignment of positive weight to a short option if possible and send it to the reserve. Otherwise take a positive low choice if possible, and otherwise a narrowest tall option of positive weight. Break all ties by input order. Added reserve area is at most $F(a^2/F)=a^2$ since larger items were decided completely.

Maintain two different records. First, let $x=(x_{jo})$ be the vertex of the frozen assignment polytope, which is never modified. Counts such as the fractional number of labels at a height always use $x$. Second, let $\widetilde x_{jo}$ be $x_{jo}$ if that vertical contribution has not been erased, and zero otherwise. The surviving fractional width of class $i$ is $\sum_{(j,o):\,\operatorname{height}(j,o)=i}w_{jo}\widetilde x_{jo}$. For a low class the marked part of this sum is the quantity $q_i$ defined in Section~\ref{round} and recalled in the next subsection. Third, let the selected orientation of item $j$ be the actual whole-item choice, which may change under the switches described below. The sum of the fractional coordinates in the second record is not an item assignment and need not be one. To \emph{erase} a group of vertical contributions at a height, set their second-record values to zero and subtract their weighted widths from the corresponding capacities. Shrink the corresponding nonfixed lanes or tall row boxes from the right, one at a time, never going below the sum prescribed in a row box. The erased options have no prescriptions, so the available reduction is at least the required amount by the width equations. Remove zero-width boxes. Keep all original empty boxes. The layout now needs only disjointness. Never renormalize weights after erasure.

\step{Mixed items}
For each vertical height where the mixed vertex width is below $\eta$, erase that contribution. Switch each selected mixed vertical item there to its short orientation and send it to the reserve. Any mixed item with positive short weight has already been assigned its short orientation. Thus selected mixed vertical width before switching is at most the vertex width, and area is at most width since heights are at most one. This costs at most $J\eta\le a^2$. At any surviving mixed height the mixed total is at least $\eta$ and each width at most $\zeta\le\rho\eta$.

\step{Items in $\V$}
A fractional count means the sum of option weights, including ones. If the total count of tall options in $\V$ is at least $B_0$, call the case abundant and retain all $\V$ contributions. Otherwise erase all tall contributions of $\V$ and those at each low height with $\V$ count below $C_0$. Switch each selected erased item to its other orientation and record it as an \emph{additional low leftover}, outside the lanes. These switches and the mixed switches may use a physically allowed alternative of zero vertex weight.

To verify the rule in the latter case, every group has more than $N_{\rm group}$ members and contributes its full count across its two heights. To see where a switched item goes, fix its group of size $m_G>N_{\rm group}$ and two distinct rounded heights $i,i'$. Let $c_G(i)$ denote the mass assigned by this group to $i$. Summing the item equations over the group yields
\[
 c_G(i)+c_G(i')=m_G,\qquad c_G(i')=m_G-c_G(i).
\]
If both heights were tall, the group's tall mass alone would exceed $B_0$. When a tall contribution at $i$ is erased, $c_G(i)$ is at most the total tall mass, which is below $B_0$. Therefore $c_G(i')>N_{\rm group}-B_0$. If instead a low contribution at $i$ is erased, its total class mass in $\V$ is below $C_0$, giving $c_G(i')>N_{\rm group}-C_0$. Both bounds exceed $N_{\rm group}/2$, which exceeds $B_0$ and $C_0$. Height $i'$ cannot be tall, because its mass would contradict the branch assumption. As a low height its mass exceeds the threshold for erasure. It therefore survives. If the two heights coincide the full group count is there and erasure is impossible. The erased mass has two sources. The total tall mass is below $B_0$ and there are at most $J$ erased low classes, each contributing less than $C_0$. Thus the erased count is at most $B_0+JC_0$. Each of at most $F$ fractional items increases its selected erased count by at most one, so at most $E_0$ additional leftovers arise.

\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.2\linewidth}p{.35\linewidth}p{.375\linewidth}@{}}
\toprule
Original choices & Whole-item decision & Quantity charged\\\midrule
Known vertical & Keep the sole orientation. & Ordinary row refusals only.\\
Only short & Keep an integral assignment. Send a split item to the final pile. & Area of split items across all classes is at most $a^2$.\\
Mixed & Prefer a positive short choice. Switch a selected vertical item if its mixed contribution group is erased. & At most $J\eta$ further area. Surviving vertical widths are at most $\zeta$.\\
$\V$, abundant & Prefer a positive low option, otherwise a narrowest positive tall one. & The tall total cannot increase. Some low heights need separate space.\\
$\V$, other case & Use the same preference, then switch any selected erased choice. & At most $E_0$ extra low leftovers. No tall contribution survives in $\V$.\\
\bottomrule
\end{tabular}
\end{center}
The two area charges are precisely those reserved in the short-item analysis. No switch adds a demand to a horizontal stack or a small-item box. Consequently the same proof gives~\eqref{reserve}.

\subsubsection*{A vertex with half of a tall rectangle}
It is worth seeing why a fractional choice can occur at a vertex. Take $W=T=1$ at the first scale pair and choose a positive rational
\[
 \mu<\min\{\tau,\zeta,\eta,a^2/F\}.
\]
One item can be $\mu\times .8$ or $.8\times\mu$. The second is fixed at $(\mu/2)\times .1$. The first is a mixed item. The second is known low, marked because $\mu/2<\zeta\le\lambda_{\min}\le\lambda$, and given an individual box because it is the only member of its height and $\rho<1$. The heights $.8$ and $.1$ are grid heights at this first scale.

Try a tall row box starting at the origin with height $.8$. Place the fixed box directly above it, and tie both left and both right edges of the two boxes. Tile the rest by two empty boxes, one above the fixed box and one to the right of this column. The individual low box has immutable width $\mu/2$. Since the guessed weak order ties both its left and right sides to those of the tall row box, its width forces the tall row box to have the same width, even though the other empty boxes could otherwise change their widths. Use no horizontal box. If $x$ is the tall weight, the tall width equation and the item equation now read
\[
 \mu x=\mu/2,\qquad x+x_{\rm reserve}=1 .
\]
The horizontal choice outside the reserve has weight zero because there is no box of its type. Thus $x=x_{\rm reserve}=1/2$. After the coordinates have been frozen as in Section~\ref{round}, this is the unique feasible assignment for these two labels, hence a vertex of the assignment polytope (not an assertion about all vertices of the unfrozen layout LP). The reserve area is $.4\mu$, within the bound. Rounding chooses the entire short rectangle for the reserve. The mixed tall contribution $\mu/2$ is below $\eta$ and is erased. Its row box vanishes, and the known low item stays in its own box. There is no tall item left to repair. This illustrates both why a vertex can be fractional and why only the surviving widths count when locating a donor.

\subsection{Unplaced low items by height}
Place each fixed item in its box. At each low height $i$ fill nonfixed lanes left to right with the surviving selected items, using the sequential rule. Write
\begin{center}\small
\begin{tabular}{cl}
\toprule
$q_i$ & surviving fractional marked width, including fixed marked items\\
$p_i$ & packed marked width, including fixed marked items\\
$a_i'$ & width of additional leftovers switched into height $i$\\
$e_i$ & width of all unplaced low items at $i$, including $a_i'$\\
\bottomrule
\end{tabular}
\end{center}
Let $z=z_{\rm phys}$ if $\V\ne\varnothing$ and zero otherwise. Let $z_i=z$ if $\V$ has positive surviving fractional width at $i$, and zero otherwise. Put $m_i=\max(\rho q_i,z_i)$.

A height is \emph{exceptional} if the case is abundant and $z_i>\rho q_i$. All other heights are \emph{ordinary}. A leftover inherits the designation of its height. Write $e^*$ for the sum of the exceptional leftover widths. Here $q_i^0$ counts only known marked items, whereas $q_i$ also counts surviving fractional contributions from undecided items. No known item was erased, so $q_i\ge q_i^0$. Equality holds for prescribed orientations but is unnecessary here.
\begin{lemma}\label{low}
All low leftovers have width individually at most $\lambda$ and together less than $10^{-3}$. The total exceptional width $e^*$ is at most $2KJz$. At each ordinary height,
\begin{equation}\label{many}
 p_i\ge(100J-1)e_i .
\end{equation}
\end{lemma}
\begin{proof}
Every item eligible for a nonfixed lane at height $i$ with positive surviving weight has width at most $m_i$. Indeed, known nonfixed widths are at most $\rho q_i^0\le\rho q_i$ because the fixed marked items remain counted. Surviving mixed widths are at most $\rho\eta\le\rho q_i$. The remaining possibilities come from $\V$ and have width at most $z_i$. All leftovers are marked, including switched low items, so each width is at most $\lambda$.

Exclude additional leftovers for the moment. For an integral vertex item the selected and fractional contributions agree after erasures, since erasure removes both contributions. For each of the at most $F$ other items the contributions to class $i$ both belong to $[0,m_i]$. Hence the selected marked total excluding additional leftovers differs from $q_i$ by at most $Fm_i$. Let $Y_i$ be this selected total. Let $s_i$ be the empty width in marked lanes, including zero empty width in the fixed marked boxes. Their capacity is $q_i$, so $p_i=q_i-s_i$. The unplaced width before including the additional leftovers is
\[
 e_i-a'_i=Y_i-p_i=Y_i-q_i+s_i .
\]
If this width is positive, every nonfixed lane was closed on a refusal of width at most $m_i$. Thus $s_i\le Km_i$. Substituting $Y_i-q_i\le Fm_i$ gives $e_i-a_i'\le(K+F)m_i$. This inequality also holds when $e_i-a_i'=0$, even if the empty space is then large. Since $p_i=Y_i-(e_i-a_i')$ and $Y_i\ge q_i-Fm_i$, we have proved
\begin{equation}\label{slack}
 e_i\le(K+F)m_i+a_i',\qquad p_i\ge q_i-Fm_i-e_i .
\end{equation}
Area gives $\sum_i q_i\le1/\delta$, since every such fractional width had original height at least $\delta$. Using $m_i\le\rho q_i+z_i$, $F\le K$ and $\sum_i a_i'\le E_0 z$ yields
\[
 \sum_i e_i\le2K\rho/\delta+(2KJ+E_0)z
 \le 2\cdot10^{-6}+2\cdot10^{-8}<10^{-3}.
\]
Here $K\rho\le c_0$ and positive $z$ is below $1/Q_0$. Exceptional heights have $m_i=z$ and $a_i'=0$, giving $e^*\le2KJz$.

For ordinary heights in the abundant case $m_i=\rho q_i$ and $a_i'=0$. In the other case $z_i>0$ implies $q_i\ge\delta C_0z$ since at least $C_0$ fractional members of width at least $\delta z$ survived. Also $a_i'>0$ implies $q_i\ge\delta N_{\rm group}z/2$ by the switch count. To substitute these estimates, write $m_i\le \rho q_i+z_i$. When $z_i$ needs to be counted in the nonabundant case, $z_i=z\le q_i/(\delta C_0)$. When $a_i'>0$ we have $a_i'\le E_0 z\le 2E_0q_i/(\delta N_{\rm group})$. In the abundant case at an ordinary height the term $\rho q_i$ already equals $m_i$. Thus in either case we can use
\[
 (K+2F)m_i+a_i'
 \le q_i\left((K+2F)\rho+\frac{K+2F}{\delta C_0}+\frac{2E_0}{\delta N_{\rm group}}\right).
\]
Using $F\le K\le K_*$, $K\rho\le c_0$ and the definitions of $C_0$ and $N_{\rm group}$ bounds the three coefficients separately.
\[
 (K+2F)\rho\le3\cdot10^{-6}/J,\quad
 \frac{K+2F}{\delta C_0}\le3\cdot10^{-5}/J,\quad
 \frac{2E_0}{\delta N_{\rm group}}\le2\cdot10^{-6}/J .
\]
Their sum is below $1/(100J)$. Thus~\eqref{slack} gives $e_i+Fm_i\le(K+2F)m_i+a_i'\le q_i/(100J)$. In particular $q_i\ge100Je_i$, and $p_i\ge q_i(1-1/(100J))\ge(100J-1)e_i$.
\end{proof}

\subsection{Total unplaced tall width}\label{balancepart}
The next argument only uses the inequality that actual total tall width does not exceed available width. Keeping the slack explicit will also explain the sign of the horizontal displacement in the first repair.

Compute $M$ as the maximum of zero and the following applicable entries.
\begin{itemize}
\item Include the largest known unlisted tall width, if any.
\item Include $\zeta$ only if mixed tall width survives at some height.
\item Include $z$ in the abundant case.
\end{itemize}
Every surviving unlisted tall option and every chosen unlisted tall item has width at most $M$. A listed item can be wider. Its position in the initial assignment is prescribed.

\step{Computing $M$ after erasure}
Imagine a mixed item which has vertex weight $1/2$ on a tall option of width $\mu<\eta$ and weight $1/2$ on a short option. Suppose it is the only mixed tall option at its height. Its width contribution $\mu/2$ is erased and the actual item goes to the reserve. If all other tall items are listed, and $\V$ is empty, the surviving value of $M$ is zero. Using $\zeta$ from the old record would incorrectly suggest a supply of mixed tall items.

\begin{lemma}[Total tall width does not increase]\label{tall:width:nonincrease}
After the whole-orientation choices and erasures, the total width of the selected tall items is at most the sum of the surviving tall row box capacities.
\end{lemma}
\begin{proof}
The comparison is with the surviving fractional record $\widetilde x$ from Section~\ref{rotations}: its total tall width equals the sum of the resized tall row box capacities by the original width equations and the definition of erasure.
\begin{enumerate}
\item A known tall item contributes exactly its width to both sides.
\item A mixed item with any positive short weight chooses short. With no positive short weight the tall orientation, if present, has weight one. Its width is either kept on both sides or erased on both sides.
\item In the nonabundant case all tall contributions of $\V$ have been erased and no member of $\V$ remains tall. In the abundant case, a positive low option makes the selected tall width zero. If all positive options are tall, the chosen width is their minimum, at most their weighted average.
\end{enumerate}
Adding these per-item inequalities gives the assertion. Individual height classes may nevertheless have surpluses.
\end{proof}

\step{A bound on total class shortages}
Let $c_i$ be the sum of surviving row box widths at tall height $i$, and $w_i$ the width demanded by actual tall items of this rounded height. For item $j$ write $u_{ji},v_{ji}$ for its fractional and actual tall widths in this class. For an item integral at the vertex they agree after erasures. For each of the other at most $F$ items, each vector is nonnegative with sum at most $M$. Indeed the fractional vector is a weighted sum of widths at most $M$ with total weight at most one. The actual vector has at most one nonzero entry. At every class the positive part of a sum is at most the sum of the positive parts, since deleting negative summands can only increase the sum. Therefore
\begin{align}
 \sum_i(c_i-w_i)_+
 &=\sum_i\left(\sum_j(u_{ji}-v_{ji})\right)_+ \notag\\
 &\le\sum_{j\ {\rm fractional}}\sum_i(u_{ji}-v_{ji})_+
 \le\sum_{j\ {\rm fractional}}\sum_i u_{ji}\le FM .\label{shortage}
\end{align}
Interchanging $u$ and $v$ proves the reverse one-sided bound. The factor here is $F$ rather than $FJ$ because we first sum each fractional item over \emph{all} heights. Its assignment weights sum to one, so even if its two orientations belong to different tall heights, its entire contribution to this sum is at most $M$.

\step{Fill each height separately}
Put the prescribed items in their row boxes. Use sequential filling on the residual widths of the row boxes of each class. Let $g_j$ be the width left empty in row box $j$ and let $W_{\rm used}$ be the total width of assigned tall items. Write $S_{\rm free}=\sum_jg_j$ and let $U_0$ be the total width of unplaced tall items. Then
\[
 S_{\rm free}=\sum_i c_i-W_{\rm used},
 \qquad U_0=\sum_i w_i-W_{\rm used}.
\]
Subtracting cancels $W_{\rm used}$. In particular the slack
\begin{equation}\label{globalSlack}
 S_0=S_{\rm free}-U_0=\sum_i c_i-\sum_i w_i\ge0
\end{equation}
is allowed to be positive. In a class with leftovers every row box was closed by a refusal of an item of width at most $M$, so its unused width is less than $M$. In a class without leftovers the unused width is exactly $c_i-w_i$. The former classes together use at most $K$ row boxes and the latter unused widths sum to at most $FM$ by~\eqref{shortage}. Thus
\begin{equation}\label{deficit}
 0\le U_0\le S_{\rm free}\le KM+FM\le2KM .
\end{equation}
Every actual tall height has a row box, because a selected tall option had positive weight at that height and survived erasure. No switch produces a tall item. With only one row box all tall items consequently have the same class and fit by the total inequality. If $U_0=0$, leave the unused widths alone and put all low leftovers side by side at height $H$. Their width is less than one by Lemma~\ref{low}, and their height is at most $1/2$. This includes the cases of no row boxes and of $M=0$.

\subsection{Completing the block argument for rotations}
If $U_0=0$ the one-row construction still applies. Otherwise $M>0$. When a known unlisted item attains $M$, Lemma~\ref{donor} applies without change. The following lemma covers the other possibility.
\begin{lemma}\label{narrow}
If $U_0>0$ and no known unlisted width equals $M$, the entire conclusion of Lemma~\ref{donor} still holds for the surviving assignment.
\end{lemma}
\begin{proof}
If $M=\zeta$ is supplied by mixed choices, the surviving unlisted width is at least $\eta\ge L_0 M$. If $M=z$ is supplied by abundance, that width is at least $B_0\delta z\ge L_0M$. The fractional width here counts only surviving unlisted tall choices. The known listed items keep their full widths in this initial assignment. Subtract their same total from the fractional and selected tall widths. The resulting difference is at most $FM$ by~\eqref{shortage}, since the total shortage is at most the sum of the positive shortages. Next subtract the unplaced width $U_0\le 2KM$. Thus the assigned unlisted width is at least $(L_0-F-2K)M\ge(L_0-3K)M$. Since $F\le A_0\le K$, the last inequality loses at most $3KM$ in all. By averaging, some row box contains assigned unlisted width at least $(L_0-3K)M/K$. Put it first. End each successive run as soon as its width reaches $100K^2M$. Each width is at most $M$, so a run uses at most $(100K^2+1)M$. There is enough for $2K+1$ runs since
\[
 (2K+1)(100K^2+1)\le303K^3<10^6K^4-3\le(L_0-3K)/K .
\]
Choose an endpoint-free interior as before. Collect members up to the first total at least $4KM$ for $B$, then up to the first total at least $b$ for the middle. Now $b\le(4K+1)M$ and $b_2\le(4K+2)M$. The remainder satisfies
\[
 R\ge(100K^2-8K-3)M\ge 89K^2M .
\]
This exceeds both $(4K-2)(4K+2)M$ and $4KJM$. For each positive slack target take successive items until reaching it. The last item has width at most $M$, so the overshoot per completed slack target is at most $M$. The process cannot run out midway. Otherwise the items used for completed slack targets have total width at most their targets plus $KM$, and those consumed for the failed slack target weigh less than its target. All of $B$ would then weigh less than $2KM+KM=3KM$, contrary to $b\ge4KM$. Reorder the three parts inside the chosen run, placing the remainder first, the middle part next and $B$ last. The two endpoints of the run and all other boxes are unchanged.
\end{proof}
\step{Checking the hypotheses for our algorithm}
The tally in~\eqref{deficit} and Lemmas~\ref{donor} and~\ref{narrow} give $b_2\ge b\ge4KM\ge S_{\rm free}$. The covering guarantee in Lemma~\ref{donor} is sufficient since $n_B-1\le K$ and $S_{\rm free}\le2KM$. The box restrictions came from the linear program. Removal of width cannot introduce an intersection. Marked lanes have positive grid heights, so at most $J$ occur on any vertical line away from endpoints. Moreover $20K\lambda\le20K\rho\le20c_0\le1/10$. Lemma~\ref{low} gives $p_i\ge(100J-1)e_i\ge(2J+1)e_i$ since $J\ge1$. In the abundant case $z\le M$, so $e^*\le2KJz\le2KJM\le R/2$ by~\eqref{run}. Otherwise $e^*=0$. Finally $R/2\ge(2K-1)b_2>Kb$ since $K>1$. These implications are the only use of the numerical scale estimates in the repair.
\section{Completion and approximation guarantee}\label{end}
Shrink rounded vertical heights and horizontal widths to their true normalized dimensions in the chosen orientation, keeping lower left corners. This takes subsets and preserves disjointness. Each item has now either been placed or belongs to the reserve. In particular a switched item was removed from its old assignment, and an item relocated in either construction has only its new position.

Above the constructed height stack reserve items of width greater than $1/2$ separately. For each such item $h<2wh$. Pack the remaining short items in the reserve by shelves of width one in nonincreasing height order. The first shelf has height at most $\delta\le a$. Each closed shelf used at least half the width because the refused item has width at most half. Its items are at least as high as the first item of the next shelf. Thus each subsequent shelf height is at most twice the preceding shelf's used area. Sum over shelves, charging each preceding shelf once. Including the wide items,~\eqref{reserve} gives additional height at most
\[
 a+2A_{\rm reserve}\le a+14a^2\le2a
\]
since $14a\le1$. In every case the normalized height is at most
\[
 2H-1/2+2a=2(1+2a)-1/2+2a=3/2+6a .
\]

After rescaling, check that each input label appears exactly once, with allowed dimensions, $0\le X_j\le W-u_j$, $Y_j\ge0$ and $Y_j+v_j\le(3/2+6a)T$. For every pair $j,t$ verify at least one of
\[
 X_j+u_j\le X_t,\quad X_t+u_t\le X_j,\quad
 Y_j+v_j\le Y_t,\quad Y_t+v_t\le Y_j .
\]
These comparisons suffice because two open axis-parallel rectangles intersect precisely when both open coordinate intervals intersect.

The first candidate at least $\OPT$ admits a feasible reference packing and succeeds by Lemma~\ref{witness} and the reconstruction. It is at most $(1+a)\OPT$ since either it is the lower bound or its predecessor was below $\OPT$. Earlier success is harmless. Hence the returned height divided by $\OPT$ on a nonempty instance is at most
\[
 (1+a)(3/2+6a)=3/2+(15/2)a+6a^2
 \le3/2+8a\le3/2+\eps .
\]
Here $6a\le1/2$ and $8a=8/(100k)\le\eps$. No monotonicity of the trial algorithm is required.

\subsection{Counting the final containers}\label{containers}
We now prove Theorem~\ref{structure}. A box used in the search might have changed width, moved or been split. We therefore count the actual groups after repair. For the finite list of scales define
\[
 K_{\max}(k)=\max_{\delta,\alpha}K_*(a,\delta,\alpha),
 \qquad g(k)=8K_{\max}(k)+8 .
\]
This is independent of the number and dimensions of the input items.

\step{The contents of an untouched box}
A vertical box is one row. A horizontal box is a stack at its original left edge. Each originally empty box receives a consecutive segment of the height-sorted small items. Restarting NFDH in that box on just this segment reproduces those shelves. A box that moved intact has the same internal description. Discard boxes without items. In particular every item of normalized height at least $a$ is vertical, since $\delta\le a$.

\step{No tall items left over}
There are at most $K$ boxes, one extra row for the low leftovers, and at most two final containers for the reserve. The wider reserve items form one stack and the others one NFDH packing.

\step{Width transfer}
Let $t_B$ be the number of tall row boxes. Count the following groups before adding the two reserve containers.
\begin{enumerate}
\item Keep at most $K-t_B$ non-row box boxes, including every individual box moved to the stack of height $C$.
\item Split the donor into a prefix, a lowered first part and a suffix, omitting empty parts. Each other row box contributes at most two rows, one for its original height and one for the received members of $B$. Separate these rows horizontally, so the gap above the original-height row remains available. Together with the non-row boxes this costs at most $K-t_B+3+2(t_B-1)=K+t_B+1\le2K+1$ containers.
\item Count one row above the lowered part. The later tested items are consecutive in order of nonincreasing rounded height. Group equal rounded heights. Each group is one row, since the items have a common top and equal rounded heights and hence a common bottom. Its bounding rectangle before shrinking is the union of its items. Thus no new overlap is introduced by this grouping. This adds at most $1+J$ containers.
\item There were at most $2K$ box endpoints and two walls before excluding intervals from the gaps. Excluding at most $K+1$ intervals introduces at most $2(K+1)$ more endpoints. At most $4K+4$ endpoints give at most $4K+3$ elementary intervals and hence that many gap rows.
\end{enumerate}
Using $J\le K$ and adding the two reserve containers gives at most $2K+1+1+J+4K+3+2\le7K+7$.

\step{Exchange}
The donor becomes at most three rows, one on each side and one for the inserted items. The other lane becomes at most two rows. All of these groups have a common bottom within their own row. An inserted row of varying heights can use a bounding box up to its largest height because its full reserved strip is free to that height. Counting the unchanged boxes gives at most $K-2+3+2=K+3$. With the gap rows and reserve this is at most $K+3+4K+3+2=5K+8$.

In both repairs, all new containers are subsets of the disjoint regions reserved in the construction. Shrinking at fixed lower left corners preserves every row and stack. Shelf items had their true sizes all along. Rescaling maps rectangles to rectangles and preserves disjointness. Each count is at most $g(k)$. The trial-height bound above and the computation bound in Section~\ref{time} complete the proof.\hfill$\square$

\section{Running time in the binary model}\label{time}
We give the count separately for the combinatorial choices, linear programming and reconstruction. An operation on a rational is charged according to its bit length.

\step{Trials and scales}
Since $T_{\max}/T_{\min}\le n$, at most $1+\lceil\log n/\log(1+a)\rceil$ trials suffice. Integrating $1/(1+x)\ge1/2$ from zero to $a$ gives $\log(1+a)\ge a/2$. Each trial height has bit length $O(L+(1+k\log n)\log(2k))$ by writing out powers of $(100k+1)/(100k)$. All $(a^{-2}+1)^2$ scale pairs and every dyadic search bound are computable from $k$ alone. The formulas use only finite rational operations, integer rounding and finite integer powers. Their maximum generation time and encoding length are therefore computable functions of $k$.

\step{Branch count}
For a given pair the orientation enumeration uses at most $2^g$ branches where
\[
 g=\left\lceil F/a^2+1/(\delta\zeta)+Q_0/\delta^2+J^2N_{\rm group}\right\rceil .
\]
Selecting individual items uses deterministic tests in Lemma~\ref{dyadic}. There are at most $JPK$ listed labels, each with at most $K$ destinations. A generous bound for box descriptions and destinations is
\[
 K\bigl(5(1+K+G+J^2)^2\bigr)^K K^{JPK}.
\]
Indeed a box is empty, horizontal with a type, a lane or row box with a grid interval, or individual with an identity and an interval. This needs one kind and at most two labels from sets of size at most $1+K+G+J^2$. On each axis there are at most $b_0=2K+J+3$ symbols. Assigning integer ranks from $1$ to $b_0$ covers all weak orders, giving at most $b_0^{2b_0}$ pairs. Check at most $b_0^2$ cells against at most $K$ boxes. All these counts are bounded using $K_*$ and the maximum over the finite scale list. No step guesses a subset of $N$ identities from $n$ arbitrary labels.

\step{Linear programs and sizes of numbers}
There are at most four options per original item, $4K$ box coordinates and one separation variable. There are $O(n)$ item and sign constraints plus a number of layout constraints bounded in $k$. Input coefficients use normalized dimensions, grid values, rounded widths taken from the list, and sums of rational widths or areas. A sum of $n$ fractions of at most $B$ bits each has a common denominator of at most $nB+1$ bits by multiplication. Its numerator needs at most $O(nB+\log(n+1))$ bits. Thus even a dense encoding has length $f_1(k)L^{c_1}$ for an absolute $c_1$.

Use polynomial-time rational linear programming~\cite{schrijver}. All variables are bounded by containment, the item equations and $0\le\xi\le1$. To see why fixing optima is safe, clear denominators in each row. For $d'$ variables and integer entries of at most $B'$ bits, a nonsingular tight system at a vertex has determinants of magnitude at most $d'!\,2^{d'B'}$ by expansion over permutations. Cramer's rule gives $O(d'(B'+\log(d'+1)))$ bits per coordinate. An optimal vertex exists on each nonempty optimal face. One may obtain it by successive coordinate minimization after maximizing separation. Each new face is a face of the original polytope, so every fixed optimum is a coordinate of an original vertex. Indeed, if the final point were the midpoint of two original feasible points, both would have to be optimal at the first minimization, then at the second, and so on through the last. The final singleton forces them to coincide. The determinant bound therefore applies to the original system throughout. Freezing the aggregate sums uses one further polynomial increase. Apply the same argument to the option system with these sums fixed. There are $O(n+K+1)$ calls in total per accepted branch, each of polynomial encoding length with absolute exponent.

\step{Reconstruction}
After input sorting, sequential filling advances either an item or a box at each step. Runs can be found by scanning and comparing endpoints. Stacking tests use at most $n$ scans of $K$ boxes. A failing test requires a scan of the packed items and a sort of the edge heights. The map uses at most $K$ insertions. Coordinate comparisons for the final certificate use $O(n^2)$ pairs. For example $O((n+K+F+J+1)^3)$ elementary comparisons and arithmetic operations suffice for this reconstruction, independently of the values of the widths.

For a bit bound, form a common denominator from all original normalized dimensions, box coordinates, option weights, grid values and constants by taking the product of their denominators. Cubing it also covers the products of weights with areas. Its bit length is at most a constant times the sum of input bit lengths to this stage. Include factors of two for midpoint operations. There are polynomially many such operations and each adds at most one bit for a halving. The remaining endpoint and offset formulas use sums, differences, comparisons and selection of minima or maxima. Adding two numbers over the common denominator increases maximum numerator length by at most one bit. Finally scaling by $W,T$ costs one multiplication per coordinate. Thus all output and intermediate lengths are polynomial with absolute exponent after allowing a computable factor in $k$.

Multiplying these bounds over the trials, pairs and branches and using $n\le L$ gives $f(k)L^c$. This proves Theorem~\ref{main}. The huge nested scale bounds make this a theoretical polynomial-time algorithm. For one given rational $T$, omit the outer loop and include $\operatorname{bits}(T)$ in the input length, as in Theorem~\ref{structure}.

\clearpage\subsection{Size of the dependence on accuracy in the first algorithm}\label{growth}
Define $\operatorname{tow}_0(x)=x$ and $\operatorname{tow}_{j+1}(x)=2^{\operatorname{tow}_j(x)}$. For an absolute constant $C$ large enough the functions in Theorems~\ref{main} and~\ref{structure} may be chosen so that
\[
 g(k),\,f(k),\,f_0(k)\ \le\ \operatorname{tow}_{C(k+1)^4}\bigl(C(k+1)\bigr).
\]
This deliberately loose upper bound describes the construction. It gives no lower bound for the problem.

\step{One scale pair}
Suppose $X\ge 100k+2$ bounds the numerators and denominators of the current $\delta,\alpha$. The construction using multiples of $200k$ gives $p\le 1/(a\delta)+200k$. Thus $p,J,G,s,A_0,1/c_0,1/\nu,N_{\rm dyad}$ are polynomially bounded in $X$. The rational numbers through $\nu$ also have polynomially bounded numerators and denominators, since each is formed by a fixed number of arithmetic operations and roundings. Let $N_\lambda$ be the index of the last dyadic tested, starting at index zero. From Lemma~\ref{dyadic},
\[
 1/\beta=2^{N_{\rm dyad}+2}/\nu,\qquad
 N_\lambda=\lceil(2+2/\delta)/\beta\rceil,\qquad
 1/\lambda_{\min}=2^{N_\lambda}.
\]
The first two expressions are bounded by $2^{X^c}$ for an absolute $c$ after increasing it if needed. The last costs a second exponential. Since $K_*=A_0(1+\lceil\nu/\lambda_{\min}\rceil)$, the same double exponential with a larger $c$ bounds $K_*$ and the numerators and denominators of the next cutoffs. Taking a minimum over a completed list selects an existing value. It does not multiply the denominators of the list.

\step{All pairs and the search}
For large enough $X$, $X^c\le 2^X$, so a fixed number of tower levels suffices for one pair. Enlarge the starting constant for smaller values. There are $(a^{-2}+1)^2=O(k^4)$ pairs, including the restarts at $\alpha=1/2$. Induction therefore bounds the entire list by a tower of height $O(k^4)$. Each dyadic scan takes at most its specified length times a polynomial in the current bit lengths and $L$. The rotation constants and the listing bound are polynomial in these numerical bounds and their relevant reciprocals. The branch count adds at most a fixed number of levels since $x^y=2^{y\log_2 x}$ for positive $x,y$. The remaining operations have absolute polynomial exponents. Increasing $C$ absorbs these fixed levels, polynomial powers and the trial factor in $k$. The factor polynomial in $L$ remains separate. Even the bound for a single pair explains why these thresholds are unsuitable for practical computation.

\clearpage
\section{Two complete geometric examples}\label{examples}
In both examples $T=10$ is supplied. Panel A proves feasibility at this height and the area bound proves optimality. Panel B starts again from the dimensions and a proposed arrangement of boxes. Its item order can differ from the optimum. The algorithm obtains panel C by moving whole items from panel B. Only the proof of optimality uses panel A.

Take $k=10$, so $a=.001$. Heights in the pictures are in physical units. With $T=10$ the following conversions will be used repeatedly.
\begin{center}
\begin{tabular}{lcc}
\toprule
Quantity & Normalized & Physical\\\midrule
Half the trial height & $.5$ & $5$\\
Layout height $H$ & $1.002$ & $10.02$\\
Common level $m$ & $.501$ & $5.01$\\
Donor height $h$ & $.6$ & $6$\\
Opening $d=h-1/2$ & $.1$ & $1$\\
Stack height $C=H-h$ & $.402$ & $4.02$\\
Width transfer bound $2H-1/2$ & $1.504$ & $15.04$\\
Exchange bound $H+1/2$ & $1.502$ & $15.02$\\
\bottomrule
\end{tabular}
\end{center}
If a displayed horizontal length is $x$, its normalized length is $x/W$. For instance the test $w_A>1-r$ becomes $w_A^{\rm phys}>W-r^{\rm phys}$. We use physical lengths consistently in each numerical calculation. Every input item in the two examples has a fixed orientation.

\step{Role of the two scales}
The two numerical examples use few rectangles so that each label can be followed by eye. They demonstrate the two operations on partial packings. We check the space for every move directly. The very conservative global thresholds would prescribe all the tall items in these small inputs. They would not force these particular partial assignments. Appendix~\ref{realbranches} gives families satisfying the actual thresholds that lead to the same two repairs on admissible search branches. Neither construction claims that every order tried by the algorithm must give the same output.

In all panels the horizontal and vertical scales are fixed within one example. The two axes use different physical scales to keep labels legible. Blue denotes tall items, green denotes low items, gold marks the transferred block, and rose identifies items that have to be inserted or reinserted. Unoccupied strips of height $.02$ are included in the calculations even where they are thinner than a printed line.

\step{Reproducing the coordinates}
The supplementary archive \texttt{StripPacking-Revised.zip} contains the program \texttt{StripPacking-Examples.py}, which uses exact fractions. It tries the four column orders of Example~1 and replays the two repairs below from the indicated choices. It prints each corner and checks the item labels, the strip boundaries, every pair of rectangles and the occupied height. None of the three routines receives optimal positions.

\definecolor{rose}{HTML}{DB7568}
\newcommand{\piece}[6]{%
 \path[draw=ink,line width=.35pt,fill=#5] (#1,#2) rectangle ++(#3,#4);
 \node[inner sep=0pt,font=\scriptsize] at ({#1+(#3)/2},{#2+(#4)/2}) {$#6$};}
\newcommand{\framepack}[2]{%
 \draw[ink!60,line width=.4pt] (0,#2)--(0,0)--(#1,0)--(#1,#2);
 \foreach \y in {0,5,10,15}{\draw[ink!55](-.15,\y)--(0,\y) node[left=2pt,font=\scriptsize]{\y};}
 \draw[densely dashed,ink!75] (0,10)--(#1,10);
 \node[below,font=\scriptsize] at (0,0) {$0$};
 \node[below,font=\scriptsize] at (#1,0) {$#1$};}
\newcommand{\panelhead}[1]{\par\smallskip\noindent{\color{ink}\bfseries #1}\par\nopagebreak\smallskip}

\clearpage
\subsection{Example 2. A donor with a shortage}\label{exone}
Let $W=22$. There are eleven $2\times6$ items $A_1,\ldots,A_{11}$ and eleven $2\times4$ items $C_1,\ldots,C_{11}$. Their area is $11\cdot2(6+4)=220$. Hence $\OPT\ge220/22=10$.

\panelhead{A. An optimal packing not available to the algorithm}
\begin{center}
\begin{tikzpicture}[x=.54cm,y=.257cm]
\framepack{22}{15.3}
\foreach \i in {1,...,11}{
 \piece{22-2*\i}{0}{2}{6}{ink!15}{A_{\i}}
 \piece{22-2*\i}{6}{2}{4}{sea!20}{C_{\i}}}
\node[ink] at (11,12.5){\small The two rows attain the area bound.};
\end{tikzpicture}
\end{center}
\panelhead{B. Forget the order above. Try two row boxes and two lanes of width eleven}
\begin{center}
\begin{tikzpicture}[x=.54cm,y=.257cm]
\framepack{22}{15.3}
\foreach \i in {1,...,5}{
 \pgfmathtruncatemacro{\j}{\i+5}
 \piece{2*\i-2}{0}{2}{6}{ink!15}{A_{\i}}
 \piece{2*\i+9}{0}{2}{6}{ink!15}{A_{\j}}
 \piece{2*\i-2}{6}{2}{4}{sea!20}{C_{\i}}
 \piece{2*\i+9}{6}{2}{4}{sea!20}{C_{\j}}}
\piece{8}{0}{2}{6}{gold!65}{A_5}
\draw[thick,ink] (11,0)--(11,10);
\node[font=\small] at (11,12.7) {Outside the boxes are $A_{11}$ and $C_{11}$.};
\foreach \x in {6,8,10,11}{\draw (\x,0)--(\x,-.3)node[below,font=\scriptsize]{$\x$};}
\end{tikzpicture}
\end{center}
\panelhead{C. The new boundary is at eight. The left lane has moved to the top}
\begin{center}
\begin{tikzpicture}[x=.54cm,y=.257cm]
\framepack{22}{15.3}
\foreach \i in {1,...,4}{\piece{2*\i-2}{0}{2}{6}{ink!15}{A_{\i}}}
\foreach \i in {6,...,10}{
 \piece{2*\i-4}{0}{2}{6}{ink!15}{A_{\i}}
 \piece{2*\i-4}{7}{2}{4}{sea!20}{C_{\i}}}
\piece{18}{0}{2}{6}{rose!55}{A_{11}}
\piece{20}{0}{2}{6}{gold!65}{A_5}
\piece{0}{6}{2}{4}{rose!55}{C_{11}}
\foreach \i in {1,...,5}{\piece{2*\i-2}{11.04}{2}{4}{sea!20}{C_{\i}}}
\draw[thick,ink] (8,0)--(8,6);
\node[font=\small] at (16,13.2){height $15.04$};
\foreach \x in {8,18,20}{\draw (\x,0)--(\x,-.3)node[below,font=\scriptsize]{$\x$};}
\end{tikzpicture}
\end{center}
\noindent
\refstepcounter{figure}\label{fig:transfer}\textbf{Figure~\thefigure.} The colored items keep their original side lengths. In particular $C_{11}$ needs only the space above the first tall item. The next page computes the coordinates in panel C.

\clearpage
\subsubsection*{Computing panel C, one operation at a time}
\step{1. Fill from the input list}
Each row of width eleven accepts five items of width two because $5\cdot2=10\le11$ and $6\cdot2=12>11$. The sixth item refused by the first box becomes the first item in the second box. Ten tall and ten low items fit, leaving one of each. The two unused tall widths total $1+1=2$. This equals the width of $A_{11}$.

\step{2. Choose a run}
In the left row box $D$ take $A_1,A_2,A_3$ as the first part, $A_4$ as the middle part and $B=\{A_5\}$ as the last part. Thus $R=6$ and $b_2=b=2$. Other box sides have horizontal coordinates $0,11,22$. None is strictly between zero and ten. The one low leftover has width two, less than $R$. We therefore use the width transfer.

\step{3. Compute a signed displacement}
Append $A_{11}$ to the right row box. The loads become ten and twelve. The donor has signed excess $u=10-11=-1$. Move $A_5$ to the right row box. The loads are now eight and fourteen. We need to expand the right row box by $14-11=3$. Formula~\eqref{balance} gives the same answer, $t=2-(-1)-0=3$. Collapse $[7,10]$ and insert three units at $x=17$ in the right row box. Evaluate~\eqref{map} at each old wall.
\[
 \phi(0)=0,\qquad \phi(11)=11-3=8,\qquad
 \phi(22)=22-3+3=22.
\]
The collapse passes through the old interval $[6,8]$ of $A_4$. We only used it to compute the new box boundaries. The entire rectangle $A_4$ is put back at $[6,8]$. The donor now contains four items and has width eight.

\step{4. Place the low items}
The left low lane and the empty cap $[0,22]\times[10,10.02]$ both spanned the run. Remove them for the stack. The right low lane starts at $\phi(11)=8$ and keeps its width eleven. Open one unit at level $5.01$. This moves its bottom from six to seven. The first three tall items were already on the floor, so $C_{11}$ fits at $(0,6)$. Start the stack at $10.02+1=11.02$. The full-width empty cap comes first, so the left low lane starts at $11.04$. This yields the following complete list.
\begin{center}\small
\begin{tabular}{lll}
\toprule
Items & Lower left corner & Range of the index\\\midrule
$A_i$ & $(2i-2,0)$ & $1\le i\le4$\\
$A_i$ & $(2i-4,0)$ & $6\le i\le10$\\
$A_{11},A_5$ & $(18,0),(20,0)$ & respectively\\
$C_i$ & $(2i-2,11.04)$ & $1\le i\le5$\\
$C_i$ & $(2i-4,7)$ & $6\le i\le10$\\
$C_{11}$ & $(0,6)$ & \\\bottomrule
\end{tabular}
\end{center}
The last top is $11.04+4=15.04$. Dividing by ten gives $1.504$. The extra height results from moving a whole lane even though only one low item was unplaced.

\clearpage
\subsection{Example 3. A failed stacking test that gives an exchange}\label{extwo}
Let $W=60$. Take fifteen $2\times6$ items $A_i$, a $30\times4$ item $F_1$, nine $6\times5$ items $P_i$ and two $3\times5$ items $S_1,S_2$. Their total area is $180+120+270+30=600$, so $\OPT\ge10$.

\panelhead{A. A packing of height ten proving optimality}
\begin{center}
\begin{tikzpicture}[x=.216cm,y=.255cm]
\framepack{60}{15.4}
\piece{0}{0}{30}{4}{sea!17}{F_1}
\foreach \i in {1,...,15}{\piece{30-2*\i}{4}{2}{6}{ink!15}{\i}}
\foreach \i in {1,...,5}{\piece{24+6*\i}{0}{6}{5}{sea!24}{P_{\i}}}
\foreach \i in {6,...,9}{\piece{6*\i-6}{5}{6}{5}{sea!24}{P_{\i}}}
\piece{54}{5}{3}{5}{sea!14}{S_1}
\piece{57}{5}{3}{5}{sea!14}{S_2}
\node at (30,12.5){\small The numbers in the narrow blue rectangles are their $A$-indices.};
\end{tikzpicture}
\end{center}
\panelhead{B. Fill from the lists. The dashed line cuts both selected rows}
\begin{center}
\begin{tikzpicture}[x=.216cm,y=.255cm]
\framepack{60}{15.4}
\foreach \i in {1,...,7}{\piece{2*\i-2}{0}{2}{6}{ink!15}{\i}}
\foreach \i in {8,...,14}{\piece{2*\i-1}{0}{2}{6}{ink!15}{\i}}
\piece{6}{0}{2}{6}{gold!70}{4}
\piece{0}{6}{30}{4}{sea!17}{F_1}
\foreach \x/\y/\i in {30/0/1,36/0/2,45/0/3,51/0/4,30/5/5,36/5/6,45/5/7,51/5/8}{\piece{\x}{\y}{6}{5}{sea!24}{P_{\i}}}
\piece{42}{0}{3}{5}{rose!45}{S_1}
\draw[dashed,ink,thick] (0,1.35)--(60,1.35);
\draw[ink] (45,0)--(45,10);
\node at (30,12.5){\small Waiting outside are $A_{15},P_9,S_2$. The last low item in $L'$ is $S_1$.};
\foreach \x in {15,30,45}{\draw (\x,0)--(\x,-.3)node[below,font=\scriptsize]{$\x$};}
\end{tikzpicture}
\end{center}
\panelhead{C. The block moves right. The waiting tall item takes its old place}
\begin{center}
\begin{tikzpicture}[x=.216cm,y=.255cm]
\framepack{60}{15.4}
\foreach \i in {1,2,3,5,6,7}{\piece{2*\i-2}{0}{2}{6}{ink!15}{\i}}
\foreach \i in {8,...,14}{\piece{2*\i-1}{0}{2}{6}{ink!15}{\i}}
\piece{6}{0}{2}{6}{rose!50}{15}
\piece{43}{0}{2}{6}{gold!70}{4}
\piece{0}{11}{30}{4}{sea!17}{F_1}
\foreach \x/\y/\i in {30/0/1,36/0/2,45/0/3,51/0/4,30/10/5,36/10/6,45/10/7,51/10/8}{\piece{\x}{\y}{6}{5}{sea!24}{P_{\i}}}
\piece{0}{6}{6}{5}{rose!45}{P_9}
\piece{8}{6}{3}{5}{rose!45}{S_2}
\piece{11}{6}{3}{5}{rose!45}{S_1}
\foreach \x in {6,8,15,30,43,45}{\draw (\x,0)--(\x,-.3)node[below,font=\scriptsize]{$\x$};}
\end{tikzpicture}
\end{center}
\noindent
\refstepcounter{figure}\label{fig:exchange}\textbf{Figure~\thefigure.} The gold item $A_4$ starts at $(43,0)$. Its height six uses the five units of lane $L'$ and one unit of the five-unit gap above it. The five-unit lift makes this possible. All three rose low rectangles fit below $F_1$.

\clearpage
\subsubsection*{Verification of the exchange}
\step{1. Reconstruct the partial assignment}
In the left half, try row boxes $[0,15]$ and $[15,30]$, both of height six, and place $F_1$ immediately above them. Each row box takes seven width-two items, leaving one unit unused. Thus $A_{15}$ is unplaced. In the right half make two rows of height five, each with two lanes of width fifteen. Fill the lower row from left to right, then the upper row. Use input order
\[
 P_1,P_2,S_1,P_3,P_4,P_5,P_6,P_7,P_8,P_9,S_2 .
\]
The first lane $L'$ receives $6+6+3=15$. Each of the next three receives $6+6=12$, because the next width six exceeds the remaining three. Once $P_9$ is refused by the fourth lane there is no further lane. $S_2$ remains behind it. The rule does not skip ahead to fit $S_2$.

\step{2. Run the test}
Use $A_1,A_2$ as the first part, $A_3$ as the middle and $B=\{A_4\}$ as the last part. Thus $R=4$, $b_2=b=2$. There are no exceptional leftovers. Both waiting low heights equal five, above $d=1$ in physical units. With $P_9$ first, even the first width six exceeds four. The reserved prefix is empty and $r=6$. The boxes spanning the run are $F_1$ and the empty cap of height $.02$ across the full width. Only the cap is wider than $60-6=54$. Hence
\[
 U(6)+5=.02+5=5.02>4.02=C .
\]
We have failed the test. The donor has vertical interval $[0,6]$ and $L'$ has $[0,5]$. Their common interior is $(0,5)$. Here we can see directly the lane whose existence the general proof guarantees.

\step{3. Lift and exchange}
Choose level $1.35$ and shift boxes beginning above this level upward by five. The bottom of $F_1$ becomes $6+5=11$. The upper lanes start at $5+5=10$. The lower lanes and tall row boxes are stationary. Clear $[43,45]$ in $L'$. Item $S_1$ occupies $[42,45]$. Remove all three units, including the unit outside the cleared strip. Place $A_4$ at $(43,0)$ and $A_{15}$ at $(6,0)$.

\step{4. Use the other gaps}
Exclude $[6,8]$ and $[43,45]$. Over $[0,6]$ and $[8,15]$ the gap extends from six to eleven. Put $P_9$ at $(0,6)$, $S_2$ at $(8,6)$ and $S_1$ at $(11,6)$. The right edges are $6,11,14$, so the items fit without overlap. None reaches above the bottom of $F_1$. The upper right lanes end at fifteen, and $F_1$ ends at $11+4=15$. Every label has been used once. The empty cap is irrelevant to occupied height. The ratio is $15/10=3/2$.

\clearpage
\part{Improving the running time}\label{part:fast}
\section{Overview of the second algorithm}\label{r:overview}
We prove Theorem~\ref{r:main}. The geometric distinction from the first algorithm is the destination of unplaced short items. In Part~\ref{part:first}, all such items were sent to a region of additional height $O(1/k)$. In the second algorithm we instead allow a sufficiently small \emph{constant} total area of short and narrow items to be unplaced. We find space for them within the height already required for the transfer or the exchange. This permits a constant number of choices of the principal size intervals. A dynamic program handles the much finer scale needed for wider short items. Merely changing the cutoffs of the first algorithm would not justify the improved running time.

\step{Notation and conventions}
The physical dimensions, $W,T,n,L,k,\OPT$ and the definitions of a row, stack, shelf and container remain as in Section~\ref{geometryintro}. A tall item still has normalized height greater than $1/2$. We define the other classes and parameter values afresh in Part~\ref{part:fast}. In particular the internal accuracy $a$ used here is $10^{-15}/k$, not $1/(100k)$, and the layout height is $H=1+6a$. A \emph{window} has the same geometric meaning as in the first algorithm: a rectangular region within one coarse grid row that is free of the vertical objects. In the second algorithm it reserves space for the short objects computed by an upward dynamic program. A box is an intermediate rectangular reservation; it may be empty. Some boxes are final containers, whereas others are split or translated during reconstruction. We use a \emph{tall row box} for a box intended for a row of tall items and \emph{lane} for a box intended for a row of equal rounded low or intermediate height. The same item label is never packed twice. Slicing and fractional profiles occur only in the existence proof or the LP, not in the returned packing.

\begin{center}\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.29\linewidth}p{.64\linewidth}@{}}
\toprule
Symbols & Meaning in Part II\\\midrule
$a,H_0,H,m$ & Internal accuracy $10^{-15}/k$, first and final layout heights, midpoint $H/2$.\\
$c,r_0,B_{\rm v}$ & Absolute short-height threshold, area-loss threshold, line-count bound $2^{28}$.\\
$\delta,\tau,\alpha,\sigma$ & Principal height and width cutoffs.\\
$p,\Delta,J$ & Coarse grid denominator, step and row count.\\
$\upsilon,\chi,s,s'$ & Auxiliary small parameter, sampled slot width, maximum window count per row and simultaneous sweep-object bound.\\
$\beta,\zeta,\gamma_0,\gamma_1$ & Short-range thresholds and successive fine grid steps.\\
$K,K^+,M_s$ & Vertical unit bound, its input-independent upper bound, and smaller sweep-object count bound.\\
$q_i,Q_i,l_i,z_i,u_i$ & Marked width at height $i$, suffix total, dyadic width guess and two central radii.\\
$l_D,p_D,t_D$ & Region width, local count parameter and local item width threshold.\\
$\eta,\xi,\theta$ & Low-width change, grouping loss and local cutoff constants.\\
$F,F_*,U$ & Split-label bound, certificate width denominator and common polynomial parameter.\\
$z$ & Normalized aspect conversion $T/W$.\\
\bottomrule
\end{tabular}
\end{center}
The exact definitions are introduced in the corresponding sections. Symbols used only inside a single geometric lemma have local scope; in particular a local lift height is not a new size-class threshold.

\step{Two separate tasks for each trial}
\begin{enumerate}
\item \textbf{Existence.} If the trial height $T$ admits a packing, prove that at least one of the enumerated descriptions and its linear program are feasible. This proof may use the unknown reference packing.
\item \textbf{Reconstruction.} Starting with any feasible description and an LP solution found by the algorithm, compute allowed orientations and coordinates for whole rectangles of height at most $(3/2+32a)T$. This proof cannot use the reference packing or its orientation choices.
\end{enumerate}
The distinction is important. For example, a width equality for a tall row box need not assign whole items to that row box. It is the second task that accounts for all unplaced items and changes the geometry.

\step{Algorithm for a fixed trial height}
The following list specifies the execution order. Each enumeration is taken over all possibilities within its stated bounds. A branch is rejected whenever a required test fails. The later sections give the exact definitions, tests, and proofs for each step.
\begin{enumerate}
\item Normalize the input as in Section~\ref{r:trial}. Discard inadmissible orientations and check feasibility of every label and the area bound. Compute the height and width intervals and the coarse grid.
\item Compute the types of wide and fine orientations in Section~\ref{r:sweep}. Compute the input-independent bounds on vertical boxes in Section~\ref{r:vertical}. Enumerate the orientation cases, named labels and individual destinations of Section~\ref{r:orient} and the beginning of Section~\ref{r:search}.
\item For each such branch enumerate the discrete vertical description: named boxes, grid intervals, regional lists, the low-item certificate, and the weak order of the horizontal endpoints. Enumerate the aggregate short-object totals and realizable endpoint comparisons. Run the dynamic program of Section~\ref{r:states} on the chosen totals and comparisons. Save a path if the dynamic program accepts.
\item Solve the LP of Section~\ref{r:search} for the coordinates and the item assignment. The dynamic program depends only on the comparisons, so its saved path is valid for these coordinates as well. Reject the branch if there is no feasible LP solution with all the required strict comparisons. Otherwise fix the aggregate totals and compute a vertex of the assignment polytope.
\item Choose whole orientations, fill the lanes and short-object containers, and record each unplaced item and its reserve or low/tall destination. The proofs in Section~\ref{r:round} establish the bounds on the unplaced widths and areas.
\item If a tall item is still unplaced and several tall row boxes remain, find a movable block of whole items. Prepare the width transfer without changing any coordinates, including the selection of protected intervals. Apply the stacking test. Use the exchange if it fails; otherwise use the transfer.
\item Reserve space for the remaining short and narrow items within the lift or the stack, using Sections~\ref{r:lift} and~\ref{r:finish}. Complete the whole-item placement, use the additional height reserve, restore the original dimensions, and verify the coordinates. If no branch was accepted, try the next height.
\end{enumerate}

\begin{center}
\begin{minipage}{.97\linewidth}\small
\hrule\smallskip
\textbf{Algorithm 2. Faster construction}\par
\textbf{Input and output:} as in Algorithm 1.
\begin{enumerate}
\item \textsc{Initialize} (Section~\ref{r:trial}): use $a=10^{-15}/k$, discard width-infeasible orientations and compute trial endpoints.
\item \textbf{For} each increasing trial height, including the first at or above the stacking upper bound:
\begin{enumerate}
\item \textsc{Classify} and compute principal bands, coarse grid, sweep types and polynomial bounds (Sections~\ref{r:trial}--\ref{r:vertical}). Skip infeasible trials.
\item \textbf{For each} orientation branch, named-label assignment and vertical description (Sections~\ref{r:vertical}, \ref{r:orient}, \ref{r:search}):
  \begin{enumerate}
  \item \textbf{For each} aggregate sweep guess and realizable sign vector, call \textsc{Sweep} (Section~\ref{r:states}). If it rejects, continue with the next guess.
  \item \textsc{SolveLayoutLP} (Section~\ref{r:search}). If infeasible or separation zero, continue with the next guess. Otherwise evaluate the saved sweep path at these coordinates.
  \item \textsc{RoundAndFill}: fix the aggregate assignment totals, compute a vertex, place whole items and classify the leftovers.
  \item \textbf{If} no tall item is left, use the direct case. \textbf{Else} call \textsc{FindBlock} (Section~\ref{r:donor}) and \textsc{PrepareTransfer} (Section~\ref{r:relay}); apply \textsc{StackingTest}. \textbf{If} it fails, \textsc{Exchange}; \textbf{else} \textsc{Transfer}.
  \item \textsc{ReserveAndFinish} (Sections~\ref{r:lift}, \ref{r:finish}): construct the area-reserve rectangles within the lift or stack, fill the reserves, restore true dimensions, verify and return.
  \end{enumerate}
\end{enumerate}
\end{enumerate}
The acceptance and reconstruction theorems justify returning the first feasible branch of the first successful trial.
\smallskip\hrule
\end{minipage}
\end{center}

\step{Height budget}
After normalization, the initial layout has height $H=1+6a$. In a transfer the lift has height $d=h-1/2$, where $h$ is the height of the donor row box, and the stack is allotted height $C=H-h$. Thus $H+d+C=2H-1/2$. An exchange adds only $1/2$ to $H$. The area reserve is placed inside these heights. The final height reserve costs at most $20a$. Consequently the maximum normalized height is $2H-1/2+20a=3/2+32a$. The approximation ratio follows after accounting for the trial-height increment $1+a$.

\section{Choosing the trial height and the size intervals}\label{r:trial}
Remove orientations wider than the strip and reject an empty list. Handle the empty instance directly. Start at the maximum over items of their minimum remaining physical height, and multiply by $1+a$ until reaching the sum of those minima, including the first trial reaching that sum. Use
\[
 a=10^{-15}/k,\quad H_0=1+2a,\quad H=1+6a,\quad m=H/2,
 \quad c=10^{-8},\quad r_0=10^{-12}.
\]
Divide widths by $W$ and heights by the trial $T$. Remove heights above one and reject empty lists or total area above one. The starting height is a lower bound since each item needs at least its minimum admissible height. Stacking the minimum-height choices gives the upper bound. These bounds are positive for any nonempty feasible instance. At most the first trial at or above the optimum is needed, so its value is at most $(1+a)\OPT$. An optimum exists since inside that height the constraints describe finitely many closed, bounded sets, one per orientation choice and choice of a separating direction for every pair. The two orientations of a single item have the same normalized area. In fact if their heights are $y,y'$ and $z=z_{\rm phys}=T/W$, their dimensions are
\[
 (zy',y),\qquad (zy,y').
\]
We write $w,h$ for normalized dimensions. For a feasible trial there exists a packing in the unit square. We call such a packing a \emph{reference packing}. It is used only in the existence proof; the coordinates of the reference packing are not supplied to the algorithm. In Part~\ref{part:fast}, an orientation is one of the one or two admissible physical orientations of an item. A treatment is its choice of destination (including a reserve). When calculating the area of all orientations, count each orientation only once, regardless of the number of possible treatments. When using the LP, each column represents one orientation and one treatment.

\step{Two kinds of reserve}
The area reserve will accept items of height at most $c$ and very small width, of total area at most $100r_0$. The height reserve will accept piles of total height at most $20a$ of arbitrary width up to one. A pile means stacking objects at the left wall. We deliberately leave room in both estimates.

\step{The order of computation}
First compute the lists below, using the upper bounds on layout size in Sections~\ref{r:sweep} and~\ref{r:vertical}. For a trial choose the light intervals by total option area. Determine the groups of short options, then which orientations and group cases to enumerate as in Section~\ref{r:orient}. For each choice enumerate the vertical description and window comparisons, and run the sweep. Solve the LP with the aggregate totals specified by that description. If no branch succeeds, increase $T$. On success recover the individual items, and apply the geometric procedure in Sections~\ref{r:donor}--\ref{r:finish}. That procedure does not require the LP solution to resemble the reference. This distinction between existence and recovery is important.

\step{Why there are three different searches for a size gap}
A loss of height proportional to a fixed constant would exceed the error budget for small $\eps$. A loss of \emph{area} proportional to a sufficiently small fixed constant is affordable, provided the items are small enough in both directions. The geometric work in Sections~\ref{r:lift} and~\ref{r:finish} guarantees this space inside the desired height. We can therefore use a constant number of bands for the first two searches. Only the third search, which handles wide rectangles too, needs a number growing with $k$. Its very fine scales enter the sweep through their binary lengths. They never enter the count of vertical boxes by their reciprocals.

\step{Two statements with different quantifiers}
For each feasible trial it suffices to find \emph{one} description admitting a feasible assignment. We prove this with the reference packing. For recovery we prove the stronger statement that \emph{every} feasible description can be used, after replacing the assignment by a suitable vertex. We cannot rely on the returned capacities being close to those of the reference. In particular, whenever two rectangles have the same type, a slot produced by the sweep must work for either label of that type. No item of the reference packing is cut in the algorithm's output.

\subsection{The two lists}
Put $D_0=2/r_0$. Starting at $c$, take $D_0$ successive height intervals with ratio $a^2/100$. Select one $[\tau,\delta)$ of total orientation area at most $r_0$. To see that such an interval exists, write $A_j$ for the sum of the areas of all admissible orientations with heights in interval $j$. The intervals are pairwise disjoint; since the normalized input area is at most one, $\sum_{j=1}^{D_0}A_j\le2$. Thus $\min_j A_j\le2/D_0=r_0$. The algorithm can compute every $A_j$ directly from the input, without knowing the selected orientation of any item. Let $p$ be the smallest multiple of $2\cdot10^{15}k$ with $\Delta=1/p\le a\delta$. Then
\[
 \Delta\ge a\delta/2,\qquad J=pH\in\mathbb Z,\qquad \tau\le a\Delta/4 .
\]
By minimality $p<1/(a\delta)+2\cdot10^{15}k=(1+2\delta)/(a\delta)<2/(a\delta)$, since $2\delta<1$. Taking reciprocals gives $\Delta>a\delta/2$, and the integral multiple defining $p$ ensures $J\in\mathbb Z$. Finally $\tau=\delta a^2/100\le a\Delta/4$. The height interval list has an absolute constant number of steps, so $1/\delta$ and $J$ are polynomial in $k$.

Here are constants for the later lift, specified now to avoid a dependence in the wrong direction. Put
\[
 N=10^9(J+1)^4,\quad D_1=10^{11},\quad
 \ell_j=\frac{10^{-6}}{N}\,2^{-j}\quad (0\le j<D_1),
 \qquad \alpha_0=10^{-30}\ell_{D_1-1}.
\]
Starting at $\alpha_0$, take $D_0$ successive width intervals. Given upper end $\alpha$, set $s=\lceil1/\alpha\rceil$ and
\[
 \upsilon=\frac{a}{(s+1)(p+1)},\quad \chi=\upsilon^{40},\quad s'=1/\chi .
\]
Compute $K^+$ in Section~\ref{r:vertical} with these parameters, and use lower end
\[
 \sigma=\frac{r_0 a\chi}{10^5(J+1)(K^++1)} .
\]
Use that lower end as the next upper end. Select a band $[\sigma,\alpha)$ of option area at most $r_0$. The computation of $K^+$ uses no width below $\alpha$ and no orientation decision. The width list may also be precomputed for each of the constant number of possible height bands. For the width intervals the same averaging argument applies, with width replacing height. The choice of $\sigma$ is made from the displayed bounds, not from the items assigned to lanes in a feasible description. Every reciprocal stays polynomial in $k$: each update is bounded by a fixed polynomial in the preceding reciprocal and in $k$, and the number $D_0$ of updates is an absolute constant.

\begin{center}\small
\begin{tabular}{lll}
\toprule
Option & Dimensions & Use\\\midrule
Tall & $h>1/2$ & tall row box\\
Low & $c<h\le1/2$ & individual box or lane\\
Wide & $h\le c,\ w\ge\alpha$ & window sweep\\
Intermediate & $\delta\le h\le c,\ w<\sigma$ & lanes\\
Fine & $h<\tau,\ w<\sigma$ & area or slots\\
Discarded bands & $h\le c,\ \sigma\le w<\alpha$ & area reserve\\
 & or $\tau\le h<\delta,\ w<\sigma$ & \\\bottomrule
\end{tabular}
\end{center}
All options of height at most $c$ are called short. The classes in this table are disjoint and exhaustive: first classify every option of height greater than $c$; among the others, an option with $w\ge\alpha$ is wide regardless of its height. An option of width in $[\sigma,\alpha)$ belongs to a discarded width band. For $w<\sigma$, its height is either below $\tau$, in $[\tau,\delta)$, or at least $\delta$; these cases are fine, discarded height band, and intermediate, respectively. The two discarded bands have total option area at most $2r_0$ by the choice of the bands.

Call the first two rows critical. Set the following \emph{absolute power-of-two bound}:
\[
 B_{\rm v}:=2^{\lceil\log_2(2/c)\rceil}=2^{28}=268{,}435{,}456 .
\]
To check the bound, take an interior vertical line not coinciding with any item side. If it meets $m_{\rm line}$ critical rectangles in positive height, their disjoint vertical intervals have total length strictly larger than $m_{\rm line}c$, because each has height strictly greater than $c$. They fit into height $H<2$, so $m_{\rm line}<2/c=2\cdot10^8=200{,}000{,}000\le B_{\rm v}$. Intermediate items are not counted in this bound. The power-of-two choice, rather than merely $\lceil2/c\rceil$, will ensure that the regional radii in Section~\ref{r:vertical} are dyadic. Integrating the line count over a horizontal interval of length $x$ also bounds the sum of the intersected critical widths (counting just the portions inside the interval) by $B_{\rm v}x$.

\subsection{Snapping the vertical objects}\label{r:grid}
Dilate all ordinates by $H_0$. For every critical and intermediate item snap its bottom up and top down to multiples of $\Delta$. The remaining height is at least $H_0h-2\Delta\ge h$ since $h\ge\delta$ and $\Delta\le a\delta$. Both retained endpoints are integer multiples of $\Delta$. Their difference is therefore an integer multiple of $\Delta$ that is at least $h$. By the definition of the ceiling function it is at least $\widehat h=\Delta\lceil h/\Delta\rceil$. We can retain a subinterval of exactly this length. The levels $1/2,1,H_0/2,H_0,m,H,4a$ are grid points. For a tall interval $[l,u]$ after snapping, retain the interval starting at $\max(l,H_0/2-\widehat h)$. This fits and contains $H_0/2$, since the original tall item crossed the old middle strictly.

Keep tall bottoms, increase their tops by $4a$, and shift every other rectangle starting at or above $H_0/2$ up by $4a$. On a vertical line through a tall rectangle all items above it move and all below it stay. Elsewhere the upper of two items on a line moves at least as far as the lower. Thus no overlap occurs. The enlarged tall intervals contain $m$ strictly and have length greater than $m$. Their horizontal projections have disjoint interiors. The fine items and the smaller wide items retain their dilated lengths. For larger wide items use the inward rounding in Section~\ref{r:sweep} before deciding which bottoms lie at or above $H_0/2$. In particular use the new bottom even when rounding has moved it to the insertion level.

In each elementary row of height $\Delta$ reserve the maximal intervals of width at least $\alpha$ free of critical and intermediate items. These intervals extended over that row are the windows. At most $sJ$ are needed. Every wide item is in one window in each row that it meets in positive height. A search description may use smaller disjoint windows provided the width bound and all containments hold.

\section{Rounding short items and the dynamic program}\label{r:sweep}
The purpose of this section is to give a polynomial list of types for the wide and fine options. The multiplicities and the number of possible vertical starting levels may be exponentially large. All forms of slicing in the construction of a witness refer to the reference packing only.

\subsection{Two ranges}
Use
\[
 D_2=\lceil(2+2s)/a\rceil+1
\]
consecutive height bands starting at $\min(a,\Delta)$ and decreasing by a ratio $\upsilon^{1000}$. In each band sum the area of all wide and fine options and add the heights of the wide options. Over the whole list the first sum is at most two and the second at most $2/\alpha\le2s$, by area. Thus a band $[\zeta,\beta)$ minimizing this charge has each sum at most $a$, and $\zeta=\beta \upsilon^{1000}$. Send options in that band to the area reserve if their width is at most $\alpha_0$, and otherwise to the height reserve. Only wide options can have width above $\alpha_0$. There are a larger range $h\ge\beta$ and a smaller range $h<\zeta$ for the remaining wide and fine items. Choose the least integer $l\ge0$ such that $\gamma_0=\Delta 2^{-l}\le a\beta/16$. Thus $a\beta/32<\gamma_0\le a\beta/16$.

\step{Larger wide options}
Use height classes with lower ends $b_i=\beta(1+a/4)^i$ up to one. For each class round up to $g_i=\gamma_0\lceil(1+a/4)b_i/\gamma_0\rceil$. It fits after snapping the bottom up since $g_i+\gamma_0\le (1+a/4)h+2\gamma_0\le H_0h$. Do this before the middle insertion. There are at most $D=2+\lceil 8\log(1/\beta)/a\rceil$ classes by $\log(1+a/4)\ge a/8$. Integers bounding logarithms can always be increased using binary lengths.

Sort \emph{all} options of a class by decreasing width with fixed ties. When $g_i>a/(2D)$ keep exact widths. There are at most $4DH_0s/a$ such options over all classes, since their total rounded height is at most $2H_0s$. Otherwise group the list by count $f_i=\lfloor a/(Dg_i)\rfloor$, with a possibly shorter last group. Round to the largest width in each group. Since $f_i\ge a/(2Dg_i)$ there are at most $D+4DH_0s/a$ groups. We require integral multiplicities of whole objects of these types. The LP can instead send selected options of grouped classes to the height reserve, with a total height budget $a$ for this operation.

To check feasibility in any reference orientation, remove the first $f_i$ \emph{chosen} options of a grouped class, or all if necessary. Put chosen option number $j>f_i$ in the slot of chosen option $j-f_i$. The two ranks in the full list differ by at least $f_i$, so the source is in a strictly earlier group. The rounded width fits. The distinct sources used for distinct targets avoid overlap. The height removed per class is at most $a/D$.

\step{Smaller wide options}
Order all smaller wide options by decreasing width. Give an option the rank equal to the sum of the preceding option heights. Group ranks in intervals of length $a$ and round each width to the group's maximum. There are at most $G=2+\lceil 2s/a\rceil$ types. Allow another $3a$ height in the reserve. In the chosen sublist remove a prefix reaching height $a+\zeta$, or all if necessary. It costs at most $a+2\zeta$. Give each remaining item a fractional source by shifting its own interval in the chosen cumulative heights back by $a+\zeta$. The end of that source is before the target start minus $a$. Therefore every contributing option starts at least $a$ earlier in the full list as well. This proves width domination even when many intervening options have a different orientation. Source slices are disjoint, and the original heights fit inside the dilated intervals. 

\step{Fine items}
Temporarily ignore fine items crossing a coarse row boundary strictly after the insertion. At each boundary their widths sum to at most one, so their total true area is at most $J a\Delta/4\le a$. The other fine items lie wholly within windows or wholly outside in the free space in their row. Their identities in these two sets will not be guessed.

\subsection{Sampling positions in windows}

For each larger fine item inside a window, use the dyadic scale $t=2^j\beta$ with $t\le h<2t$. Snap its dilated interval inward on the grid of step $2^j\gamma_0$. This grid is a multiple of $\gamma_0$, and the loss at the two ends is at most $at/8\le 2ah$. Thus the interval accommodates its true height. We can prescribe the interval length
\[
 g(h)=2^j\gamma_0\lceil h/(2^j\gamma_0)\rceil
\]
by starting at the snapped bottom. In particular $h\le g(h)\le(1+a)h$. Use $(j,g(h))$ as a type. There are polynomially many types because the number of scales is polynomial and each scale has at most $1+64/a$ lengths. The number of possible \emph{positions} can be exponential.

For each possible interval $I$ of one such type let $m_I$ be the sum of widths at that interval, counting only these larger fine items inside windows. We use type-labelled intervals in this notation. Two items at the same interval occupy disjoint widths. An important weighted count is
\[
 \sum_I |I|\le \upsilon^{-10}.
\]
Indeed the number of scales is at most $2+\log_2(1/\beta)$, the number of starting levels at scale $t$ is at most $1+64/(at)$, and each length is at most $3t$. Recall $\upsilon=a/((s+1)(p+1))$. Then $a^{-1},p\le 1/\upsilon$ and
\[
 2+\log_2(1/\beta)\le 2+\log_2(p/a)+(1000D_2)\log_2(1/\upsilon)\le \upsilon^{-4}.
\]
For the last inequality, $D_2\le4/\upsilon$, $p/a\le1/\upsilon^2$, and $\log_2(1/\upsilon)\le1/\upsilon$ because $\upsilon<10^{-15}$. The left hand side is at most $4004/\upsilon^2\le\upsilon^{-4}$. Multiplying the scale count by $3(1+64/a)^2\le12675/\upsilon^2$ yields at most $12675/\upsilon^6\le\upsilon^{-10}$. 

Partition the unit width into cells of length $\chi$. In each cell independently sample one horizontal coordinate uniformly. For each interval $I$ keep a cell only if its full width is in the appropriate window throughout $I$ and it misses the interiors of all wide objects and fractional wide slices meeting $I$ in positive height. Among those cells, take a slot of width $\chi$ over $I$ if the sampled coordinate hits one of the larger fine items at $I$. Slots have disjoint interiors. Indeed in a common cell they all come from one vertical line of the reference packing. Distinct cells have disjoint horizontal interiors.

For fixed $I$ its allowed set of horizontal positions is the union of the windows in its row minus the union of projections of all wide objects meeting $I$. The latter union has at most $s$ components because each includes an interval of width at least $\alpha$. The windows also have at most $s$ components. Hence at most $4s+4$ cells can partially meet the allowed set without being contained in it, apart from shared boundaries of zero length. Let $X_I$ denote the sampled width. Each full eligible cell contributes $\chi$ with probability equal to its covered fraction. Therefore
\[
 m_I-(4s+4)\chi\le {\bf E}X_I\le m_I,\qquad
 {\rm Var}(X_I)\le \chi^2/\chi=\chi .
\]
Independence is used only between cells for one interval. We justify the deficit estimate in two steps. Put $\mu_I={\bf E}X_I$. The inequality $(m_I-X_I)_+\le (m_I-\mu_I)_++|X_I-\mu_I|$ holds pointwise by the triangle inequality. Taking expectations and applying the Cauchy--Schwarz inequality gives ${\bf E}|X_I-\mu_I|\le\sqrt{{\bf E}(X_I-\mu_I)^2}=\sqrt{{\rm Var}(X_I)}$. Thus
\[
 {\bf E}(m_I-X_I)_+\le (4s+4)\chi+\sqrt{\chi}.
\]
Trim surplus by retaining at most $\lfloor m_I/\chi\rfloor$ slots. This loses at most one further $\chi$ beyond the positive deficit. Summing with weights $|I|$ bounds the expected missing area by
\[
 \upsilon^{-10}\big((4s+5)\chi+\sqrt{\chi}\big)\le a .
\]
To check the last inequality, $s+1\le1/\upsilon$, $\chi=\upsilon^{40}$ and $\upsilon\le a<10^{-15}$ imply that the left side is at most $9\upsilon^{29}+\upsilon^{10}\le a$. Some choice achieves this: if every possible sample had a deficit larger than the bound, its expectation would also be larger. More formally the possible slot subsets are finite, so the expected weighted deficit is a convex combination of finitely many values. At least one of these values is no larger than their weighted mean. Sampling is only an existence proof. The search enumerates the counts by type and the sweep chooses positions. In particular no random reference coordinate has to be found by the algorithm.

\begin{center}
\begin{tikzpicture}[x=.91cm,y=.58cm,font=\small]
\foreach \u in {0,7}{
 \draw[fill=ink!4] (\u,0) rectangle ++(6,4);
 \foreach \x in {1,2,3,4,5}{\draw[black!45] (\u+\x,0)--++(0,4);}
 \draw[fill=gold!35] (\u,3) rectangle ++(2.3,1);
}
\filldraw[sea,fill=sea!40] (.1,.1) rectangle (.8,2.1);
\filldraw[sea,fill=sea!40] (1.2,.1) rectangle (1.7,2.1);
\filldraw[sea,fill=sea!40] (2.35,2.25) rectangle (2.95,3.8);
\filldraw[sea,fill=sea!40] (3.15,2.25) rectangle (3.9,3.8);
\filldraw[sea,fill=sea!40] (4.1,.1) rectangle (4.65,2.1);
\foreach \x in {.45,1.83,2.55,3.5,4.72,5.6}{\draw[ink,thick,dashed] (\x,0)--++(0,4);}
\filldraw[sea,fill=sea!40] (7,.1) rectangle (8,2.1);
\filldraw[sea,fill=sea!40] (10,2.25) rectangle (11,3.8);
\node at (3,-.55){one sample per cell};
\node at (10,-.55){two retained slots};
\draw[->,thick] (6.1,2)--(6.9,2);
\end{tikzpicture}\par
\begin{minipage}{.94\linewidth}\small
\refstepcounter{figure}\textbf{Figure~\thefigure.} The dashed lines hit three green pieces. The third cell from the left is blocked in the upper interval because its full width intersects the orange rectangle. The two surviving slots can represent different items of the corresponding types. This is a local example of a sample before any further trimming.
\end{minipage}
\end{center}

\subsection*{Finishing the objects for the sweep}
Partition the height into the $H/\gamma_0$ elementary rows. Larger objects occupy fixed horizontal intervals in each row. In the remaining window components the smaller wide slices still fit, by the sampling rule. There are at most $s+s'+1$ components per row: there are at most $s$ windows, and at most $s'$ larger objects are active in that row, because their widths are at least $\chi$. Removing one interval can increase the number of components by at most one. In each, cut at all slice boundaries in height. Record for each band the vector of counts of the $G$ smaller wide types side by side, with the band height as its weight. Preserve all type totals and total band height. If more than $G+1$ positive vectors remain, the vectors with a final coordinate one appended are linearly dependent. Subtract a multiple of the dependence up to the first zero weight, reversing its sign if necessary. The equations are preserved and repetition terminates. Each surviving vector originally fit in this component. Keep at most $G+1$ bands, and put the wide stacks together on the left. Round each band height down to a multiple of $\gamma_1=\gamma_0 \upsilon^{300}$. Retain its residual part on the right, and partition that part into slots of width $\chi$ for the smaller fine items, ignoring a remainder of width less than $\chi$.

We justify the resulting smaller fine capacity. The larger fine slots use no more total area than their original dilated positions, by trimming. The larger wide objects and fractional smaller wide slices also use no more area than their old separate slots. Hence the total residual window area before the two roundings is at least the true area of the smaller fine items originally inside windows. Rounding heights loses at most $\gamma_1$ times the number of bands in area. Rounding residual widths loses at most $\chi$ times the sum of all band heights, bounded by $\chi H(s+s'+1)$ if every component is counted. That last estimate would be too large. Instead merge this accounting across the sampled cells as follows.

The larger fine slots have boundaries on the $\chi$ grid. A residual component with both endpoints on that grid and no wide occurrence has width an exact multiple of $\chi$. Its loss is zero. At a horizontal line the other components either have an endpoint from a window or a larger wide item, or contain a smaller wide occurrence on that line. At most $4s$ components can have such an endpoint and at most $s$ further components contain an occurrence. Thus the loss of width integrated over height is at most $5sH\chi\le a$. This argument applies separately inside each surviving band after rounding. 

The total number of all smaller stacks and slots is at most
\[
 M_s=\left\lceil (H/\gamma_0)(s+s'+1)(G+1)(s+s'+1)\right\rceil
 \le \upsilon^{-100}/\beta .
\]
In fact $s'=\upsilon^{-40}$, $G\le 3+2/\upsilon^2$, $H<2$, and $1/\gamma_0<32/(a\beta)$. More explicitly, $s+s'+1\le3\upsilon^{-40}$, $G+1\le6\upsilon^{-2}$ and $H/\gamma_0<64/(a\beta)\le64/(\upsilon\beta)$. The product before taking the ceiling is at most $3456\upsilon^{-83}/\beta$, and adding one is dominated by $\upsilon^{-100}/\beta$. Hence $M_s\gamma_1\le(a/16)\upsilon^{200}$ and $M_s\zeta\le\upsilon^{900}$, whose sum is at most $a$. In particular the smaller wide stack shortage plus the last refusals cost at most $a$ height, by the filling rule below. The smaller fine slot capacity can be trimmed to at most the original inside smaller fine area by dropping slots until the next would exceed that area, with an additional loss at most $H\chi\le a$. Together the three losses for the smaller fine slots are at most $3a$ area.

\step{Why the two area comparisons use the same windows}
Write $A_W$ for the total window area. Before sampling, partition the space used there into larger wide positions, sources of smaller wide slices, larger fine positions and smaller fine positions. Unused positions need no assignment. The new larger wide objects and the slices use only their own disjoint sources. At each larger fine interval $I$ the retained slots use area at most $m_I|I|$ by trimming. Hence summing over $I$ charges them to disjoint original larger fine items, even if a slot extends beyond the item sampled. Slots can cover a position formerly occupied by a smaller fine item. This is safe because no such position is fixed. Subtracting these three charges from $A_W$ leaves at least the original smaller fine area. The configuration equations preserve the occupied slice area by multiplication with the type widths. This establishes the residual area comparison before either rounding. The estimate for the $\chi$ grid is made at this stage, before the later leftward movement in the sweep. After that movement the slots have already been created and need only retain their dimensions.

\step{A configuration in one component}
For a component of fixed width $u$ let $w_t$ be the rounded width of smaller wide type $t$. A configuration is an integer vector $a'=(a'_1,\dots,a'_G)\ge0$ with $\sum_t a'_tw_t\le u$. If $d_t$ is the total height of slices of type $t$ in this component and $v$ is the row height, the preceding argument uses the system
\[
 \sum_{a'} x_{a'}=v,\qquad
 \sum_{a'} a'_t x_{a'}=d_t\quad(1\le t\le G),\qquad x_{a'}\ge0 .
\]
The empty configuration is permitted. The equations show why we keep the length coordinate when reducing support. For example, take widths $0.4$ and $0.3$ and $u=1$. Durations $v/4$ for $(2,0)$ and $3v/4$ for $(1,2)$ supply heights $5v/4$ and $3v/2$. Their total area is $0.95v$. The remaining $0.05v$ lies in a single region of width $0.2$ and height $v/4$. The numerical example precedes grid rounding.

The algorithm does not have to guess a system for each of the exponentially many components. A positive duration creates $a'_t$ vertical stacks of type $t$ with that duration as height. We search directly for these stacks and retain only their total heights by type. Even if the search finds another arrangement, the filling bound per stack is unchanged.

\subsection{The aggregate tests}
Use $\gamma_1$ as final sweep step. Since $1/\upsilon=10^{15}k(s+1)(p+1)$ is an integer and $\gamma_0=\Delta/2^l$, the quotient $\Delta/\gamma_1=2^l(1/\upsilon)^{300}$ is an integer. In particular every coarse boundary is a sweep level. The dyadic fine lengths are multiples of $\gamma_0$ and hence also of $\gamma_1$. Enumerate the multiplicities of whole larger wide objects and larger fine slots, and the total heights in grid units for each type of smaller wide stack and for smaller fine slots. Bound the total number of smaller stacks and slots by $M_s$. Require the LP's larger wide multiplicities to equal the guesses after the permitted removals. For smaller wide types require the total guessed stack height never to exceed the selected height left after removals and the sum of the shortages to be at most $M_s\gamma_1$.

Write $A_f$ for the selected area of fine items, excluding the height band sent to the reserve, using $g(h)$ for the larger range and true heights for the smaller range. Require each larger fine type to supply at least the width of its slots in total. The smaller fine area must cover the total smaller fine slot area. Let $A_{\rm in}$ be the area of all fine slots, and $A_{\rm out}$ the free area outside windows and vertical boxes, calculated by summing free interval lengths times $\Delta$ in each row. Require
\[
 A_{\rm in}+A_{\rm out}\ge A_f-10r_0 .                 \tag{1}\label{r:area}
\]
This test is linear. The vertical construction below increases occupied area by at most $4\xi<r_0$, keeping the windows fixed. The fine items crossing coarse boundaries cost at most $(1+a)a$ in the area convention of $A_f$. The two inside losses cost at most $a+3a$. All other outside fine items have enough space in the original free area because their prescribed heights fit in their dilated slots. This proves~\eqref{r:area} for the witness. The LP does not guess the partition into inside and outside items.

For explicit accounting, partition $A_f$ by the original dilated positions into boundary crossings, inside larger, inside smaller and outside contributions. Write them as $A_\times,A_L,A_S,A_O$, using the type height whenever the type is larger. Let $A_{\rm out}^0$ denote the free area outside the fixed windows before the vertical rearrangement. Each surviving outside item lies in one row. We have
\[
 A_\times\le(1+a)a,\quad A_L+A_S\le A_{\rm in}+4a,\quad
 A_O\le A_{\rm out}^0\le A_{\rm out}+4\xi .
\]
The third inequality uses $g(h)\le H_0 h$ and the fact that the union of the windows is unchanged. The increase in occupied vertical area therefore subtracts the same amount from the outside area. Summing proves~\eqref{r:area}, since $(1+a)a+4a+4\xi<10r_0$. This proof does not require the outside items to retain their former coordinates.

\subsection{The states of the sweep}\label{r:states}
Fix the discrete windows in the coarse rows, their endpoints as symbolic variables, and the aggregate totals of the preceding subsection. We call an object either one whole larger wide rectangle, one larger fine slot, one smaller wide stack or one smaller fine slot. Its width is determined by its type; its height is a multiple of $\gamma_1$. Whole objects have fixed heights, whereas for the smaller objects we prescribe only the sum of their heights by type. The following lemma explains why a finite set of horizontal expressions suffices even though the window coordinates are not yet known.

\begin{lemma}[Horizontal coordinates for the sweep]\label{r:sweepcoords}
Let $x_1,\ldots,x_{q_{\rm end}}$ be the window endpoints including the walls, and let $\mathcal W$ be the set of object widths, including $\chi$. If the objects have a feasible placement with their prescribed grid intervals, there is one with the same vertical intervals and window memberships in which all left and right endpoints belong to
\[
 \mathcal X=\left\{x_i+\sum_{u\in\mathcal W}n_u u:
 n_u\in\mathbb Z_{\ge0},\quad\sum_u n_u\le s'\right\}.
\]
\end{lemma}
\begin{proof}
Fix a feasible placement. For each object $j$, let $L_j$ be the largest left endpoint and $R_j$ the smallest right endpoint of the windows it uses. These exist since the object has positive height and meets at least one coarse row. Write $w_j$ for its prescribed width and $x_j^*$ for its old left coordinate. Create an arc $i\to j$ if objects $i,j$ overlap in positive vertical length and object $i$ is to the left of object $j$. Since $w_i\ge\chi>0$, along the arc $x_i^*+w_i\le x_j^*$ and hence $x_i^*<x_j^*$. The directed graph has no directed cycle.

In an order with all predecessors first, set the new left coordinate
\[
 X_j=\max\big(\{L_j\}\cup\{X_i+w_i:i\to j\}\big).
\]
We prove $L_j\le X_j\le x_j^*$ by induction in that order. The first inequality holds by the maximum. All terms on its right are at most $x_j^*$: this holds for $L_j$ by the original containment and for each predecessor by the induction hypothesis and the arc inequality. Consequently $X_j+w_j\le x_j^*+w_j\le R_j$. Both containment and all arc inequalities are preserved. Pairs with disjoint vertical interiors need no arc, so no interiors overlap.

A maximizing term traces a chain back to some window endpoint. Adding the final width yields a right endpoint not exceeding one. Since the chain begins at a coordinate at least zero, and every added width is at least $\chi$, there are at most $1/\chi=s'$ additions, including the final one. The new left and right endpoints therefore have the claimed form.
\end{proof}

\step{Encoding the unknown endpoint comparisons}
Use also the list $\mathcal X^+$, defined in the same way as $\mathcal X$ but allowing $s'+1$ summands. Thus the right expression for any proposed left endpoint and type is included, even when the proposal turns out to be infeasible. We need the signs of pairwise differences of expressions in $\mathcal X^+$. In particular these compare an object endpoint with any window endpoint and with any other object endpoint.

For $m_1$ affine comparisons on $q_{\rm end}$ real coordinates there are at most $\sum_{j=0}^{q_{\rm end}}2^j\binom{m_1}{j}$ sign vectors, including ties. To see this, remove identically constant comparisons. When an additional comparison is inserted, its zero hyperplane can cut a relatively open face of the previous arrangement into three faces, increasing their number by two. The intersections of the cut faces with that hyperplane are distinct relatively open faces of the restricted arrangement in dimension at most $q_{\rm end}-1$. Faces contained in the hyperplane do not split. Thus the maximum face count satisfies
\[
 F(m,q)\le F(m-1,q)+2F(m-1,q-1),\qquad F(0,q)=F(m,0)=1.
\]
The displayed binomial sum follows by induction using Pascal's identity. This argument also covers repeated or dependent comparisons. Insert comparisons successively, retaining the three extensions (negative, zero, positive) of each surviving sign vector only when realizable by a rational LP. For strict inequalities require a common positive separation; cap it at one and maximize it. A finite list of strict comparisons satisfied at a point has a positive minimum margin. We only need a sign vector that additionally meets the geometric and assignment constraints in Section~\ref{r:search}; those are checked later.

\step{Dynamic program for one sign vector}
Let $Q=H/\gamma_1\in\mathbb Z$ be the number of fine grid intervals and let $\mathcal T_{\rm whole}$ and $\mathcal T_{\rm small}$ denote the sets of whole and smaller types, respectively. For $t\in\mathcal T_{\rm whole}$ let $m_t$ be its guessed multiplicity and $h_t^*$ its prescribed height in grid units. For $t\in\mathcal T_{\rm small}$ let $g_t$ be its guessed total height in grid units (thus $g_t\gamma_1$ is its total container height). All smaller objects together may number at most $M_s$. A table entry at level $j$ has the following components:
\begin{itemize}
\item $r_t$ for each whole type: its remaining multiplicity;
\item $a_t$ for each smaller type: the accumulated height, in grid units, of objects of this type already started;
\item $b$: the number of smaller objects already started;
\item a multiset of records $(t,E,f)$, where $E\in\mathcal X$ is a left expression and $f$ is the finishing level of an object already started but not yet deleted. Multiplicity in this list is permitted only if the subsequent geometric tests pass.
\end{itemize}
Put $A=s'$. No more than $A$ objects can be active over an open sweep interval because every width is at least $\chi$.

\smallskip\noindent\textbf{Initialization.} At $j=0$ mark the entry with $r_t=m_t$, $a_t=0$, $b=0$ and empty multiset reachable.

\smallskip\noindent\textbf{Transition at level $j<Q$.} For each reachable entry perform the following steps.
\begin{enumerate}
\item Delete finishing records with $f=j$. Enumerate a list of at most $A$ new objects. For each new whole object of type $t$ choose $E\in\mathcal X$ and length $h_t^*$. For each new smaller object choose $E\in\mathcal X$ and any integer length $h^*\in\{1,\ldots,Q-j\}$. Insert $(t,E,j+h^*)$, using the prescribed length for a whole object.
\item Decrease $r_t$ for every new whole object; increase the corresponding $a_t$ and $b$ for each new smaller object. Reject if a remaining multiplicity becomes negative, an accumulated height exceeds $g_t$, $b>M_s$, a finishing level exceeds $Q$, or the combined active list has more than $A$ records.
\item Determine the coarse row containing the open interval $(j\gamma_1,(j+1)\gamma_1)$. For every active record check that its horizontal interval $[E,E+w_t]$ lies in one window in that row. For each pair check $E+w_t\le E'$ or $E'+w_{t'}\le E$. Here $w_t$ is the width of type $t$. All comparisons are decided by the sign vector, including equality. Reject if any test fails.
\item Mark the updated entry at level $j+1$ reachable and store one predecessor together with the list of new objects used in this transition.
\end{enumerate}

\smallskip\noindent\textbf{Acceptance.} At level $Q$, delete records finishing at $Q$. Accept exactly if the multiset is empty, every $r_t=0$, each $a_t=g_t$ and $b\le M_s$. Save an accepting path.

\begin{lemma}[Correctness of the sweep]\label{r:sweepcorrect}
For any realization of the guessed comparisons by valid windows, the table accepts if and only if there is a placement of the guessed whole objects and smaller stacks or slots with the specified type totals and at most $M_s$ smaller objects, all contained in the windows and with grid-aligned vertical intervals.
\end{lemma}
\begin{proof}
First suppose the table accepts. Read the stored lists along its accepting path. For each new object at level $j$ evaluate its expression $E$ at the realized endpoint values and place it with bottom $j\gamma_1$, width $w_t$ and top $f\gamma_1$. The counters give the multiplicities, total heights and number bound by initialization, the updates and the acceptance conditions. Every object is active in all the elementary intervals comprising its vertical interior. All coarse boundaries are sweep levels. Therefore Step 3 establishes containment in the union of the windows throughout its vertical interval. If two objects overlapped in both interiors, their vertical overlap would contain an elementary open interval, since all their vertical endpoints are grid levels. They would be simultaneously active there and the pairwise test would have rejected the transition. This proves soundness for every realization of the same comparisons.

Conversely, from a feasible placement apply Lemma~\ref{r:sweepcoords}. Read its objects from bottom to top, starting each at its grid level and deleting each at its finishing level. At most $A$ meet an elementary interval, and hence at most $A$ start at one level. Their expressions occur in the enumerated list, every geometric test passes, and the counters at a prefix cannot exceed their final nonnegative totals. The resulting transitions constitute an accepting path. Storing only one predecessor for a table entry suffices: every future test depends solely on the four components of that entry, not on earlier decisions.
\end{proof}

\step{Counting table entries and transitions}
Let $d_{\rm typ}=|\mathcal T_{\rm whole}|+|\mathcal T_{\rm small}|$ and $X=|\mathcal X^+|$. The quantities $d_{\rm typ},A,q_{\rm end}$ are polynomial in $k$, and $Q,X$ are singly exponential in a polynomial in $k$. Indeed the number of nonnegative integer vectors of sum at most $s'+1$ on $\mathcal W$ is at most $(s'+2)^{|\mathcal W|}$. Every multiplicity and every total grid height is bounded by $AQ$, by counting active objects over all $Q$ intervals; larger guesses are rejected. There are at most $(1+AQ+M_s)^{2d_{\rm typ}+1}$ counter choices. Encode an active multiset as an ordered padded list of $A$ records; its number of choices is at most $(1+d_{\rm typ}XQ)^A$. The same bound holds for the new list, with length in place of finishing level. Multiplying the counter bound, the active-list bound, the new-list bound and the $Q$ levels gives at most $Q(1+AQ+M_s)^{2d_{\rm typ}+1}(1+d_{\rm typ}XQ)^{2A}=2^{k^{O(1)}}$ candidate transitions per sign vector. For at most $X^2$ comparisons, the number of realizable sign vectors satisfies
\[
 \sum_{j=0}^{q_{\rm end}}2^j\binom{X^2}{j}
 \le (q_{\rm end}+1)(2X^2)^{q_{\rm end}} .
\]
Here each summand is at most $(2X^2)^{q_{\rm end}}$ since $X\ge1$. Its logarithm is bounded by $\log_2(q_{\rm end}+1)+q_{\rm end}(1+2\log_2 X)=k^{O(1)}$, using $q_{\rm end}=k^{O(1)}$ and $\log_2 X=k^{O(1)}$. Thus the sign-vector enumeration and all the sweep tables together still require $2^{k^{O(1)}}$ work. Each elementary test involves only a polynomial number of comparisons. The stored path can be evaluated at the coordinates returned by the subsequent LP, without repeating the sweep. In particular we never guess an independent position for every object of an exponentially long placement.

\section{Vertical containers and a certificate for low items}\label{r:vertical}
We explain the vertical construction before the choice of orientations. At first assume that some critical items are known with their orientations, and that all other critical contributions have sufficiently small widths as specified below. All tall items will be assigned only to row boxes of compatible height, meaning at least their rounded height. Some low items of known orientation become individual boxes. The rest are packed in lanes at their exact rounded height. Intermediate lanes are kept separate from low lanes even at equal rounded height.

\subsection{Absolute constants and global width}
The following constants depend only on $c$ except for $P$ and bounds involving $P$. They can be extremely large.
\begin{align*}
 \eta&=1/(10^7B_{\rm v}),&\xi&=\eta/(100B_{\rm v}),&
 C_1&=10^4(B_{\rm v}+1)^2/\xi,\\
 \theta&=\eta/(100C_1),&d_1&=\lceil10(B_{\rm v}+1)/\theta\rceil,&
 C_2&=\lceil100C_1(1+B_{\rm v}2^{d_1}/\theta)\rceil,\\
 \theta_0&=1/(10^6 C_2),&d_2&=\lceil10(B_{\rm v}+1)/\theta_0\rceil .
\end{align*}
Put
\[
 P=\ce{10^5(B_{\rm v}+1)(J+1)^3(s'+1)/a},\qquad
 \lambda_*=\theta_0 2^{-d_2}/P,\qquad
 K^+=\ce{C_2(P+B_{\rm v}/\lambda_*)}+1 .
\]
This completes the definition used in Section~\ref{r:trial}. In particular $B_{\rm v}=2^{28}$ implies $\eta=1/(10^7B_{\rm v})$ and $\xi=1/(10^9B_{\rm v}^2)<1.4\cdot10^{-26}$. Hence $4\xi<r_0$ and $4H\xi<r_0/2$, since $H<2$ and $r_0=10^{-12}$. Also $4B_{\rm v}\xi=\eta/25$ and $4C_1\theta=\eta/25$. These two identities are the local loss bounds used in Section~\ref{r:exist}. Finally, $K^+\le C_2(P+B_{\rm v}P2^{d_2}/\theta_0)+2=O(P)$: all factors except $P$ are absolute constants. This is why the width-band iteration has polynomial dependence on $s'$ despite the extremely large coefficients. For known low items take the first $\lambda=\theta_0 2^{-j}/P$ with $0\le j\le d_2$ satisfying
\[
 \lambda(P+N_0)\le4\theta_0,\qquad
 N_0=\#\{\text{known low items of width greater than }\lambda\}.
\]
Their widths sum to at most $1/c\le B_{\rm v}$ by area, since each known low height exceeds $c$. Write $\lambda_j=\theta_0 2^{-j}/P$ and $N_j=\#\{w:\ w>\lambda_j\}$. Interchange the sums over $j$ and over widths. A width $w$ contributes at most $2w$ to $\sum_{j=0}^{d_2}\lambda_j N_j$, because the terms below $w$ form a decreasing geometric sequence of ratio $1/2$. Consequently
\[
 \sum_{j=0}^{d_2}\lambda_j(P+N_j)
 \le 2\theta_0+2B_{\rm v}.
\]
If every candidate had $\lambda_j(P+N_j)>4\theta_0$, the same sum would exceed $4\theta_0(d_2+1)>40(B_{\rm v}+1)$, a contradiction. Hence the first satisfying candidate exists. This also shows why the global cutoff is selected using a deterministic count rather than by guessing identities of large items. These $N_0$ items are unmarked and have individual boxes. The other ordinary low items are marked. A few exceptional items specified later have no lane at all. Put
\[
 K=\ce{C_2(P+N_0)}\le K^+,\qquad 100K\lambda<1/100 .
\]
The last inequality follows by substitution. We count each tall row box, individual low item and ordinary low lane once. For intermediate lanes count one unit per distinct horizontal projection. We will have at most $K$ units and hence at most $(J+1)K$ vertical boxes. A horizontal line through open interiors meets at most $K$ vertical boxes.

\subsection{Guessed totals}
Let $q_i$ be the total width of ordinary marked items of rounded low height $i$, and $Q_i=\sum_{j\ge i}q_j$. In the LP these may be fractional totals. Require $\sum q_i\le B_{\rm v}$. Guess zero totals exactly. At positive levels guess powers of two $l_i,z_i$ with
\[
 l_i\le q_i<2l_i,\qquad 2Q_i\le z_i<4Q_i,\qquad
 u_i=z_i/(256B_{\rm v}).
\]
Section~\ref{r:orient} bounds the number of guesses. Cut at distances $u_i$ from both walls and also $z_i$ when $z_i\le1/4$. Include the walls and the centre. This makes at most $4J+2$ regions, all vertical strips. Let $r_D$ be the larger distance from the nearer wall in region $D$ and let $l_D$ be its length horizontally. Consecutive positive radii are distinct dyadic powers, so $r_D/2\le l_D\le r_D$. A nonindividual low lane of height $i$ may occur only in a region with $r_D\ge\eta Q_i/(10B_{\rm v})$. We guess and enforce comparisons to the variable totals.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=11cm,y=.72cm,font=\small]
\fill[gold!20] (0,0) rectangle (.06,2);
\fill[gold!20] (.94,0) rectangle (1,2);
\fill[sea!13] (.06,0) rectangle (.94,2);
\fill[sea!30] (.22,0) rectangle (.78,2);
\draw (0,0) rectangle (1,2);
\foreach \x in {.06,.22,.5,.78,.94}{\draw[dashed] (\x,0)--(\x,2);}
\draw[fill=ink!32] (.36,.65) rectangle (.60,1.30);
\node at (.48,.97){lane};
\node[below] at (.03,0){$0$};
\node[below] at (.06,-.55){$u_i$};
\node[below] at (.22,0){$z_i$};
\node[below] at (.5,0){$1/2$};
\node[below] at (.78,0){$1-z_i$};
\node[below] at (.94,-.55){$1-u_i$};
\node[below] at (.99,0){$1$};
\node at (.5,2.4){outer certificate interval};
\draw[<->] (.22,2.1)--(.78,2.1);
\end{tikzpicture}
\caption{The two central intervals for a positive threshold $i$ with $z_i\le1/4$. The inner alternative uses $[u_i,1-u_i]$ and also bounds leftover width by $u_i$. The outer alternative uses the smaller interval $[z_i,1-z_i]$. A marked lane must have a sufficiently long intersection with the designated interval. Margins are exaggerated. Other thresholds introduce additional cuts.}
\label{fig:regionalcertificate}
\end{figure}
\step{Local width limits}
Let $n_D$ count unmarked items meeting $D$ in positive width. We guess these counts and check them. A cut crosses at most $B_{\rm v}$ such items. Hence
\[
 \sum_D n_D\le N_0+B_{\rm v}(4J+1),\qquad
 p_D=(s'+1)(J+1)^2+n_D,\qquad \sum_Dp_D\le N_0+2P .
\]
Guess a local limit $t_D=\theta l_D 2^{-j}/p_D$ with $0\le j\le d_1$. In the reference choose it so
\[
  t_D(p_D+n'_D)\le4\theta l_D,                         \tag{2}\label{r:local}
\]
where $n'_D$ counts ordinary marked items wholly in $D$ of width above $t_D$ that are actually present in the reference. Here is the local version of the argument. Let the candidate thresholds be $t_j=\theta l_D2^{-j}/p_D$. Each marked item wholly in $D$ in the reference contributes its width to the count of widths above a threshold. Integrating the number of such items on each vertical line gives total width at most $B_{\rm v}l_D$. By summing the geometric sequence for each width, $\sum_j t_j n'_D(t_j)\le2B_{\rm v}l_D$. Also $\sum_j t_jp_D\le2\theta l_D$. If all $d_1+1$ products exceeded $4\theta l_D$, their sum would exceed $4\theta l_D(d_1+1)>40(B_{\rm v}+1)l_D$, which is impossible. The algorithm tries the finitely many candidate indices; it does not need to know the reference counts.

Fix a bound independent of the chosen labels,
\[
 T_*=\ce{10^6 B_{\rm v}\,2^{d_1}(P+B_{\rm v}/\lambda_*+1)/(\eta\theta)+2B_{\rm v}/\lambda_*}.
\]
In this section and the sections that follow, an index $i$ for a rounded height stands for its grid value $i\in\{\Delta,2\Delta,\ldots,1\}$ (not the integer numbering of that grid value). At height $i$ call a marked width microscopic if it is at most $l_i/T_*$. Each other marked label is known by the orientation procedure and there are at most $2T_*$ of them per height. Indeed more would have width above $2l_i$ in total, contradicting $q_i<2l_i$. Reject a guess violating this count before branching over the labels. If zero was guessed, reject any positive known contribution and forbid all ordinary contributions at that height. A microscopic item is narrow enough for every allowed region because
\[
 t_D\ge\theta\,2^{-d_1}\eta Q_i/(20B_{\rm v} p_D)\ge l_i/T_*.
\]
Guess an individual box, one allowed regional list with $w\le t_D$, or an omission for each nonmicroscopic marked label. Microscopic items use one common list at their height.

\subsection{The LP conditions}
For each allowed pair let $C_{iD}$ be total nonindividual lane width, $b_{iD}$ the number of these lanes, $V_{iD}$ the width assigned to the regional list and $m_i^{\rm mic}$ the microscopic supply at that height across all regions. Introduce $f_{iD}\ge0$ with
\[
 C_{iD}\le V_{iD}+f_{iD},\qquad \sum_D f_{iD}\le m_i^{\rm mic}.
\]
Use zero entries for disallowed pairs. Let $C_i$ include the $C_{iD}$ and the individual marked widths of height $i$. Require $C_i\le q_i$. Define
\[
 Z_i=\sum_{j\ge i}\left(q_j-C_j+\sum_D\min(C_{jD},b_{jD}t_D)\right),
 \quad Z'_i=Z_i+\eta Q_i .
\]
Guess which term attains each minimum and impose its ordering. The last allowance pays for orientation rounding. Require $Z'_i\le10^{-6}$. Put
\[
 F_* =10^7(K^++P+1)^2(J+1)^2(B_{\rm v}+1)^2 .
\]
At each positive level $i$ name a marked lane of height at least $i$ satisfying one of the following. An individual marked box counts as a lane here.
\begin{enumerate}
\item Its intersection with $[u_i,1-u_i]$ has length at least $Q_i/F_*$ and $Z'_i\le u_i$.
\item We have $z_i\le1/4$ and its intersection with $[z_i,1-z_i]$ has length at least $Q_i/F_*$.
\end{enumerate}
For instance introduce a variable for the left endpoint of a common subinterval of the required length. This is a linear test. Even a lane that ends up empty can be used geometrically.

For intermediate heights impose that lane capacities do not exceed their respective input widths and that total shortage multiplied at each height by that rounded height sums to at most $4H\xi$. No certificate is required for these lanes.

\subsection{Why the certificate suffices}\label{r:filllow}
\begin{lemma}[Remaining ordinary low width]\label{r:lowcertificate}
Suppose a discrete vertical description and its aggregate assignments satisfy the LP conditions above. Suppose the only change in ordinary low supply on choosing whole items is a change of at most $\eta q_i$ in microscopic width at every height $i$. The algorithm below leaves ordinary low items at heights at least $i$ of total width at most $Z'_i$ and $(1+\eta)Q_i$. Moreover, for any positive $r$ not exceeding that remaining width, there is a marked lane of rounded height at least $i$ meeting $(r,1-r)$ in positive length and of width at least $r/(2F_*)$.
\end{lemma}
\begin{proof}
After choosing whole orientations let the microscopic supply at each height change by at most $\eta q_i$. Place individual items. Fill the lanes of each region from its own list, closing a lane on refusal and retrying the same item in the next. Then use the common microscopic list on the still unused suffixes of all lanes at the given height. Place the contents flush left.

Fix a rounded low height $i$. Let $I_i$ denote the total width of individual marked items of that height and let $V_i^{\rm om}$ be the width of nonmicroscopic marked items omitted from the layout. Write $P_D$ for the width placed from the list assigned to region $D$ (before using the microscopic list). The LP supply and capacity definitions give
\[
 q_i=I_i+V_i^{\rm om}+\sum_D V_{iD}+m_i^{\rm mic},
 \qquad C_i=I_i+\sum_D C_{iD}.
\]
All nonmicroscopic widths in these identities are unchanged after rounding. Let $\widehat m_i$ be the actual microscopic width after choosing whole orientations. Then $|\widehat m_i-m_i^{\rm mic}|\le\eta q_i$. Write $E_i$ for the actual unplaced ordinary width at height $i$ and $S_{iD}=\min(C_{iD},b_{iD}t_D)$ for the refusal allowance of region $D$.

\step{Case 1: microscopic items remain}
Every unused lane suffix has refused a microscopic item, whose width is at most $t_D$ in region $D$. Thus the sum of unused capacities in that region is at most $S_{iD}$. Individual boxes are full. The total placed width is at least $C_i-\sum_D S_{iD}$, while the actual total supply is $q_i+\widehat m_i-m_i^{\rm mic}$. Subtracting yields
\[
 E_i\le q_i-C_i+\sum_D S_{iD}+\eta q_i.
\]

\step{Case 2: all microscopic items fit}
Every leftover now belongs to an omitted nonmicroscopic item or to an unexhausted regional list. For an exhausted regional list $P_D=V_{iD}$; the LP inequality $C_{iD}\le V_{iD}+f_{iD}$ implies $C_{iD}-P_D\le f_{iD}$. For an unexhausted list every unused suffix refused an item of width at most $t_D$, so $C_{iD}-P_D\le S_{iD}$. Adding these inequalities over the two sets of regions gives
\[
 \sum_D(C_{iD}-P_D)\le \sum_D f_{iD}+\sum_D S_{iD}
 \le m_i^{\rm mic}+\sum_D S_{iD}.
\]
Using the two identities for $q_i$ and $C_i$, and the fact that no microscopic item remains, we obtain
\begin{align*}
 E_i&=V_i^{\rm om}+\sum_D(V_{iD}-P_D)\\
 &= (q_i-C_i)-m_i^{\rm mic}+\sum_D(C_{iD}-P_D)\\
 &\le q_i-C_i+\sum_D S_{iD}.
\end{align*}
The original microscopic supply cancels exactly. This case does not even need the extra allowance $\eta q_i$.

In both cases $E_i\le q_i-C_i+\sum_D S_{iD}+\eta q_i$. Summing over rounded heights $j\ge i$ gives $Z'_i$ by its definition. Independently, the actual total ordinary supply at these heights is at most $\sum_{j\ge i}(1+\eta)q_j=(1+\eta)Q_i$, so this is also a bound on the leftover width.

Consequently, if $r$ is any positive part of that leftover width, the named lane meets $(r,1-r)$ in positive length and has width at least $r/(2F_*)$. Indeed $r\le u_i$ in the first case and $r\le2Q_i\le z_i$ in the second. Its own width is at most $1/2$ by the region cut or the individual bound $\lambda$.
\end{proof}

\section{Existence of a vertical description}\label{r:exist}
Use the reference packing after the orientation preprocessing of Section~\ref{r:orient}. The only discrepancy allowed for ordinary marked items is a missing microscopic contribution of at most $\eta q_i$ at each height. This is included in $q_i$ but absent from the geometry. All tall items used by the witness are present. We have already removed any items explicitly sent to reserves. Fix disjoint windows before changing the vertical objects. In this proof a movable profile includes both the nonindividual low intervals and all the intermediate intervals over a point of the horizontal axis. Both kinds move together. Only the former enter width estimates.

\subsection{Individual boxes and columns}
Make all unmarked low items individual. Make a nonmicroscopic marked item individual if it crosses a region boundary strictly or if it is in one region and wider than $t_D$. All other nonmicroscopic marked items lie wholly within one region. Give them that region's list if allowed, and otherwise leave them outside. For microscopic items retain their fractional contributions only where their height is allowed. At this stage every nonindividual low item may be sliced vertically in the proof. At threshold $i$ the total dropped width at heights $j\ge i$ due to disallowed regions is at most
\[
 2B_{\rm v}\frac{\eta Q_i}{10B_{\rm v}}=\eta Q_i/5 .
\]
Indeed $Q_j\le Q_i$ and all the dropped pieces lie in these two margins. The computation counts lengths of pieces, with multiplicity at most $B_{\rm v}$. Even without restricting to a threshold, in one region the occupied low width is at most $B_{\rm v} l_D$.

Cut the strip vertically at region boundaries, window endpoints and individual low endpoints. Each cut crosses at most one tall projection strictly. Keep every tall item so crossed in a separate row box across its original projection. Add both endpoints of each such row box as cuts. These new endpoints cannot cross another tall interior. Within each resulting column the windows, individual low items and separate row boxes occupy a fixed set of grid rows throughout its width.

\step{A local count}
The initial number of cut positions in $D$, including its boundaries, is at most
\[
 2+2sJ+2n_D+2n'_D+4B_{\rm v} .
\]
Indeed an individual marked item that was made individual for crossing a region boundary and has an endpoint inside $D$ crosses one of its two boundaries. At most $B_{\rm v}$ such items cross each. Adding endpoints of separately kept tall items can create at most twice as many new cuts from tall items hit inside $D$, and at most four more from tall projections crossing its boundaries. For clarity put $A_D=p_D+n'_D$, and write $M_D=2+2sJ+2n_D+2n'_D+4B_{\rm v}$. Since $(s'+1)(J+1)^2\ge1+sJ$, $M_D\le2A_D+4B_{\rm v}$. Each of the original cuts contributes at most two new endpoints, plus at most four from the boundary-crossing tall boxes. Thus the number of resulting columns is at most $3M_D+4\le6A_D+12B_{\rm v}+4\le30(B_{\rm v}+1)A_D$, using $A_D\ge1$. A tall row box crossing multiple columns is counted only once as a box.

\subsection{Protecting a lane before any losses}
For each threshold $i$ inspect the marked width at heights at least $i$ in the reference packing, before dropping anything. Count a portion of width $w$ in a column as $w$, even if the rectangle continues outside the column. Choose the outer certificate, with radius $z_i$, if $z_i\le1/4$ and the width inside $[z_i,1-z_i]$ is at least $Q_i/(512B_{\rm v})$. Otherwise choose the inner one with radius $u_i$. The latter central interval always has marked width at least
\[
 (1-\eta)Q_i-2B_{\rm v}u_i\ge Q_i-Q_i/16.
\]
Here $u_i=z_i/(256B_{\rm v})<Q_i/(64B_{\rm v})$. In both cases the central interval used is a union of regions. Its contributing nonindividual pieces are eligible because $u_i\ge Q_i/(128B_{\rm v})>\eta Q_j/(10B_{\rm v})$ for $j\ge i$.

For one threshold, group these contributions by column and by the rounded tall height present at the horizontal coordinate, allowing a label for absence. A column with a separate spanning row box uses one label. There are at most $J+1$ labels per column. Inside each group distinguish the individual marked low rows and the exact rounded heights of the nonindividual low contributions. There are at most $B_{\rm v}+J$ such choices. Pick a largest contribution. If it comes from an individual item, its entire box stays fixed, and the counted width certifies the required intersection. Otherwise designate this column and tall label as protected. All tall items of this label in that column will form one group. There are at most $J$ designations in all, since at most one designation is made per positive height threshold. Different thresholds may use the same group.

\step{Why it suffices to protect one group}
We give a quantitative check below after bounding the number of columns. A designation will preserve the chosen total low width, although the low positions may change. It is essential that we move only within the same column, which lies inside the designated central interval. An item of the chosen height can be present at several vertical positions on one line. The final count divides the protected total by the number of lanes, unless it is already concentrated. We give an explicit polynomial accounting of this division below.

\subsection{Grouping the remaining tall items}
Within one column, every tall item that is not separately kept lies wholly in the column. Permute vertical strips so as to put all tall items of a protected label together. Keep the strips of one tall item together and in order. Likewise group the strips with no tall item. This preserves the reserved rows because they were constant throughout the column. Nonindividual low pieces move with the strips.

In the rest of this grouping argument, when we move a low profile we always carry its intermediate intervals too. Separate equations will preserve their totals. Every tall interval in this column must lie in the same free vertical component containing $m$. To see this, each has its bottom at most $H_0/2<m$ and top at least $H_0/2+4a>m$ by Section~\ref{r:grid}. The component is obtained by excluding windows and individual low items. Its lower endpoint $y$ is at most $m$. In one protected group of actual rounded height $h$, use a single row box starting at $y$ of height $\max(h,m)$. It fits because each original enlarged interval had length at least $\max(h,m)$. At every horizontal position put all nonindividual low intervals in that component consecutively above the row box, preserving their order on that line. Their total height fits because the original enlarged tall interval was at least as high as the row box. Other free components are unchanged. This rearrangement has grid endpoints. 
A separately kept tall row box can instead retain a subinterval of its old interval of length $\max(h,m)$ containing $m$, so it can span many columns.

\step{A shift measured in width}
In a column of width $x$, let $b_0=\xi x$. Among the remaining tall items give each item of width greater than $b_0$ its own row box, with the same treatment as a protected height. There are at most $1/\xi$ of them. Sort the rest by nonincreasing rounded height and concatenate their projections. Partition their starting ranks into intervals $[t b_0,(t+1)b_0)$. A group consists of whole consecutive items. Its row box height is the maximum of $m$ and the rounded height of its first item.

Take a prefix of whole groups until its width $d_0$ reaches $2b_0$, or all groups if this is impossible. Each group has width at most $2b_0$ because its starts span less than $b_0$ and its last item is at most $b_0$ wide. Thus $d_0\le4b_0$. Keep every tall item. Leave the prefix without nonindividual low items. For each later group and each horizontal position of rank $z$ in that group, take the low profile from position $z-d_0$ of the original sorted list.

If the target group has index $t$, its last item ends before $(t+2)b_0$, and so
\[
 0\le z-d_0 <(t+2)b_0-2b_0=t b_0 .
\]
The source item started before the first item of the target group. Its rounded height dominates the group's maximum. Its enlarged height also dominates $m$: the rounded tall height exceeds $1/2$, and the enlargement by $4a$ gives length greater than $1/2+4a>m=1/2+3a$. Merely containing the level $m$ would not by itself establish this length bound. Therefore the target row box can be aligned at the common component bottom as above and the copied low intervals fit above it. The source positions are used once, except for the final suffix of length $d_0$ that is omitted. When there is no later group the full list is the omitted suffix. At most $4B_{\rm v}\xi x$ low width is lost, since each source line carries at most $B_{\rm v}$ such intervals. There are at most $1+1/\xi$ groups. This operation is confined to nonprotected labels.

\begin{center}
\begin{tikzpicture}[x=1.09cm,y=.63cm,font=\small]
\foreach \x/\w/\h in {0/1/3.5,1/.9/3.4,1.9/1.35/3.15,3.25/.95/3,4.2/1/2.95,5.2/1.5/2.7,6.7/1.1/2.55,7.8/1.25/2.4,9.05/1/2.25,10.05/1.1/2.1}{
\draw[fill=ink!15] (\x,0) rectangle ++(\w,\h);}
\draw[fill=sea!30] (0,3.75) rectangle (6.95,4.35);
\draw[fill=gold!35] (6.95,3.75) rectangle (11.15,4.35);
\node at (3.475,4.05){source profiles kept};
\node at (9.05,4.05){omitted suffix};
\draw[fill=ink!12] (0,-1.45) rectangle (4.2,-.75);
\draw[fill=sea!30] (4.2,-1.45) rectangle (11.15,-.75);
\node at (2.1,-1.1){empty prefix};
\node at (7.675,-1.1){copied profiles};
\draw[->,thick,ink] (0,-.4)--node[fill=white,inner sep=.8pt]{$d_0$}(4.2,-.4);
\end{tikzpicture}\par\smallskip
\begin{minipage}{.94\linewidth}\small
\refstepcounter{figure}\textbf{Figure~\thefigure.} The upper bars show the order of whole tall items. The low and intermediate pieces in each copied profile move together to the right by $d_0$. The diagram displays height order schematically. It does not scale or cut a tall item.
\end{minipage}
\end{center}

\subsection{One support reduction per region}
A group here means a part of a column having constant reservations and one common tall row box, or no such row box. Within a group a pattern is the joint list of disjoint nonindividual low and intermediate grid intervals present on a vertical line. Keep the two classes separately labelled, including when their rounded heights agree. It includes their precise positions. Record the counts by height. Weight each pattern by its total horizontal length. We use \emph{one} system for all groups of a region $D$. It has a length equation for each group and one total-width equation per low height. To protect a designated nonindividual contribution include also one equation for its height in its own group. Keep its original total, after concatenation of the protected label. Only designated contributions have these additional equations.

A solution exists by the preceding rearrangement. Applying the linear-dependence argument of Section~\ref{r:sweep} to this system leaves at most the number of equations in positive patterns. For each group concatenate its surviving patterns at their new widths. Each one uses its own original grid positions and is feasible throughout its group. A pattern boundary inside the projection of a tall item has no effect on that item, which occupies a separate, uninterrupted row box. Each low interval of a surviving pattern gives one lane. Its width is at most the width of its region, hence at most $1/2$.

\step{The equations that must survive together}
Here is the full system for one region. Let $b$ range over the groups in that region, $x_b$ be a group length, and $P$ range over the patterns that occur in that group. Let $L_i(P)$ and $I_i(P)$ count respectively the low and intermediate intervals of height $i$. Use weights $y_{bP}\ge0$. With $l_i^D$ and $t_i^D$ denoting retained widths after the shift, impose
\begin{align*}
 \sum_P y_{bP}&=x_b &&\text{for each group }b,\\
 \sum_{b,P}L_i(P)y_{bP}&=l_i^D &&\text{for each low height }i,\\
 \sum_{b,P}I_i(P)y_{bP}&=t_i^D &&\text{for each intermediate height }i,\\
 \sum_P L_i(P)y_{bP}&=l_{bi}^D &&\text{for each designated pair }(b,i).
\end{align*}
Here $l_{bi}^D$ is the width in the chosen group at the chosen low height, counting multiplicity. If there are two such intervals in one pattern, its coefficient is two. Designations with identical pairs use just one equation. The original weights solve all four families simultaneously. Whenever the positive columns are dependent, choose a nonzero dependence $d$ supported there. Its entries sum to zero by the group equations. Thus it has both signs. Subtract $\min_{d_j>0}(y_j/d_j)$ times $d$ from the current weight vector, where $j$ indexes columns. This annuls at least one positive entry and preserves every equality and nonnegativity. In particular the reduction cannot delete a protected contribution or replace an intermediate interval by a low one.

For example, consider two groups of equal width, each allowing an empty pattern and a pattern with one low interval of the same height. A total of one group's width of low intervals can all go into either group. If only the first group lies inside the designated central interval, the total alone gives no protection. This explains the last family of equations. The weights serve only to prove existence. The search directly guesses the resulting lanes and checks the certificate.

\step{Counting boxes}
Put $A_D=p_D+n'_D$. There are at most $30(B_{\rm v}+1)A_D$ columns in $D$. Per column we need at most $4+2/\xi$ groups apart from the extra protected labels. The total number of extra labels in that region is at most $J$, since there are at most $J$ protected thresholds in the entire problem. Hence the number of groups in $D$ is at most
\[
 30(B_{\rm v}+1)A_D(4+2/\xi)+J\le 200(B_{\rm v}+1)A_D/\xi .
\]
A separately kept tall row box can be charged to one of the columns it meets. Within a column with such a row box there is just one group. The intermediate intervals in the joint patterns add at most $J$ further total-width equations, separate from the low equations. Thus we add at most $3J$ equations beyond the group equations. A pattern contributes at most $B_{\rm v}$ low lanes and one projection of intermediate lanes. Individual low items meeting $D$ number at most $n_D+n'_D+2B_{\rm v}$. Write $g_D$ for the number of groups on the preceding display. There are at most $g_D+3J$ surviving patterns, each contributing at most $B_{\rm v}+1$ units. The number of tall row boxes charged here is at most $2g_D$ (one per group and, conservatively, one separately kept row box per column). The number of individual low items is at most $A_D+2B_{\rm v}$. Therefore the total number of units is at most
\begin{align*}
 &(B_{\rm v}+1)(g_D+3J)+2g_D+A_D+2B_{\rm v}\\
 &\qquad\le 400(B_{\rm v}+1)^2 A_D/\xi
     +3(B_{\rm v}+1)A_D+A_D+2B_{\rm v}\\
 &\qquad\le 10^4(B_{\rm v}+1)^2 A_D/\xi=C_1 A_D .
\end{align*}
Here we used $J\le A_D$, $B_{\rm v}+3\le2(B_{\rm v}+1)$ and $\xi<1$. The number of columns and groups is also bounded by this expression. Moreover
\[
 n'_D t_D\le B_{\rm v} l_D,\quad t_D\ge\theta l_D\,2^{-d_1}/p_D,\quad
 A_D\le(1+B_{\rm v}2^{d_1}/\theta)p_D .
\]
The first inequality follows by integrating the line count over $D$: each of the $n'_D$ items has width greater than $t_D$. Dividing it by the second inequality's positive lower bound on $t_D$ gives the third. Thus the total number of units, columns or groups is at most
\[
  C_1(1+B_{\rm v}2^{d_1}/\theta)(N_0+2P)\le C_2(P+N_0)\le K,
\]
where $C_2\ge100C_1(1+B_{\rm v}2^{d_1}/\theta)$. In particular
\[
 \sum_j b_{jD}t_D\le C_1 A_Dt_D\le4C_1\theta l_D\le\eta l_D/10.
\]
We used one support reduction for the entire region. Paying $J$ additional equations in every column would introduce an unwanted dependence on $k$ in this last estimate.

\step{Width of the protected lane}
At most $K(J+1)(B_{\rm v}+J)$ contributions were compared at each threshold. The factors count columns, tall labels (including absence), and low classes respectively. In a column the individual boxes are present throughout its width, so at most $B_{\rm v}$ of them can occur. The other contributions use at most $J$ rounded low heights. The sum compared is at least $Q_i/(512B_{\rm v})$ in the outer case by its definition, and in the inner case by the central-width bound above. Hence a largest contribution has at least that sum divided by the number of contributions. For an individual item the chosen intersection remains where it was. Otherwise the protected contribution survives in at most $K$ low lanes in its column. One has width at least
\[
 Q_i/(512B_{\rm v} K^2(J+1)(B_{\rm v}+J))\ge Q_i/F_* .
\]
For the displayed inequality, use $B_{\rm v}+J\le(B_{\rm v}+1)(J+1)$, $K\le K^+$ and $512<10^7$ in the definition of $F_*$. The lane (or the chosen part of an individual box) lies inside the designated central interval.

\step{Accounting for losses}
On any region the tall shift drops at most $4B_{\rm v}\xi l_D$ low width. Together with the refusal allowance this is at most $(4B_{\rm v}\xi+4C_1\theta)l_D=2\eta l_D/25\le\eta l_D$. These estimates sum over regions of total length one. The eligibility loss is at most $\eta Q_i/5$. The missing microscopic supply and the change allowance together cost at most $2\eta Q_i$. Consequently
\[
 Z'_i\le \eta+3\eta Q_i\le \eta(1+3B_{\rm v})<10^{-6}.
\]
If $z_i>1/4$ then $Q_i>1/16$, so the bound is at most $19\eta Q_i\le u_i$. In the remaining inner case the central interval of radius $z_i$ contained less than $Q_i/(512B_{\rm v})$ of the reference width in question. There the lost width plus the refusal allowance cannot exceed the original present width. Indeed the minimum defining that allowance is at most the capacity retained there. Individual items contribute no loss. The two margins have total length $2z_i$, so
\[
 Z'_i\le Q_i/(512B_{\rm v})+2\eta z_i+3\eta Q_i
 \le (1/(512B_{\rm v})+11\eta)Q_i\le u_i .
\]
For the numerical comparisons, $u_i\ge Q_i/(128B_{\rm v})$ and $\eta=1/(10^7B_{\rm v})$. Thus $19\eta<1/(128B_{\rm v})$ and $1/(512B_{\rm v})+11\eta<1/(128B_{\rm v})$. Also $\eta(1+3B_{\rm v})<10^{-6}$. This proves both alternatives. Set $f_{iD}$ to the microscopic widths originally used there, allowing lost contributions to be omitted. This gives the required regional supply bounds.

The omitted suffix of a column of width $x$ loses at most $4H\xi x$ intermediate area. For each low height separately, the total retained width in each region comes from a subset of the original contributions there. For each intermediate height the same statement holds because we preserved its equation separately. Thus no capacity has been counted twice. The tall row boxes in the shifted part have heights bounded by the old enlarged heights at their sources. The prefix uses height at most one over length at most $4\xi x$. Other tall groups only shrink, and all low and intermediate totals only decrease. Thus total intermediate shortage is at most $4H\xi$ and the increase in occupied area is at most $4\xi$, as required by the fine area test.

\step{Closing the supply argument}
For a regional list, count every retained piece against the entire width of its original label. An individual label has no such charge. For a microscopic item, count each retained horizontal piece against that item's single common supply. The pre-reduction shift is injective on the copied ranks, and an individual rank is used in only one region. The reduction then preserves each regional height total. Thus for each allowed pair one can take $f_{iD}=\max(0,C_{iD}-V_{iD})$, which is no greater than the retained microscopic width before reduction. Summing over $D$ proves the microscopic constraint. A piece split at a wall of a region has participated in this argument only through its length. The algorithm later places that label whole or leaves it for the last repair.

\section{Choosing orientations}\label{r:orient}
The orientation LP has a separate variable for each label and allowed destination. Several parameters below have generous margins to keep the counts independent of the order in which the branches are generated.

\step{One polynomial bound}
Let $D_f$ be the number of possible larger fine types, counted by the scales and lengths in Section~\ref{r:sweep}. Let $D_w$ bound the number of larger wide types there, using the bound $2D+\lceil10DH_0s/a\rceil$. Use the integer
\[
 \begin{aligned}
 U=\Big\lceil 10^{30}\big(&1+K^++F_*+T_*+P+N+D_w+D_f+G\\
 &+J+s'+B_{\rm v}+1/\eta+1/a+1/\lambda_*\big)\Big\rceil .
 \end{aligned}
\]
When a type list would require knowing orientations, use the bounds for all options. These formulas are independent of any later decisions. Write
\[
 F=U^4,\qquad C_0=U^{200},\qquad C_*=U^{500},
 \qquad \kappa=U^{-5},\qquad \omega=U^{-1000}.
\]
All are polynomial or inverse polynomial in $k$. We use $F$ to bound the number of split items. The large gap between $C_0$ and $C_*$ is for a case with many identical pairs of rounded heights.

\subsection*{Order of computing the parameters}
Figure~\ref{fig:fast-parameters} collects the dependencies from Sections~\ref{r:trial}, \ref{r:sweep} and~\ref{r:vertical}. To see that the construction is non-circular, separate the absolute constants from the parameters that depend on $k$ or the current size band. The absolute constants are computed once. For a fixed height band and a current upper width endpoint $\alpha$, compute $P,\lambda_*,K^+$ without knowing $\sigma$. Only then compute $\sigma$. The latter becomes the next upper endpoint during the width-band iteration. Neither $U$ nor any decision about an item's orientation is needed during this iteration. When the principal bands are chosen, compute the sweep types and their bounds, then $T_*,F_*,U$ and the remaining parameters for orientation selection.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, x=1cm,y=1cm]
\tikzset{dep/.style={draw=ink,rounded corners=2pt,align=center,inner sep=5pt,fill=ink!4}, abs/.style={dep,fill=sea!9}}
\node[abs,text width=5.8cm] (abs) at (-3.35,0) {$c\ \longrightarrow\ B_{\rm v}\ \longrightarrow\ \eta\ \longrightarrow\ \xi$\\
$(B_{\rm v},\xi)\to C_1\to\theta$ (using $\eta$)\\
$(B_{\rm v},\theta)\to d_1$, then $C_2,\theta_0,d_2$};
\node[dep,text width=5.8cm] (grid) at (3.35,0) {$k\to a$; choose height band $[\tau,\delta)$\\
$a,\delta\to p,\Delta,J\to N,\alpha_0$\\
current $\alpha\to s,\upsilon,\chi,s'$};
\node[dep,text width=6.9cm] (width) at (0,-2.0) {$B_{\rm v},J,s',a\to P$\\
$(\theta_0,d_2,P)\to\lambda_*$\\
$(C_2,P,B_{\rm v},\lambda_*)\to K^+\to\sigma$};
\node[dep,text width=5.5cm] (types) at (3.4,-3.9) {Selected width band $[\sigma,\alpha)$\\
sweep scales, type bounds $D_w,D_f,G$};
\node[dep,text width=5.5cm] (cert) at (-3.4,-3.9) {$P,\lambda_*,K^+,J$ and absolute constants\\
$\longrightarrow T_*,F_*$};
\node[dep,text width=8cm] (U) at (0,-5.7) {$U$ from the preceding bounds, $N,J,s',a,\eta,B_{\rm v}$\\
$U\ \longrightarrow\ F,C_0,C_*,\kappa,\omega$};
\draw[->,thick,ink] (abs.south)--(width.north west);
\draw[->,thick,ink] (grid.south)--(width.north east);
\draw[->,thick,ink] (width.south)--(cert.north);
\draw[->,thick,ink] (width.south)--(types.north);
\draw[->,thick,ink] (cert.south)--(U.north west);
\draw[->,thick,ink] (types.south)--(U.north east);
\draw[->,dashed,sea] (width.east)--(6.7,-2.0)--(6.7,-.85)--(grid.south east);
\node[sea,font=\scriptsize,fill=white] at (5.5,-1.7) {next interval};
\end{tikzpicture}
\caption{Parameter dependencies in the second algorithm. The lower endpoint $\sigma$ of one width band becomes the upper endpoint of the next band; the dashed arrow represents this iteration, not a simultaneous definition. The orientation parameters are computed only after the bands have been chosen.}
\label{fig:fast-parameters}
\end{figure}

\begin{center}\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.25\linewidth}p{.37\linewidth}p{.30\linewidth}@{}}
\toprule
Parameters & What they control & Bound used later\\\midrule
$B_{\rm v},\eta,\xi$ & Critical line count, microscopic change, local shift loss & $4B_{\rm v}\xi=\eta/25$\\
$C_1,\theta,d_1$ & Regional unit count and width limit search & $C_1 A_D t_D\le4C_1\theta l_D$\\
$C_2,\theta_0,d_2$ & Global count and width limit search & $K\le K^+$, $100K\lambda<1/100$\\
$P,\lambda_*,K^+$ & Bounds before choosing $\sigma$ & $K^+=O(P)$\\
$T_*,F_*$ & Microscopic width and marked-lane certificate & $t_D\ge l_i/T_*$, lane width $\ge Q_i/F_*$\\
$U,F$ & Common polynomial bound and split labels & $F=U^4$\\
$C_0,C_*,\kappa,\omega$ & Group sizes, mixed supply, area of undecided labels & $C_0=U^{200}$, $C_*=U^{500}$, $\kappa=U^{-5}$, $\omega=U^{-1000}$\\
\bottomrule
\end{tabular}
\end{center}
The bounds in the table are proved in their defining sections and in the associated reconstruction lemmas. In particular only $P,\lambda_*,K^+$ among these input-dependent bounds are needed to determine $\sigma$. The absolute depths $d_1,d_2$ do not depend on $k$, the item dimensions or the choice of a width band.

\subsection{Which labels are branched on?}
Recognize labels with only one allowed orientation as known. For remaining labels of normalized area greater than $\omega$ enumerate the orientation. There are fewer than $1/\omega$ of these. In the remaining set every critical option has width at most $\omega/c$. If both options are critical, the identity in Section~\ref{r:trial} implies
\[
 c z\le w\le z,\qquad z\le\omega/c^2 .
\]
Group these latter labels by their pair of rounded heights in sorted order. Ties are broken by the original side order. There are at most $J^2$ groups. Enumerate the orientations of every group with fewer than $C_*$ members and call these labels known as well. A critical option rounded at the boundary $1/2$ stays low. A tall option remains strictly taller. All known critical labels now have prescribed dimensions. Throughout the second construction the term known refers to the labels identified in this paragraph; an orientation forced later by a large-group case is treated as a contribution of that group, not as a newly known individual label. This convention is needed when forming the global and regional lists of low items. For any label with known short orientation and area greater than $\omega$, also enumerate its treatment, including any permitted removal. This is feasible because at most $1/\omega$ labels have such area. Consequently every label whose short treatment can split has area at most $\omega$.

An undecided item with one critical and one short alternative is called mixed. Other undecided labels have either two short alternatives or two critical alternatives in large groups. The following rules are applied to the latter groups and to mixed items. Each reference solution determines one of the enumerated cases, as the proof describes.

\subsection{Mixed contributions}
For each critical rounded height in the mixed set, use either no critical contribution or require total mixed critical width at least $\kappa$ there. In the witness, if the reference contribution is less than $\kappa$, switch all these items to the short alternative and remove them to the reserves. The total area of switched labels is at most $J\kappa$ since each old height is at most one. A new width greater than $\alpha_0$ costs total height at most $J\kappa/\alpha_0\le a$ since $1/\alpha_0\le s$. The other alternatives cost at most $J\kappa\le r_0$ in area. Provide these two explicit removal budgets in the LP. Short options not so removed can still use their normal treatment.

\subsection{Groups with two critical options}
Use counts of labels in the reference, counting each of the two option indices separately even at equal rounded height. Enumerate the following cases. Fractions in the LP count toward these bounds with their weights.
\begin{enumerate}
\item If both counts are at least $C_0$, require these two lower bounds and allow both choices. Call both sides abundant.
\item Otherwise name the minority side of count less than $C_0$. The other side has count at least $C_*-C_0$. If the majority is low, assign every member to that low option. In the reference delete the minority items from their old positions and do not yet place the changed items. Include their new supply in the marked low total. The majority contribution is abundant.
\item If the majority is tall and the minority is low, keep both choices and impose the count bounds. The minority items are exceptional low items. They are left outside in the reference and in recovery, with no lane requirement. The majority side is abundant.
\item If the majority is tall and the minority is also tall, keep both choices and impose the count bounds. Call the minority a rare tall side. In addition guess, for each tall row box, the exact integer number of items from this side assigned there. Require equality in the LP. The majority is abundant. The guessed integers are at most $C_0$ and come from whole assignments in the reference.
\end{enumerate}
The assignment to a tall row box is by compatibility, so the last guess can be made after choosing row boxes. The tally for case 2 at a height with any changed supply is at most $J^2 C_0 z$ missing width against at least $(C_*-C_0)c z$ contributing width. The ratio is at most $\eta$. Thus this is exactly the missing contribution allowed in Section~\ref{r:exist}. We delete these labels, the mixed removals and exceptional items \emph{before} selecting windows. The previous sweep witness uses the surviving short choices. Its type order on all options can always be used.

\step{Small widths and guesses for the marked totals}
All unknown ordinary low options in use are microscopic. At a positive mixed height the total is at least $\kappa$ and each such width is at most $\omega/c$. At a height supplied by an ordinary side of a large group the total is at least $C_0cz$ and each such width is at most $z$. In each case the individual bound is at most $l_i/T_*$ and at most $\lambda_*$ by the definition of $U$. In fact $F$ times each of these bounds on an individual width is at most $\eta q_i$. If both sources are present use the larger of the two individual bounds. This verifies the microscopic change condition for at most $F$ split labels.

The guesses for $l_i$ and $z_i$ must not cost $L^{\poly(k)}$. A level with mixed supply uses the range $[\kappa,B_{\rm v}]$. Without mixed supply its width is the known contribution $q_i^0$ alone, or is between $q_i^0+cz$ and $q_i^0+nz$. The ratio of the endpoints in the latter case is at most $1+n/c$. These alternatives give only $O(1+\log(n+1)+\log U)$ powers per guess. For $Q_i$ use the same test with totals over the suffix, or use $\sum_{j\ge i}l_j\le Q_i<2\sum_{j\ge i}l_j$ for positive suffixes. The powers are generated from rational bit lengths. The elementary bound
\[
 (\log(n+1))^b\le (b+1)^b(n+1)
\]
for integer $b\ge1$ and natural logarithms follows by maximizing $x^b\exp(-x)$ on $x\ge0$. This absorbs the logarithmic factors into the allowable running time.

\section{Linear programming and rounding the item assignments}\label{r:search}
\subsection{Known tall lists}
List the first $U^{300}$ known tall items in nonincreasing width, or all if fewer. Break ties by label. Use the symbol $M_0$ for the largest width after this list, zero if none. From the remaining known tall items make a second list of the $U^{10}$ widest at each exact rounded height, again using all if fewer. Prescribe by enumeration a compatible row box for each listed item. Only these computed labels are prescribed. The first list supplies a possible donor and the second list provides substitutes for split assignments. Even when the first list is very large, fixing an item to one variable does not add a coupling equation.

\subsection{LP for a fixed discrete description}
Enumerate at most $K$ units and their at most $(J+1)K$ vertical boxes as in Section~\ref{r:vertical}, their roles, grid intervals and memberships in regions. Enumerate at most $sJ$ windows, each belonging to one coarse row. These bounds apply to a discrete description before solving an LP. Tall row boxes have height in $[m,1]$ and contain $m$ in the closed interval. Require disjoint tall projections. Windows have height $\Delta$ and width at least $\alpha$. Require disjoint interiors of the vertical boxes and the windows, including all pairs of boxes. Require each box to be inside $[0,1]\times[0,H]$. Guess the weak order of all horizontal endpoints and the fixed cuts. Equalities are explicit. In particular all lanes counted as having a common projection must have both endpoints in common. This determines all incidences and free row intervals. Include the signs needed for an accepting sweep. Strict inequalities can be checked by maximizing one positive common margin capped at one.

For each label $j$, let $\mathcal D_j$ consist of its allowed pairs $(o,b)$ of an orientation $o$ and a destination $b$. Here a destination may also be a reserve or a type. Use the equations
\[
 \sum_{(o,b)\in\mathcal D_j}x_{job}=1\quad(1\le j\le n),\qquad x_{job}\ge0 .
\]
An orientation prescribed by the branch excludes all other orientations from this set. An individual box has exactly its assigned width and rounded height. A nonindividual lane has a variable width and the specified rounded height. Only positive-width boxes need to be described. For a tall option use one variable per compatible row box, restricted to the specified row box on the two known lists. At each row box $b$ require the equality
\[
 \sum_{j,o} w_{jo}x_{job}=w_b
\]
where $w_b$ is the row box width and $w_{jo}$ the true width of option $o$ of label $j$. For other choices use their designated destination, including permitted removals. A known nonmicroscopic assignment to a region or individual box is fixed. Include the group tests, marked conditions and supply tests above. Each type total is the sum of the contributions multiplied by the corresponding variables. Whole wide multiplicities are the preselected integers. Formula~\eqref{r:area} uses the assigned fine supply. No window endpoint is multiplied by a variable height.

For clarity, the following lists all ways short items can be charged. Membership in either light size band on the last row of the table or in the sweep band is tested on the option. The two global prefix budgets are separate, and removal at those budgets is an alternative to the normal type contribution. A mixed removal has its own two budgets and creates no other demand. The larger wide prefix uses rounded height, which bounds true height. The scalar bounds for all option bands follow already from the input sums. No removal can be counted as a supplied object.

For example, write $\mathcal D(t)$ for the triples $(j,o,b)$ assigned to the usual smaller wide type $t$, and $\mathcal D_{\rm rem}$ for the triples using its prefix removal or that of any other smaller wide type. Let $s_t$ be the swept stack height of type $t$. Introduce nonnegative shortage variables $d'_t$ and impose
\[
 \sum_{(j,o,b)\in\mathcal D(t)} h_{jo}x_{job}=s_t+d'_t,\qquad
 \sum_t d'_t\le M_s\gamma_1,\qquad
 \sum_{(j,o,b)\in\mathcal D_{\rm rem}}h_{jo}x_{job}\le3a .
\]
The usual larger wide type instead has coefficient one on each triple, a guessed integer on the right, and no shortage. A removal from a grouped larger class uses coefficient $g_i$ in its own budget of $a$. The term prefix describes how to construct one witness. The LP need not enforce the order of the removed labels, since the budgets and the actual rounded types alone suffice for recovery.

A reference packing produces a branch by the constructions above, with integral orientation and tall assignments. The vertical and window operations occur in disjoint reservations. Every strict comparison of that finite description has a common positive margin. Thus a feasible trial is accepted. We next prove that recovery works for every accepted description.

\step{Complete LP specification for a fixed discrete branch}
For compactness, define $S_{\mathcal C}(v)=\sum_{(j,o,b)\in\mathcal C}v_{jo}x_{job}$ for any fixed set $\mathcal C$ of allowed triples and coefficients $v_{jo}$. Use $v=1,w,h,wh$ for counts, width, height, and true area, respectively. All such expressions are linear. For larger fine types use their rounded height $g_t$ in the area coefficient. Let $\mathcal W_t^{\rm L},\mathcal W_t^{\rm S},\mathcal F_t^{\rm L},\mathcal F^{\rm S}$ be the sets of usual treatments of larger wide, smaller wide, larger fine, and smaller fine options, excluding removals. Let $H_i^{\rm int}$ be the total width supplied at intermediate height $i$ and $C_i^{\rm int}$ the corresponding lane width. Write $a_t^{\rm slot}$ for the guessed larger fine slot count times $\chi$ and $a^{\rm slot}_{\rm S}$ for the smaller fine slot area. The following constraints, together with the previously prescribed cases, specify the LP. Auxiliary variables for the certificate intersections may be used, as described in Section~\ref{r:vertical}.

\begin{align*}
 \text{maximize}\quad &\mu_{\rm sep}\\
 \text{subject to}\quad
 &0\le\mu_{\rm sep}\le1,\quad x_{job}\ge0,\\
 &\sum_{(o,b)\in\mathcal D_j}x_{job}=1 &&(1\le j\le n),\\
 &0\le L_b<R_b\le1 &&(\text{all boxes and windows}),\\
 &\sum_{j,o:(j,o,b)\text{ allowed}}w_{jo}x_{job}=R_b-L_b
       &&(\text{tall row box }b),\\
 &S_{\mathcal W_t^{\rm L}}(1)=m_t &&(\text{larger wide }t),\\
 &S_{\mathcal W_t^{\rm S}}(h)=s_t+d'_t,\quad d'_t\ge0
       &&(\text{smaller wide }t),\\
 &\sum_t d'_t\le M_s\gamma_1,\\
 &S_{\mathcal F_t^{\rm L}}(w)\ge a_t^{\rm slot} &&(\text{larger fine }t),\\
 &S_{\mathcal F^{\rm S}}(wh)\ge a^{\rm slot}_{\rm S},\\
 &A_{\rm in}+A_{\rm out}\ge A_f-10r_0,\\
 &C_i^{\rm int}\le H_i^{\rm int} &&(\text{intermediate height }i),\\
 &\sum_i i(H_i^{\rm int}-C_i^{\rm int})\le4H\xi .
\end{align*}
Here $L_b,R_b$ are the endpoints of box $b$. Each strict sign (including $L_b<R_b$) means a separation by at least $\mu_{\rm sep}$. For a tied sign impose equality. Impose also the following finite families, all indexed by the fixed branch.
\begin{itemize}
\item The weak endpoint order, including fixed cuts; all heights, containment and box intersections specified at the beginning of this subsection. In each coarse row, the order determines which open elementary horizontal intervals are free. Their widths times $\Delta$ sum to $A_{\rm out}$. Every individual box has the prescribed width and height; every window has width at least $\alpha$. Impose the equalities and signed separations of the accepting sweep.
\item The ordinary marked width sums $q_i,Q_i$, their dyadic bounds, the regional and microscopic inequalities, the selected branch of every minimum in $Z_i$, the bound on $Z'_i$ and the named lane certificate of Section~\ref{r:vertical}. For a claimed intersection with $[r,1-r]$, introduce $v$ with $v\ge L_b$, $v\ge r$, $v+Q_i/F_*\le R_b$ and $v+Q_i/F_*\le1-r$. This is precisely the required intersection constraint.
\item The group count inequalities (including rare-side per-box counts), the mixed-width inequalities or zero equalities and the fixed orientation/treatment choices from Section~\ref{r:orient}. Known nonmicroscopic items use their prescribed individual, regional or omitted destination. In a rare tall side the sum of fractions assigned to each box equals the guessed integer.
\item The two prefix-removal budgets ($a$ in rounded larger wide height and $3a$ in smaller wide height); the two mixed-removal budgets ($a$ in height and $r_0$ in area), and the band budgets of Sections~\ref{r:trial} and~\ref{r:sweep}. The latter are implied by input option sums, but may be included explicitly. In the height versus area budgets the width comparison with $\alpha_0$ determines the appropriate charge. No column pays for a removal while supplying a usual object.
\end{itemize}
The coefficients $s_t,a_t^{\rm slot},a^{\rm slot}_{\rm S},A_{\rm in}$ are fixed by guesses from the sweep. The ordinate of each vertical edge is fixed; hence $A_{\rm out}$ is affine in horizontal endpoints. This explains why all the tests constitute a rational LP, not a nonlinear program. Accept if its maximum $\mu_{\rm sep}$ is positive.

\step{Which widths enter the assignment rows}
Use a separate column for each permissible treatment of a short option. A column for a removal contributes to its stated budget and to no slot demand. For an ordinary marked low choice of rounded height $i$, add its true width to $q_i$ even if its placement is omitted. Add the same width to the microscopic supply only for microscopic labels. For a regional assignment count the width in $V_{iD}$, and for an individual marked item fix its box and count its width in $C_i$. An omitted item contributes to neither $V_{iD}$ nor $C_i$ and joins the leftovers. An exceptional low item is excluded from all these ordinary quantities. In each case a contribution in a variable column is multiplied by its assignment fraction. The known choices can be written as constant terms.

For each intermediate height use a separate width sum, even if a different class has the same rounded height. At a larger fine type $t$ one width sum determines both width and area, since all its heights are $g_t$. At the smaller fine type use true areas. Smaller wide types instead use true heights, and whole larger wide types use counts. In particular these rows do not prescribe any assignment of a microscopic item to an individual lane or of a fine item to the inside or outside of the windows.

For example, suppose an ordinary height has individual width $2$, regional list width $5$, omitted width $1$ and microscopic width $3$, all in small common units. Then $q_i=11$. If its regional lanes have capacity $7$, we use $C_i=9$ and may certify the region with $f_{iD}=2$. The term $q_i-C_i=2$ already covers the omission and one more unit of supply before refusals. Dropping the omitted item from $q_i$ would understate the actual leftovers.

\subsection{How many labels split?}
\begin{lemma}[Number of split labels]\label{r:splitlabels}
For any feasible discrete description, an assignment satisfying the same aggregate totals can be computed in which at most $F$ item labels have two or more positive orientation--destination variables. The coordinates and every constraint of the description remain feasible.
\end{lemma}
\begin{proof}
Fix the geometry and all aggregate option totals at a feasible solution. Replace just the assignment by a vertex of the system of item equations with these totals. To make this restriction precise, write $x^*$ for the assignment found by the LP and $A$ for the matrix of aggregate rows listed below. Keep all auxiliary variables and coordinates at their old values. Let $E$ have one row per item, with a one in each column of that item and zeros elsewhere. We now use
\[
 {\cal Q}=\{x\ge0:Ex=\mathbf1,\ Ax=Ax^*\}.
\]
Only allowed columns are present. The set contains $x^*$ and is bounded since every entry is at most one. Repeated occurrences of the same sum in different constraints use only one row of $A$. Here are explicit bounds on the number of aggregate rows required.
\begin{itemize}
\item At most $K^+$ tall row box widths, $J^2 K^+$ rare counts and $4J^2+2J$ group and mixed totals.
\item At most $4J+2$ marked and intermediate supply totals. Microscopic regional contributions $f_{iD}$ are constants now. No equation per microscopic label is needed beyond its item equality.
\item At most $D_w+G+D_f+20$ wide and fine counts, widths, areas, heights and separate reserve budgets. For the larger fine types area is determined by width and the type height.
\end{itemize}
In these counts, fix the actual left hand side of every aggregate inequality, even if the inequality has slack. Consequently a replacement assignment cannot invalidate an inequality, including a strict one. Rows that refer only to coordinates, comparisons, or fixed labels are already constant. These bounds are below $F$ in sum. Geometry comparisons and sweep expressions do not add assignment rows. Apply Lemma~\ref{vertex:common} with the aggregate matrix $A$, which has at most $F$ rows. It computes a vertex with at most $n+F$ positive variables and at most $F$ split labels.

\step{What the vertex does and does not decide}
The vertex fixes aggregate supplies, not the individual fractions. All signs comparing coordinates remain fixed. A strict comparison involving supply also remains fixed because the supply itself is fixed. For example, the many comparisons involving $Q_i$ use only the rows for the individual $q_j$. Microscopic totals need no regional assignment variables per item, since the nonmicroscopic labels are fixed. Fixing every individual fractional value would destroy the rank argument. Conversely, fixing only the geometry would allow the orientation budgets to change.

\end{proof}

A vertex need not be integral. One tall item of width $1/2$ and two otherwise empty compatible row boxes of width $1/4$ give $x_1+x_2=1$ and $x_1/2=x_2/2=1/4$ after freezing the two box widths. The unique solution, $x_1=x_2=1/2$, is a vertex. Neither unchanged row box takes the whole item. This illustrates the assignment constraints alone. The following steps choose whole orientations and resolve the remaining capacity conflicts.

\subsection{Choosing whole labels}\label{r:round}
Keep every unsplit decision. For a split with an available short orientation, use one such orientation and send the item to the height reserve if its width exceeds $\alpha_0$, and otherwise to the area reserve. Such a split costs at most $F\omega/\alpha_0$ in height and $F\omega$ in area over all these labels. Here and below a known orientation is never reopened. A known short treatment can split only for an item of area at most $\omega$, by the enumeration in Section~\ref{r:orient}. An assigned known tall item can still split across row boxes, with no alternative short orientation.

For any other split with positive low weight select such a low option. A split assigned only to tall row boxes must go to a compatible row box in the next procedure. If both positive options are tall, select the narrower of the positive options, except in a group with a rare tall side. For such a group the number of rare assignments still required among the split members is an integer, by subtracting the unsplit counts from the prescribed total. Keep the forced positive-only choices and among split members with both options possible take that many further rare choices in increasing order of the width difference
\[
 \text{rare width}-\text{majority width}.
\]
Use the majority on the others. The sum of widths is at most the fractional sum. To see it, after subtracting the majority width as a constant for each flexible label the problem is to assign numbers in $[0,1]$ of prescribed integer sum at minimum weighted cost. Transferring weight from a larger difference to a smaller one never increases cost and terminates with the stated choice. Each selected tall height has a compatible row box because its option had positive weight. We preserve only the group total when choosing the labels. Per-row box counts from the LP are targets for the subsequent covering argument, not claims about the new locations of these labels.

\step{Why round a rare count exactly?}
Suppose two split labels can each use either tall orientation and together contribute one unit to a rare count. Suppose their rare fractions are $1/4$ and $3/4$, and using the rare choice instead of the majority costs $2$ and $5$ in small units of width. Their fractional extra cost is $17/4$. Choosing the first rare and the second ordinary costs $2$ and keeps the count one. Choosing both ordinary would save more width but provide no rare item. In Section~\ref{r:relay} the count will guarantee the supply of items of a compatible height. This example illustrates the arithmetic of the rounding rule.

\step{Tall capacity after switches}
Shrink row boxes at their right ends by the fractional tall widths of split items sent to low or short alternatives. Delete row boxes of zero width. The integral assignments there are untouched. A row box recording any positive fraction of an item still required as tall retains at least that fraction's width, so it survives. The only other changes are the choices between two positive tall options, which in total do not increase width. Consequently remaining tall capacity is at least the total required. An earlier count of outside free space remains a valid lower bound. Keep any already reserved outside boxes within their old boundaries.

For a row box $b$ write $d_b$ for the sum of its fractional widths belonging to split labels now sent to a non-tall choice. With $w'_b=w_b-d_b$, every remaining positive tall entry $x_{job}$ has $w'_b\ge w_{jo}x_{job}>0$. This proves that a row box needed as evidence of compatibility survives. In a group with two tall options every positive choice is tall, so none of its fractions are subtracted. The entire old rare count of a deleted row box was therefore zero. These observations imply
\[
 \sum_b w'_b
 =\sum_{j\text{ kept tall}}\ \sum_{o,b} w_{jo} x_{job}
 \ \ge\ \sum_{j\text{ kept tall}} w_{j,o(j)} .
\]
The inner sum ranges over tall entries of the indicated label, and $o(j)$ is the new choice. Equality before rounding is at the level of fractions. The last inequality uses the minimum-cost rare selection group by group and the narrower choice on the other flexible pairs. It gives no individual row box guarantee. This is why the block construction remains necessary.

\step{Ordinary and exceptional low items}
The change in microscopic supply satisfies Section~\ref{r:filllow}. Thus ordinary leftovers of total width at most $10^{-6}$ have the given certificates. The exceptional low items from groups with a tall majority have total width at most $(J^2 C_0+F)z$, by their LP bounds and the split count. This is less than $10^{-6}$ by $z\le\omega/c^2$ when any such group exists. All individual leftover widths are at most $\lambda$. Write $E$ for the combined width, so $E<2\cdot10^{-6}$.

\subsection{Recovering all short objects}
Intermediate labels can only lose assigned supply on rounding, since any split with an available short choice goes to a reserve. Pack one height at a time by filling successive lanes and retrying an item after refusal. When some items remain, each lost suffix is narrower than $\sigma$. Thus the remaining area is bounded by $4H\xi+JK\sigma$. By the definition of $\sigma$ and $K\le K^+$,
\[
 JK\sigma=\frac{JK r_0 a\chi}{10^5(J+1)(K^++1)}
 \le \frac{r_0 a\chi}{10^5}<r_0/2.
\]
Together with $4H\xi<r_0/2$ this gives a total strictly below $r_0$. Here and in the area reserve we may use the true dimensions.

Put unsplit whole wide items in their objects. There are enough slots because only supply was removed. Use the same sequential rule vertically for each smaller wide type. If any items remain, unused stack height is below $\zeta$ per stack. The original shortage bound still applies as an upper bound on demand minus capacity. Send the remaining items of total height at most $M_s(\gamma_1+\zeta)\le a$ to the height reserve.

\step{The shelf estimate used below}
Sort by nonincreasing height, fill a shelf from left to right and begin the next above it at the first horizontal refusal. If it cannot start, try the same item in the next box. For a box of width $u$ and height $v$, with maximum item width $w$ and height $h$, the area unused if an item remains is at most
\[
 wv+hu .
\]
This covers the whole box if $u\le w$ or $v\le h$. Otherwise each closed shelf used width greater than $u-w$ in items at least as high as the first item of the following shelf. The sum of shelf heights including the refused shelf exceeds $v$. Subtracting the first height leaves more than $v-h$. Thus area at least $(u-w)(v-h)$ has been packed.

\step{Fine items}
Fill larger fine slots by type from the left and smaller fine slots by shelves. Width loss from refusals of larger items costs at most $H\sigma/\chi$ in area since slot width is $\chi$. The smaller slots similarly lose at most $H\sigma/\chi+M_s\zeta$. A type whose supply runs out can leave additional unused space. In total this extra loss is at most $(1+a)F\omega$, because each type had enough assigned supply before rounding and the removed items have area at most $\omega$ each. This calculation charges larger items at their type height.

Fill the outside row boxes by shelves with all remaining fine items, using true sizes. There are at most $K+s+1$ free intervals per row. Indeed at most one lane of a given intermediate projection is active there. The sum of the widths of the outside boxes is at most $J$, and the sum of their heights at most $H(K+s+1)$. Their waste if items remain is at most
\[
 \sigma H(K+s+1)+\tau J .
\]
By~\eqref{r:area}, the remaining true area is therefore at most
\[
 10r_0+2H\sigma/\chi+M_s\zeta+(1+a)F\omega+
 \sigma H(K+s+1)+\tau J\le 12r_0 .
\]
For the last inequality, $M_s\zeta\le a$ and $J\tau\le aH/4$. Also $\sigma/\chi=r_0a/(10^5(J+1)(K^++1))$ by construction, so the first refusal term is less than $r_0 a$. Since $K\le K^+$ and $s\le K^+$, the outside width-refusal term is less than $r_0a$ as well. Finally $F\omega=U^{-996}\le a$ since $U\ge1/a$. Combining these estimates and $H<2$, $a\le10^{-15}$ proves the stated bound with room to spare. The charge for each larger item already packed inside a slot is its type area, while any remaining true area is no larger than the corresponding type area.

Keep each sweep object and each outside box intact with all contents. They may be empty. All their original dimensions are retained. The boxes on which the following repairs operate consist of these objects, the vertical boxes and the tall row boxes. Remove the abstract windows. At any horizontal level there are at most $K+s'+K+s+1\le 5K$ boxes with a strict crossing or an individually counted stationary tall row box. At grid boundaries only strict crossings of non-tall boxes matter.

\step{An explicit check on fine supply after rounding}
Let $D_t$ be the pre-rounding fine demand of type $t$ in area units, $C_t$ its slot area and $r_t$ the demand removed on rounding. For the smaller fine slots use one common type. The LP requires $C_t\le D_t$. Every removed contribution uses its old fractional coefficient, hence $\sum_t r_t\le(1+a)F\omega$. If a type runs out, the unused area is $C_t-(D_t-r_t)\le r_t$. Otherwise it is bounded by the refusal estimate for that type. In particular we need neither a lower bound on each individual fractional choice nor a correspondence between a slot and its original label.

Write $P_{\rm in}$ for the area charged to items actually inserted, using the type heights. If an item remains after the outside packing, the true area packed there is at least $A_{\rm out}-\sigma H(K+s+1)-\tau J$. At the start of that packing the true area still to place was at most $A_f-P_{\rm in}$, because each remaining larger item is no higher than its charged height. Thus the final true area remaining is at most
\[
 (A_f-A_{\rm in}-A_{\rm out})+(A_{\rm in}-P_{\rm in})
       +\sigma H(K+s+1)+\tau J .
\]
The two parentheses are exactly the LP deficit and the unused slot charge estimated above. This also covers a type whose entire fractional supply disappeared. The free row boxes used here may be fixed before shrinking the tall row boxes, so the subsequent deletion of an empty row box creates no additional packing obligation.

\section{Finding a movable block}\label{r:donor}
A run is a consecutive row of whole items without gaps. Its two exterior endpoints may be shared with other boxes. Its interior must avoid horizontal endpoints of other boxes in order to change widths safely. We prepare more than one candidate. We also set aside some integral tall items which can replace fractional width elsewhere at exactly their own rounded height. We call such items substitutes. They stay in their row boxes until a transfer is actually chosen.

\subsection{Initial tall placement and bounds}
Place the integral tall decisions at the vertex, subject to one exception. In a group with a rare tall side leave \emph{all} items selected for that side outside for now, including integral ones. Also leave all still tall split items outside. Let $g_j$ be the remaining capacity of row box $j$, let $S=\sum_jg_j$ and let $U_0$ be the width of the items outside. We know $U_0\le S$. For the accounting keep the decomposition of each $g_j$ into positive tall fractions and omitted integral rare contributions. All fractions sent to short or low have already been subtracted. Only the live tall row boxes are used.

If $U_0=0$ we need no donor and use the direct case in Section~\ref{r:finish}. Otherwise set $M$ equal to the maximum of $M_0$ and $z$ if there is any large two-critical group with an abundant tall side, or just $M_0$ if there is none. Mixed labels left tall cannot split because the split rule would send them to a short option. A known split is on neither list. Every other still tall split has an abundant tall side in its group. Thus $M>0$ and every contributing width in the preceding accounting is at most $M$. Define
\[
 G_0=\begin{cases}
 U^{215}&\text{if a group has a rare tall side or an exceptional low side},\\
 U^{12}&\text{otherwise}.
 \end{cases}
\]
There are at most $F$ split labels and at most $J^2 C_0$ rare integral items, the latter only in the first case. Therefore
\[
 U_0\le S\le G_0 M/100,\qquad
 E_{\rm exc}\le G_0 M/100,
\]
where $E_{\rm exc}$ is the exceptional low width. If only one row box remains, every still tall item is compatible with it, so put them all in that row box and use the direct case.

\step{Why the amount outside and the spare width are different}
For each live row box subtract the widths of its already placed integral labels from its resized capacity. In the fractional equality all subtracted entries occur with coefficient one. Entries removed in the shrinking step are already absent. Thus $g_j$ is exactly the sum of the remaining positive tall fractions of split labels and the omitted integral rare widths there. The former sum over all row boxes to at most $FM$, since each label has unit mass and every such width is at most $M$. The latter sum to at most $J^2 C_0M$ if rare sides occur and to zero otherwise. The selected integral widths outside can be smaller than this sum. The inequality $U_0\le S$ follows by subtracting the same total placed width from both sides of the global capacity inequality in Section~\ref{r:round}. We carry that possible slack through the transfer.

\step{Substitutes}
For each known rounded height with a remaining split, its entire second list of $U^{10}$ items exists and each width is at least the largest split width at that height. These items have prescribed destinations. Set aside $4F$ from a single row box containing that many, possible by $K\le U$. They have width at most $M_0$. For every abundant tall side of every large group, at least $C_0-F$ items of that side are integral and placed. Pick $\lceil 4F/c\rceil$ in one row box, possible by the same averaging argument. Their widths lie in $[cz,z]$. These choices are disjoint, and the total number set aside is at most $U^8$. Thus all substitutes together have width at most $U^8 M$. At most $J+2J^2$ row boxes have been used as sources. No substitute belongs to the first known list. Note the order of the decisions. First we fill the row boxes with all the integral items except the rare items, without fixing their order inside each row box. Then we choose substitutes. Finally we order the remaining supply of a candidate row box before its substitutes. Nothing needs to be removed from a prescribed position within a row.

\subsection{A donor with a large ratio of widths}
We use $N$ from Section~\ref{r:trial}, $F_*$ from Section~\ref{r:vertical}, and put $P_0=U^5$. The donor will have a run consisting of a first part, a middle part and a final block $\bb$, of widths $R,b_2,b$ respectively. We require
\[
 \begin{split}
 b_2&\ge b\ge 4G_0M,\qquad R>10F_* b,\\
 R+b_2+b&\le 1/(10^5N).
 \end{split}                                                    \tag{3}\label{r:ratio}
\]
No substitute is used in the run or before it. The block must also cover at most $K$ positive width requests totalling at most $G_0M$. Covering means assigning disjoint subsets with sum at least each target. Overshoot is allowed.

\begin{lemma}\label{r:run}
Such a run exists, with no endpoint of any other box in its open interior, after sending objects of total height at most $a$ to the height reserve.
\end{lemma}
\begin{proof}
\step{A known maximum}
If $M=M_0>0$, there are $U^{300}$ first-list items. Some row box holds at least $U^{300}/K$. Put them first. Take $P_0$ consecutive disjoint runs, each of
\[
 p_0=\ce{10^4(F_*+1)G_0}
\]
items. The supply suffices since $P_0p_0\le U^{230}$. Within a chosen run use the $4G_0$ narrowest for the final block, the next $4G_0$ narrowest for the middle and all remaining items first. Every width is at least $M$. The middle is at least as wide as the final block, and
\[
 R\ge (p_0-8G_0)b_2/(4G_0)>10F_* b .
\]
For a target $x$ take block items up to the first sum at least $x$. At most $\lceil x/M\rceil$ are needed. Summing uses at most $G_0+K\le2G_0$ items.

\step{A maximum supplied by undecided labels}
Otherwise $M=z$ and some abundant tall side exists. In the first case of $G_0$ choose a majority tall side of count at least $C_*-C_0$. In the second case use any abundant tall side. After excluding split labels and substitutes, at least $C_*/2$ or respectively $C_0/2$ labels of that side remain placed, since only $F+U^8$ further losses are possible. Each width is between $cM$ and $M$. In a row box with at least the average number, put these labels first. Take $P_0$ disjoint runs ending each as soon as its width reaches
\[
 10^4(F_*+1)G_0 M .
\]
Every run uses at most $(10^4(F_*+1)G_0+1)M$ width. In the two cases the available widths are at least $cMC_*/(2K)$ and $cMC_0/(2K)$, respectively, more than the required totals by substitution. Within a selected run take items up to width $4G_0M$ for the final block and then up to $b$ for the middle. These widths are at most $(4G_0+1)M$ and $(4G_0+2)M$. The remainder gives the required first part. In covering requests the overshoot per request is at most $M$. Total consumption is at most $(G_0+K)M$, proving that the block cannot run out.

\step{Selecting the run in either case}
The vertical and outside boxes have at most $2((J+1)K+J(K+s+1))$ horizontal endpoints. Exclude every run with one of these strictly inside. Exclude also runs wider than $1/(10^5N)$, of which there are at most $10^5N$. More than $P_0/2$ candidates remain. Charge the height of a sweep object to each remaining run containing one of its endpoints strictly inside. It is charged at most twice. The sum of all sweep heights is at most $H/\chi$ by area. Some remaining run thus has charge at most $4H/(\chi P_0)\le a$. Remove those objects with their contents. The rearrangement inside the selected run preserves its endpoints. This proves~\eqref{r:ratio} and the endpoint property.
\end{proof}

\section{Transferring width while preserving gaps}\label{r:relay}
In this section we prepare a possible transfer. A later test may choose an exchange instead, using the original partial assignment. The question here is where a block item may have to extend \emph{above} a receiving row box. Many tiny extensions scattered through the strip could prevent us from reserving area. We restrict their locations before moving any boxes.

\subsection{Protecting horizontal intervals}
Partition $[1/8,3/8]$ into $N$ equal intervals. Use a fixed half-open convention for endpoints, including the last right endpoint. A row box is called protected if its old right endpoint belongs to a selected interval. We choose at least $N/10$ intervals with two properties.
\begin{enumerate}
\item No source row box of the substitutes is protected.
\item In every group with a rare tall side of count $q$, the total prescribed rare count in protected row boxes is at most $q/2$.
\end{enumerate}
The count $q$ is kept exactly on rounding. Here and below a source is a row box holding the designated substitute set, even if its members will not all move.

\begin{lemma}\label{r:protect}
The selection exists. A linear program with at most $N$ variables and $J^2$ constraints in addition to the variable bounds finds it in polynomial time in $k$ and $L$.
\end{lemma}
\begin{proof}
Remove the intervals containing the right endpoints of source row boxes. This excludes at most $J+2J^2$ intervals. Denote the remaining family by $\mathcal I$. For a group $g$ with a rare tall side let $q_g$ be its total rare count and $a_{gI}$ the sum of its prescribed rare counts in row boxes with right endpoint in $I$. Each row box contributes at most once, so $\sum_{I\in\mathcal I}a_{gI}\le q_g$. All coefficients are nonnegative.

Give each remaining interval a variable $x_I$. Solve
\[
 \max \sum_{I\in\mathcal I} x_I
 \quad\text{subject to}\quad
 \sum_{I\in\mathcal I} a_{gI} x_I\le q_g/2\quad\text{for every such }g,
 \qquad 0\le x_I\le1 .
\]
The constant vector with entries $1/2$ is feasible. Hence an optimal vertex has value at least $|\mathcal I|/2$. Suppose more than $J^2$ entries lie strictly between zero and one. Their columns in the matrix of group constraints are linearly dependent, since there are at most $J^2$ groups. Extend a nonzero dependence by zero on the other entries. Adding and subtracting a sufficiently small multiple keeps all group sums unchanged and stays inside the bounds. This contradicts the vertex property.

Keep only intervals with $x_I=1$. Rounding down the fractional entries cannot increase any group sum. We keep at least
\[
 \frac{|\mathcal I|}{2}-J^2
 \ge \frac{N-J-2J^2}{2}-J^2\ge N/10
\]
intervals, using $N=10^9(J+1)^4$. Multiplication by two gives integer coefficients of magnitude at most $2n$. The vertex can be found as in Section~\ref{r:search}. With prescribed orientations there are no rare groups and we simply keep all intervals outside the source set.
\end{proof}

\subsection{Covering the protected capacities}
We leave the donor $D$ out of these requirements even if its endpoint is selected. Consider each protected row box other than $D$. Its spare width $g_j$ is the sum of the contributions recorded earlier.
\begin{itemize}
\item For known split contributions of one rounded height use the second-list substitutes of that height. A row box with a positive contribution accepts this height. The total width of contributions at that height is at most $F$ times its largest split width. Each substitute is at least that wide, so greedy covering uses at most $F+K\le2F$ substitutes.
\item For split contributions of an abundant tall side use that side's substitutes. Total targets are at most $Fz$, and each substitute has width at least $cz$. At most $F/c+K$ suffice. This includes abundant sides in groups whose other side is rare.
\item For a rare tall side its contribution in a row box of prescribed count $q_j$ is at most $q_j z$. Each actual rare label has width $w=zy' > z/2$ because the height $y'$ of its other orientation is greater than $1/2$ (see the normalization identity in Section~\ref{r:trial}). The row box accepts the common rounded height if $q_j>0$. Use at most $2q_j$ actual labels to cover this contribution. By Lemma~\ref{r:protect}, enough labels are available in total. Previously we left all these labels outside.
\end{itemize}
Substitutes come from unprotected row boxes. Moving them does not create new protected deficits. Disjoint sets were reserved for all groups. Append every still unassigned item to any compatible row box. These are lists of items at this point. Their proposed widths may exceed the original row box widths until the horizontal coordinates are changed. Every protected row box other than the donor now has load at least its original capacity. Its contents consist entirely of compatible items.

Write $w_j$ for original capacity and $w_j+u_j$ for load at this stage, before removing the block. The equality
\[
 \sum_j u_j=U_0-S=-S_0,\qquad S_0=S-U_0\ge0
\]
holds since substitutes have only moved. The sum of positive deficits is at most $S+U^8 M\le G_0M$. Use the block to cover all deficits $(-u_j)_+$ outside $D$. Send unused block members to one other row box, called the extra row box. It is allowed to be protected. Only this one protected row box can receive any block members. All other protected row boxes already have nonnegative excess, so none of them has a positive request. If $\beta_j$ denotes the width sent to row box $j\ne D$, then
\[
 v_j=u_j+\beta_j\ge0,\quad\sum_{j\ne D}\beta_j=b,\quad
 t=\sum_{j\ne D}v_j=b-u_D-S_0 .
\]
Indeed summing $v_j$ outside $D$ gives $\sum_{j\ne D}u_j+\sum_{j\ne D}\beta_j=(-S_0-u_D)+b$. In particular $0\le t\le b+G_0M\le b+b_2$ and $t\le 2b$. The donor load after removing the block is $w_D+u_D-b=w_D-t-S_0$. Thus the entire unused width $S_0$ can stay at the right of that row box. The first part of the run and everything preceding it stay in order. All removed substitutes in $D$ were after the run. To check explicitly that the remaining middle part fits, let $p_D^*$ and $s_D^*$ be the widths preceding and following the original run in the final list, putting additions at the end. Then
\[
 p_D^*+R+b_2+s_D^*=w_D-t-S_0.
\]
The available donor width after the map is $w_D-t$. It exceeds the total on the left by exactly $S_0$. This is a new placement of the middle part and suffix by cumulative widths. Individual items are never compressed by the map, even if $t>b$ and the collapsed interval enters the old middle part.

\step{An example of the arithmetic}
Suppose capacities are $.40,.30,.30$ and loads before sending the block are $.39,.28,.33$. Sending $.04$ from the first to the second gives loads $.35,.32,.33$. The second row box grows by $.02$ and the third by $.03$. Thus $.05$ is collapsed, although the block measures $.04$. This illustrates why we require a middle part in addition to the block.

\subsection{Horizontal coordinates}
Set aside all other boxes meeting the open run in positive width. Denote this family by $\A$. By the endpoint property they span the whole run. Their vertical interiors are pairwise disjoint and avoid the donor. Let $I$ be the final interval of length $t$ in the run. For each positive growth choose a point $x_j$ in the interior of row box $j$ away from every box endpoint. Replace old endpoints $x$ by
\[
 \phi(x)=x-|I\cap[0,x]|+\sum_{j\ne D:\ v_j>0,\ x_j<x}v_j .
\]
The map fixes zero and one since lengths removed and inserted agree. For $x<y$ the difference is $y-x$ minus at most $y-x$, plus nonnegative insertions. Thus $\phi$ is nondecreasing. Each endpoint moves by at most $t$. Tall projections are disjoint, so the donor loses exactly $t$ and each receiver gains its own $v_j$. A remaining non-row box has no positive intersection with $I$. Keep its old width starting at its mapped left endpoint. It fits within the mapped endpoints, preserving all old horizontal separations. The same remains true if we set aside further boxes before using the map.

Place compatible items first in each receiving row box at its bottom and then the block items, flush right. The following placement instructions describe the finished row boxes. Until the lift is complete use the resized row boxes as solid placeholders of their old heights. In particular do not insert an overhanging block item into an occupied region before making the gap. The first part of the donor run still has width $R$ at its mapped position, since no insertion or collapse occurs before its end within $D$. No other remaining box meets that part horizontally. Lower those items to the floor. If $h$ is the donor row box height, put
\[
 d=h-1/2,\qquad C=H-h .
\]
After a lift of height $d$ at $m$, each receiver has height at least $m+d\ge h$ above its bottom, using the gap immediately above its block portion. Above the first part the height between $h$ and $H+d$ is $H-1/2\ge1/2$. These are the only portions of the lift that we need to preserve for this stage. We prove next how to keep additional useful space.

\subsection{A packing before and after transfer}
Here we illustrate the geometry at a readable scale, omitting grid slack and setting $H=1$. We prescribe the orientations. This is an example of the repair given its lists. The large counting thresholds used to guarantee such lists on arbitrary instances are unnecessary for this example.

The three blue items have widths $0.20,0.15,0.04$ and height $0.80$. Two green items have widths $0.28,0.30$ and height $0.60$. A dark item $X$ has width $0.03$ and height $0.56$. Add a low item $L$ of dimensions $0.18$ by $0.20$ and a full-width item $A$ of height $0.20$. The left diagram of Figure~\ref{fig:fast-transfer} is optimal. Indeed $A$ cannot overlap any blue item in height, so height at least one is necessary. For the upper bound put the six tall items in the stated order at the floor. Their widths sum to one. Put $L$ at $(0.39,0.60)$ and $A$ at $(0,0.80)$.

\begin{center}
\begin{tikzpicture}[x=5.5cm,y=3.45cm,font=\small]
\foreach \x in {0,1.34}{
 \draw[ink,thick] (\x,1.52)--(\x,0)--++(1,0)--++(0,1.52);
 \draw[fill=ink!22] (\x,0) rectangle ++(.20,.80);
 \draw[fill=ink!22] (\x+.2,0) rectangle ++(.15,.80);
 \draw[ink,dashed] (\x,1)--++(1,0);}
\draw[fill=ink!53] (.35,0) rectangle ++(.04,.8);
\draw[fill=sea!28] (.39,0) rectangle ++(.28,.6);
\draw[fill=sea!28] (.67,0) rectangle ++(.30,.6);
\draw[fill=ink!90] (.97,0) rectangle ++(.03,.56);
\draw[fill=gold!47] (.39,.60) rectangle ++(.18,.20) node[midway]{$L$};
\draw[fill=gold!18] (0,.8) rectangle ++(1,.20) node[midway]{$A$};
\draw[fill=sea!28] (1.69,0) rectangle ++(.28,.6);
\draw[fill=ink!53] (1.97,0) rectangle ++(.04,.8);
\draw[fill=sea!28] (2.01,0) rectangle ++(.30,.6);
\draw[fill=ink!90] (2.31,0) rectangle ++(.03,.56);
\draw[fill=gold!47] (1.34,.80) rectangle ++(.18,.20) node[midway]{$L$};
\draw[fill=gold!18] (1.34,1.3) rectangle ++(1,.20) node[midway]{$A$};
\node[left] at (0,1){$1$};
\node[right] at (2.34,1.5){$1.5$};
\node[below] at (.5,0){one optimum};
\node[below] at (1.84,0){after the transfer};
\draw[->,ink] (.25,1.31) node[above]{block}--(.37,.69);
\draw[->,ink] (1.80,1.12) node[left]{block}--(1.99,.70);
\end{tikzpicture}\par\smallskip
\begin{minipage}{.94\linewidth}\small
\refstepcounter{figure}\label{fig:fast-transfer}\textbf{Figure~\thefigure.} An optimal packing of the example (left) and the reconstructed packing after the width transfer and lift (right). The block changes its position but keeps its original dimensions.
\end{minipage}
\end{center}

Now use only the description. The floor row boxes have widths $0.40$, $0.30$, $0.30$ and heights $0.80$, $0.60$, $0.60$, respectively. The first holds the blue items and the others one green item each. The fractional assignment gives one third of $X$ to the first row box and two thirds to the second. These portions use exactly $0.01$ and $0.02$. Leave $L$ outside. Assign all of $X$ to the last row box, and use the last blue item as the block. The preceding arithmetic gives widths $0.35,0.32,0.33$. The second row box now starts at $0.35$ and the block at $0.35+0.28=0.63$. It ends at $0.67$, exactly where the third row box starts. The lift $d=0.30$ makes room for the block to extend $0.20$ above its new row box. Put $L$ at $(0,0.80)$ above the first blue item and stack $A$ at $(0,1.30)$. This gives the right diagram. One could lower $A$ in this example. The uniform upper bound suffices.

\section{Opening space within a large lift}\label{r:lift}
We first describe a lift without any local changes. Take a level $y_0$ in $(0,H)$ avoiding all horizontal edges. Leave boxes whose bottoms are below the level stationary and move every other box up by $v$. Alternatively use $y_0=m$, leaving tall row boxes stationary even if they start at $m$, and moving every other box starting at or above $m$. In both cases each box above a stationary crossing box moves. No old vertical separation is lost. For the special rule a box above a moving box cannot be a stationary tall row box, since a tall bottom is at most $m$. All calculations concern the original box boundaries, before filling any extra space or lowering the first part.

At a horizontal position in the projection of a crossing box, a gap of height $v$ starts at its old top. In all statements about horizontal positions ignore the finitely many vertical edges. A collision of interiors would occur at a position away from those edges. In the special rule take the tall row box as the crossing box in its entire projection, including contact at $m$. Elsewhere use a strict crossing box or start at $y_0$ if none exists. Indeed all items above the indicated top move and none below intrudes. The gap bottom is constant between successive horizontal endpoints of these projections.

\step{Narrow low leftovers}
Only consider the right-hand interval $[1/2,7/8]$. Even after removing the exchange strips or the first part and the received block portions, its available length exceeds $0.37$ by~\eqref{r:ratio}. At most $5K$ crossing boxes and $K+2$ exclusions give fewer than $100K$ intervals. The horizontal map preserves common projections of intermediate lanes. Pairwise disjointness implies at most one strict crossing per such projection. The same count holds without the map. Any list of items of total width below $0.01$, individual width at most $\lambda$ and height at most $v$ fits side by side in these gaps. If a refusal ends each interval with items still left, unused length is below $100K\lambda<0.01$, a contradiction.

This last argument does not guarantee room for the area reserve. A very large number of intervals might each be too thin. The following lemma changes which boxes move. We use it only after the stack test has chosen the repair. For a transfer we apply it to the resized placeholders after setting the stack aside, with $y_0=m$. For an exchange we apply it to the original placeholders at a level inside the donor and the chosen lane. The two applications use different gaps, but the same local rule. Its conclusion uses the original height $H+v$.

\begin{lemma}[Space in a large lift]\label{r:liftlemma}
Suppose $1/100\le v\le1/2$. Suppose at least $N/10$ of the intervals of Section~\ref{r:relay} are selected. For the transfer use the selection in Lemma~\ref{r:protect}. For an exchange select all intervals. The gaps required over the received block portions and at the donor first part, or at the two exchange strips, can be kept unchanged. The same holds for all right-hand gaps. We can obtain disjoint additional boxes of height $v/3$ and total width at least $1/200$, all of the same width $\ell/2$ for some $\ell\ge\ell_{D_1-1}$. Any boxes displaced by the local change are repacked within the lift, outside these additional boxes.
\end{lemma}
\begin{proof}
\step{Where a change is allowed}
Trim $1/(10^4 N)$ at both ends of each selected interval. In the transfer every ordinary received block portion ends at the new right endpoint of a row box whose old right endpoint was not selected. Its displacement plus its width is at most $t+b\le 3/(10^5N)$. Such a portion cannot reach the trimmed intervals. Delete the extra row box's received portion and the donor first part from consideration. In an exchange delete the two exchange strips instead. These deletions cost at most $2/(10^5N)$ in width. The remaining set $X$ has length at least $0.024$ and consists of at most $N+2$ intervals. Changes below affect only boxes with projections wholly inside $X$.

\step{What the local change must achieve}
We will use the middle half of each retained cell for two purposes. Below we write $Y$ for a height depending on the cell. Except in an easy case where a single stationary box spans the cell, our aim is to clear
\[
  [Y+v/3,Y+2v/3]\qquad\text{and}\qquad[Y+2v/3,Y+v].
\]
The lower interval gives a rectangle for the area reserve. The upper interval receives every box displaced by the local change in this cell. In particular these displacements create no obligation for another cell.

\step{Choosing a scale}
Set $\rho_{\rm lift}=1/500$. For this proof only, call a box $\rho_{\rm lift}$-high if its height is at least $\rho_{\rm lift}$. The threshold concerns the outside dimensions of the box, with all its contents. It is independent of the item classification in Section~\ref{r:trial}. The sum of the widths of $\rho_{\rm lift}$-high boxes is at most $H/\rho_{\rm lift}$, since their total area is at most $H$.

Starting at $y_0$, take successive full rows of height $\rho_{\rm lift}$ up to $H$. A blocker of a row is a $\rho_{\rm lift}$-high box containing the whole row in height. Delete the horizontal projections of all blockers of the row and record the complementary intervals of positive length. Ignore single points. Any box which meets the row in positive height and is not one of its blockers has its horizontal interior in a single such complementary interval. Otherwise it would overlap a blocker in both dimensions.

Make a list $\mathcal L$ consisting of the projections of the $\rho_{\rm lift}$-high boxes, once each, and the complementary intervals, counted for each row in which they occur. With $|A|$ the length of an interval, the row count gives
\[
 \sum_{A\in\mathcal L}|A|\le H/\rho_{\rm lift}+H/\rho_{\rm lift}<1001.
\]
We now use the dyadic sequence $\ell_j$ from Section~\ref{r:trial}. For each scale $\ell=\ell_j$, tile the unit width from the left with cells of length $\ell$. Write $b_*=\ell/20000$. Reject a cell if it contains in its open interior an endpoint of any $A\in\mathcal L$ of length at least $b_*$. For an interval of length $w$ the total rejected width it can cause, summed over \emph{all} scales, is at most
\[
 \sum_{j:\,\ell_j\le20{,}000w}2\ell_j\le 4\cdot20{,}000w=80{,}000w.
\]
Indeed each endpoint costs at most one cell per scale. The qualifying lengths form a geometric tail with first term at most $20000w$. Summing first over intervals and then averaging over $D_1=10^{11}$ scales, some scale rejects width at most
\[
 \frac{4\cdot20000\cdot1001}{10^{11}}<0.001 .
\]
The algorithm may count the rejected cells at each scale and take a minimum. Section~\ref{r:implicitlift} gives a shorter search using the upper bounds themselves.

At the chosen scale retain only cells wholly inside $X$. At most two partial cells are lost per component of $X$. This also accounts for a final incomplete grid cell. Consequently the retained length is at least
\[
  0.024-0.001-2(N+2)\ell>0.02 .
\]
For each retained cell $I$ we have the following dichotomy. Every interval in $\mathcal L$ meeting $I$ in positive length either has length less than $b_*$ or contains $I$. Indeed a larger interval meeting but not containing $I$ would have an endpoint strictly inside $I$. This is why the list contains the complementary intervals as well as the $\rho_{\rm lift}$-high boxes.

\step{Finding the height $Y$}
Fix a retained cell $I=[x,x+\ell]$ and let $I'=[x+\ell/4,x+3\ell/4]$. Take the longest initial sequence of rows starting at $y_0$ in which each row has a blocker of width less than $b_*$ meeting $I$ in positive width. The blocker can change from row to row. Write $Y$ for the top of the sequence, taking $Y=y_0$ for an empty sequence.

If $Y>y_0$, every box meeting both $I$ and the open band $(y_0,Y)$ in positive lengths has width less than $b_*$. To prove it, take one row it meets. If the box is a blocker, then either it is the narrow blocker itself or it cannot span $I$ because of that blocker. Apply the dichotomy to its projection. If it is not a blocker, its horizontal interior lies in a complementary interval. That interval cannot contain $I$ because a blocker meets $I$ in positive width. Apply the dichotomy to the complementary interval.

In addition, a $\rho_{\rm lift}$-high box of width below $b_*$ meeting $I$ and starting below $Y$ cannot reach $Y+\rho_{\rm lift}$. If it did, it would be a qualifying blocker of the next row. If there is no full next row, $H<Y+\rho_{\rm lift}$ already gives the assertion.

\step{Empty sequence}
When $Y=y_0$ use the unmodified lift in this cell. A stationary $\rho_{\rm lift}$-high box meeting $I$ that reaches $y_0+\rho_{\rm lift}$ would contain the first full row, so it must span $I$. If there is one, its top is common to the cell, and all boxes above it move. Reserve height $v/3$ directly above that top over $I'$. Otherwise every stationary top over $I$ is at most $y_0+\rho_{\rm lift}$, while every moving bottom after the lift is at least $y_0+v$. Since $\rho_{\rm lift}<v/3$, use $[y_0+v/3,y_0+2v/3]$ over $I'$. No boxes are displaced.

\step{Nonempty sequence}
Suppose $Y>y_0$. An upper box that stays down requires all boxes underneath it in the same vertical line to stay down or be removed. We enforce this condition by making the horizontal interval for staying down slightly wider at lower levels. For $y_0\le y\le Y$ define
\[
  d_I(y)=\ell/8+(y-y_0)b_*/\rho_{\rm lift},\qquad
  J_I(y)=[x+d_I(y),x+\ell-d_I(y)] .
\]
The two boundaries move inward by $b_*$ per $\rho_{\rm lift}$ units of height. In particular
\[
 d_I(y)\le\ell/8+(H/\rho_{\rm lift})b_*<0.151\ell.
\]
Hence $I'$ lies inside $J_I(y)$ with more than $b_*$ of room on each side.

Consider just the boxes that would move in the unmodified lift, whose bottoms $y$ are below $Y$ and whose projections meet $I$ in positive width. Since $y\ge y_0$, each of these boxes has width below $b_*$. Use the following three mutually exclusive rules, computed in the original coordinates.
\begin{enumerate}
\item If its horizontal projection is contained in $J_I(y)$, keep the box down.
\item Otherwise, if its height is below $\rho_{\rm lift}$ and its projection meets $J_I(y)$ in positive width, set it aside for this cell.
\item In every other case perform the original move.
\end{enumerate}
The first two rules affect only boxes strictly inside $I$, because the distance from $J_I(y)$ to the cell boundary is at least $\ell/8>b_*$. No two cells can change the same box. A tall row box cannot be set aside, and every box set aside carries all its contents intact.

\begin{center}
\begin{minipage}{.96\linewidth}\centering
\begin{tikzpicture}[x=.94cm,y=.72cm,font=\small]
\draw[ink,thick] (0,0) rectangle (6,5);
\fill[sea!10] (.70,0)--(1.33,5)--(4.67,5)--(5.3,0)--cycle;
\draw[sea,thick] (.70,0)--(1.33,5) (5.3,0)--(4.67,5);
\draw[fill=ink!25] (1.22,2.4) rectangle (1.45,3.8);
\draw[fill=ink!25] (1.05,1) rectangle (1.28,2.4);
\draw[fill=gold!65] (.98,2.80) rectangle (1.18,3.15);
\draw[fill=ink!12] (5.48,1.3) rectangle (5.74,2.7);
\draw[->,ink] (5.61,2.7)--(5.61,3.8);
\node at (3.17,4.35){stay down};
\draw[<->] (1.5,.4)--node[above]{$I'$}(4.5,.4);
\node[left] at (0,0){$y_0$};
\node[left] at (0,5){$Y$};
\draw[ink,thick] (7,0) rectangle (12,5);
\filldraw[sea,fill=sea!16] (7,1.67) rectangle (12,3.33);
\draw[ink,dashed] (7,1)--(12,1);
\draw[ink,dashed] (7,3.33)--(12,3.33);
\draw[fill=gold!55] (7,3.33) rectangle (7.33,3.68);

\node at (9.5,2.5){area reserve};
\node at (9.5,4.35){local repacking};
\node at (9.5,.48){stationary tops};
\node[right] at (12,5){$Y+v$};
\node[right] at (12,1){$Y+\rho_{\rm lift}$};
\node[right] at (12,0){$Y$};
\end{tikzpicture}
\par\smallskip\raggedright\small
\refstepcounter{figure}\label{fig:local-lift}\textbf{Figure~\thefigure. The local lift.} At left, test each box at its bottom. The upper blue box can stay down because the lower one also fits at its own bottom. The orange box straddles the sloping boundary and is set aside. At right, the view is restricted to the middle half $I'$ after the lift. The two upper thirds have separate uses. Dimensions are schematic.
\end{minipage}
\end{center}

\step{Checking every possible new overlap} Figure~\ref{fig:local-lift} illustrates the stationary, moving and displaced boxes for this argument.
Horizontal intervals never change during the lift. Among the remaining boxes the only possible new conflict would have a lower moving box $P$ and an upper stationary box $Q$ with overlapping horizontal interiors. An originally stationary upper box presents no such conflict by the initial rule. Hence suppose $Q$ was kept down by rule 1. Its bottom $y_Q$ is below $Y$. If $P$ would also have stayed down originally, the two positions are unchanged. Otherwise $y_0\le y_P<y_Q<Y$ and $P$ meets $I$, so it has width below $b_*$. Its projection meets $J_I(y_Q)$ and therefore also $J_I(y_P)$ in positive width.
\begin{itemize}
\item If $P$ has height less than $\rho_{\rm lift}$, rule 1 or 2 applies, so it cannot move up.
\item If $P$ has height at least $\rho_{\rm lift}$, then $y_Q-y_P\ge\rho_{\rm lift}$. Thus $J_I(y_P)$ contains $J_I(y_Q)$ with at least $b_*$ of clearance on both sides. A projection of length below $b_*$ intersecting the inner interval fits in the outer one. Rule 1 applies.
\end{itemize}
In both cases a conflict is impossible. This argument also covers boxes touching in height before the lift.

\step{Checking the two free intervals}
Every box that would move and starts below $Y$ over $I'$ has width below $b_*$. Its projection fits in $J_I(y)$ and it stays down. Thus every box that does move over $I'$ has new bottom at least $Y+v$. A stationary box with top above $Y$ there starts strictly below $Y$, since an originally stationary bottom is at most $y_0<Y$. It meets the band and has width below $b_*$. If the box is $\rho_{\rm lift}$-high, its top is below $Y+\rho_{\rm lift}$ by maximality of the sequence. Otherwise this follows from its height. Both advertised intervals are free since $Y+\rho_{\rm lift}<Y+v/3$. They lie below $H+v$.

\step{Repacking every displaced box locally}
Each box set aside by rule 2 crosses one of the two sloping boundaries at its bottom level. At any level through its interior the same boundary has moved horizontally by less than $b_*$, since the box has height less than $\rho_{\rm lift}$. Each point in the box is thus within $2b_*$ of that boundary. Here we may extend the two lines beyond $Y$ by the same formulas. Each line accounts for at most $4b_*$ of horizontal length at each level. As the original boxes are disjoint, their combined area is at most
\[
 8Hb_*=\frac{8H\ell}{20000}<0.000401\ell .
\]
Fill the upper third over $I'$ by decreasing-height shelves. If some box did not fit, the shelf estimate in Section~\ref{r:search} would imply a packed area at least
\[
 (\ell/2-b_*)(v/3-\rho_{\rm lift})\ge
 \ell(1/2-1/20000)(1/300-1/500)>0.00066\ell .
\]
This exceeds the area available in the displaced list, a contradiction. All contents move with their boxes. The middle third remains free for the area reserve. The middle halves of all retained cells have width in total above $0.01$, exceeding $1/200$. Every change is within $X$, so the prescribed gaps and the right-hand intervals are unaffected.

\end{proof}

\subsection{How to avoid scanning the full grid}\label{r:implicitlift}
The proof uses many scales and cells. Neither list has to be expanded. Here are implementation details for readers concerned about the factor $2^{D_1}$ in a literal implementation.

\step{Skipping scales}
For a scale index $j$ let $M_j$ count the intervals of $\mathcal L$ of length at least $\ell_j/20000$, including repeated occurrences. Use the upper bound $B_j=2\ell_jM_j$ on rejected width. The averaging argument in the proof bounds the sum of these very upper bounds, so some $B_j\le 0.001$. The numbers $M_j$ are nondecreasing. The numbers $B_j$ need not be monotone.

Start at $j=0$. Stop if $B_j\le 0.001$. Otherwise find the least integer $s>0$ with $2^{-s}B_j\le 0.001$ and go directly to $j+s$. For $0\le t<s$,
\[
 B_{j+t}\ge 2^{-t}B_j>0.001.
\]
Thus no suitable index is skipped, and the jump stays within the list. If the count does not increase at the new index we stop there. Every jump except possibly the last therefore increases the count, which is at most $|\mathcal L|$. Compute $s$ by comparing powers of two to the rational number $1000B_j$, using binary search on integer exponents. This search concerns one fixed count.

\step{Representing the retained cells}
At the chosen scale one can compute a cell index by rational division and rounding down. An endpoint exactly on a grid line rejects neither neighbour. For each component of $X$ retain the integer range of full cells it contains, omitting the rejected indices. Sort these indices once. Split the remaining ranges at the left and right endpoints of every box projection. More precisely, isolate a single cell when it contains such a coordinate strictly inside, and separate the two neighbouring cells when the coordinate lies on a grid line. With $P$ boxes there are $O(N+|\mathcal L|+P)$ isolated cells and ranges in total. Overlaps among the lists of indices can only reduce the count.

Process the isolated cells individually. In each remaining range every box meeting a cell in positive width spans the whole range. Hence there is no narrow blocker there, and the empty-sequence rule gives the same gap height and bottom throughout the range. Store just the first index, count and bottom for the middle halves of those cells. No box needs to be moved differently from the basic lift on such a range.

\step{Using the list}
Open a reserve rectangle only when a reserve item remains. Its position follows from its cell index. Each item fits in an empty rectangle because $\alpha_0<\ell/2$ and $c<v/3$. Thus each rectangle opened receives an item. If the list runs out of rectangles, the shelf estimate in Section~\ref{r:finish} applies to every offered rectangle exactly as before. In particular the work to visit rectangles depends on the number of items and ranges, even when the number of possible cells is much larger. This avoids an explicit scan of the fine grid. It does not remove the very small length scales from the other parameters.

\section{The stacking test, exchange and small lift}\label{r:finish}
Return to the partial assignment before any trial transfer. Write $\A$ for all boxes other than the donor meeting the run in positive horizontal length. We use $h$ for its row box height, $C=H-h$ and $d=h-1/2$. Every member of $\A$ spans the full run. Their vertical intervals are disjoint in their interiors and avoid the donor interval. We use the word stack for a list of boxes placed left aligned one above another in order of nonincreasing width. Their total height must be at most $C$.

\subsection{Which boxes enter the stack?}
Use $\mathcal S=\A$ unless explicitly changed below. Let $\mu=10^{-3}$, $q_*=10^{-5}$ and let $\mathcal P$ consist of the members of $\A$ of width greater than $1-\mu$. We call these near-full-width boxes; they are unrelated to the wide option class in Section~\ref{r:trial}. Define
\[
 q=C-\sum_{A\in\mathcal P}h_A .
\]
If $d\ge0.01$ use the large lift. If $d<0.01$ and $q\ge q_*$ we use a corner of the stack as described below. Otherwise $d<0.01$, $q<q_*$ and $\mathcal P$ occupies more than $0.48$ height outside the donor, since $h<0.51$. Take for $Y$ the entire interval above or below the donor on the side where $\mathcal P$ occupies more height, breaking a tie arbitrarily. Its length is at least $0.24$. Except on a subset of length at most $q$, every level of $Y$ belongs to a member of $\mathcal P$. We ignore boundaries of intervals in all area calculations.

On this last branch distinguish two cases by the old position of the donor's first part.
\begin{itemize}
\item If its projection is inside $[0.01,0.99]$ keep $\mathcal S=\A$. We call this the central case.
\item Otherwise call this the edge case. Keep in $\mathcal S$ the members of $\A$ outside $Y$. Within $Y$ take instead \emph{all} boxes wholly there of width greater than $1/2$.
\end{itemize}
A member of $\A$ is wholly on one side of the donor. In the edge case two boxes wider than $1/2$ overlap horizontally, so the boxes added in $Y$ have disjoint vertical interiors. In either case all stack members have pairwise disjoint vertical interiors and avoid the donor vertically. In particular their total height is at most $C$. A tall row box cannot be added because it would meet a member of $\mathcal P$ inside $Y$ in both dimensions, since it is at least $m$ high and $q<m$. No stack choice has yet moved any item.

\subsection{The stacking test}
For $r$ in $[0,1]$ let $U(r)$ be the sum of heights in $\mathcal S$ of boxes wider than $1-r$. When stacked in the prescribed order, the top right corner of width $r$ and height $C-U(r)$ in the stack region is free. The first boxes lie below this corner and each later box ends at or before $1-r$. The stack used in this test must be the one selected above. In particular in the edge case the family of boxes entering the test can differ from $\A$.

If $E\le R$ use the transfer directly. Otherwise reserve the exceptional low items for the first part. They use width $E_{\rm exc}\le b/4<R/2$ by~\eqref{r:ratio} and the bounds of Section~\ref{r:donor}. Sort the ordinary low leftovers of height greater than $d$ by nonincreasing height. Reserve the longest initial segment of width at most $R-E_{\rm exc}$. For each later item let $i$ be its height and $r$ the total ordinary width in the sorted list through that item, including the reserved ordinary prefix. Test
\[
 U(r)+i\le C .                                                \tag{4}\label{r:stacktest}
\]
Use the transfer if all tests pass, including the empty test list. If a test fails choose the exchange. This rule is computed before a transfer changes any coordinates.

\subsection{A failed test gives an exchange}
For a failed test $R/2<r\le E<2\cdot10^{-6}$ by maximality of the reserved prefix. Section~\ref{r:filllow} gives a marked lane of height $i'\ge i$ meeting $(r,1-r)$ in positive length and width at least
\[
 r/(2F_*)>R/(4F_*)>b .
\]
Every box counted in $U(r)$ starts before $r$ and ends after $1-r$, hence overlaps that lane horizontally. The lane cannot itself be counted because its width is at most $1/2$. Thus the vertical intervals in $U(r)$ avoid both the lane and the donor. For the donor this uses the definition of $\mathcal S$, including the boxes added in the edge case. If the two rows had disjoint vertical interiors we would obtain
\[
 H\ge U(r)+h+i'\ge U(r)+h+i>C+h=H .
\]
They therefore overlap vertically and have disjoint horizontal interiors. Equality in the test would give only $H\ge H$. For example, take $H=1$, $h=0.6$, $i=i'=0.3$ and a full-width box of height $0.1$. The donor, the lane and the full-width box can occupy consecutive vertical intervals of those lengths without any common interior level for the donor and lane. This example concerns just the interval argument, with grid slack suppressed. Choose a level in the overlap avoiding all box edges, for instance the midpoint between successive distinct edge levels including the endpoints of the overlap.

Keep the original partial assignment. Open gaps of height $1/2$ there. Clear the rightmost $b$ units of the lane, removing all items intersecting that part in positive width. At most one extends to its left, so the removed width is at most $b+\lambda$. Put the block there at the lane bottom. Available height $i'+1/2\ge i+1/2>d+1/2=h$ suffices. Put the unplaced tall items side by side in the old block position at the donor bottom. Their total width is at most $S\le b$, and each has height at most $1<h+1/2$. The two strip extensions are exactly the ones protected in Lemma~\ref{r:liftlemma}. Implement that lemma on the original boxes \emph{before} inserting either replacement. The lane and the donor cross the chosen level and stay stationary. The extension intervals start at their original tops. The projection of a displaced item may extend to the left of the cleared strip, but removing this overhang only frees more space. The protected strips themselves have width exactly $b$. All low leftovers and removed lane items have widths at most $\lambda$, heights at most $1/2$ and total width at most $E+b+\lambda<0.01$. The right-hand gaps suffice. The height is at most $H+1/2$ before the height reserve.

\subsection{Clearing space when the lift is small}\label{r:clear}
Assume that the algorithm chose a transfer with $d<0.01$ and $q<q_*$. Before applying the horizontal map, remove the stack and, in the edge case, the extra boxes specified below. In the central case choose the two test intervals and the boxes to repack only after the map. Complete all local repacking before lifting at $m$. Everything repacked in the interior of $Y$ will be strictly on one side of $m$. We keep the \emph{mapped} projection of the first part empty of all other boxes. This is necessary even if that part lies near the centre of the strip.

\begin{lemma}[Space on one side of the first part]\label{r:band}
In these cases one can leave a rectangle of width $0.1$ and height $0.002$ for the area reserve without changing the stack choice or any tall row box. The rectangle avoids the projection of the first part. It can be translated with its side of the lift.
\end{lemma}
\begin{proof}
\step{Edge case}
Before the map, set aside the stack. Also set aside every remaining member of $\A$ and all boxes wholly in $Y$ meeting $[0.002,0.998]$ in positive width. Call these latter two sets together the repacking set. They are all in $Y$ and of width at most $1/2$ by the choice of stack. Each avoids the vertical interiors of all members of $\mathcal P$ in $Y$, either by the common run or by horizontal overlap in the centre. Thus the set has area at most $q$ and each height is at most $q$. Make the horizontal map now. This is valid since all of $\A$ have been removed.

Use the central interval $[0.2,0.8]$. Because the first part has length at most $1/(10^5N)$ and the displacement is at most $2/(10^5N)$, even a first part crossing the $0.01$ or $0.99$ boundary cannot reach the central interval on this branch. A remaining box reaching the interior of this central interval necessarily met $[0.002,0.998]$ before the map, since $t<0.001$. If it meets $Y$ in positive height, its intrusion can only come across the donor-side boundary of $Y$. Such an intrusion has length at most $q$ by the original near-full-width boxes. The other end of $Y$ is a strip boundary. Consequently the central interval is clear in the portion of $Y$ more than $q$ away from its donor-side boundary. Pack the repacking set there by shelves. Its height is at most $q+q/(0.6-0.5)=11q$, by charging each shelf except the first to the preceding area. Ample room remains for the stated rectangle, strictly inside $Y$.

\step{Central case}
Remove exactly $\A$ and make the map. Every other box apart from the donor is entirely to one side of the first part, by the endpoint property and monotonicity. Choose the longer of those two side intervals, extending from the first part to the corresponding strip wall. Its length $L_s$ is at least $(1-R)/2>0.49$. Use a local horizontal coordinate increasing from the first part toward the wall, reflecting if necessary. The first part stayed within $[0.009,0.991]$. Thus the entire local interval $[0,L_s-0.002]$ was covered horizontally by the old near-full-width boxes in the following sense: any remaining box meeting this interval in positive width met the old central interval $[\mu,1-\mu]$ before the map. Indeed its left endpoint moved by at most $t<0.001$ and its width was kept, or it is a tall row box whose two endpoints moved by at most $t$. Consequently in $Y$ all remaining boxes reaching this local interval occur on a common set of levels of total length at most $q$. We call $[L_s-0.002,L_s]$ the outer margin. At a level in the interior of an old near-full-width box, the entire side outside the margin is empty.

\step{Two places of equal height}
Write $h_{\rm test}=0.005$. For this proof alone call a box on this side $h_{\rm test}$-high if it has height at least $h_{\rm test}$, and $h_{\rm test}$-short otherwise. These local names refer to the outside of each box. A $h_{\rm test}$-high box meeting the part of $Y$ at distance at least $2h_{\rm test}$ from its ends lies entirely in the outer margin horizontally. Otherwise its intersection in height with $Y$ would be at least $h_{\rm test}>q$. Select two test intervals of length $h_{\rm test}$ inside $Y$ with distance at least $4h_{\rm test}$ from its ends and at least $4h_{\rm test}$ between the intervals. This is possible since $|Y|\ge0.24$.

For each test interval take the minimum local left coordinate of a $h_{\rm test}$-high box meeting it in positive height, using $L_s$ when none meets it. Keep the interval with the \emph{larger} minimum as $T_1$ and call that minimum $u$. In particular $u\ge L_s-0.002$. Write $[z,z+h_{\rm test}]$ for the other test. If a $h_{\rm test}$-high box attains its minimum, its local left coordinate is at most $u$. Let $[a_0,a_1]$ be its height interval. Place $T_2=[z',z'+h_{\rm test}]$ with
\[
  z'=\max\{a_0,\min\{z,a_1-h_{\rm test}\}\}.
\]
Indeed $a_0\le a_1-h_{\rm test}$, so this is the closest feasible start to $z$. If we move up then $z'=a_0<z+h_{\rm test}$. If we move down then $z'=a_1-h_{\rm test}>z-h_{\rm test}$. Both strict bounds follow from the positive overlap of the two original intervals. If no $h_{\rm test}$-high box meets the other test, both minima are $L_s$ and we take $z'=z$. Thus $|z'-z|<h_{\rm test}$. The two tests remain more than $3h_{\rm test}$ apart and more than $3h_{\rm test}$ from the ends of $Y$.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1.05cm,y=.69cm,font=\small]
\draw[fill=ink!3] (0,0) rectangle (10,5);
\draw[fill=sea!16] (0,3.35) rectangle (8.5,4.35);
\draw[fill=gold!20] (0,.8) rectangle (7.5,1.8);
\draw[fill=ink!25] (7.5,.4) rectangle (9.4,2.1);
\draw[fill=ink!25] (8.5,3.2) rectangle (10,4.8);
\draw[dashed] (8.5,0)--(8.5,5);
\node at (3.4,3.85){$T_1$ receives wider boxes};
\node at (3.4,1.3){$T_2$ has less clearance};
\node[below] at (8.5,0){$u$};
\node[left] at (0,2.5){first part};
\node[right] at (10,2.5){wall};
\end{tikzpicture}\par
\begin{minipage}{.94\linewidth}\small
\refstepcounter{figure}\textbf{Figure~\thefigure.} The wall margin is exaggerated. A box wider than the margin meeting $T_2$ must fit to the left of the obstructing $h_{\rm test}$-high box. Its width therefore fits at every height in $T_1$. This argument uses a single wall.
\end{minipage}\end{minipage}
\end{center}

\step{Moving the $h_{\rm test}$-short boxes}

For the estimates consider all boxes of height below $h_{\rm test}$ on this side meeting $T_1$ or $T_2$ in positive height. Every one lies within $Y$. Their combined area is at most
\[
 q+ 2(3h_{\rm test})\cdot0.002<0.000071 .
\]
Indeed outside the margin they occur at heights of total length at most $q$. In the margin each test interval can be enlarged on either side by $h_{\rm test}$ to cover the boxes meeting it. Call those of width greater than $0.02$ width-large for this local argument. For a width-large box $b$ with width $w_b$ and height $h_b$, $0.02h_b<w_bh_b$. Every such box meets the side outside the margin, so its vertical interval lies, except at boundaries, in the common set of measure at most $q$. At each regular level the widths of these boxes sum to at most one by nonoverlap. Integrating gives $0.02\sum_b h_b\le\sum_b w_bh_b\le q$. Hence their combined heights are at most $q/0.02<0.0005$. A width-large box meeting $T_2$ has width at most $u$: if the defining $h_{\rm test}$-high box exists, it covers $T_2$ vertically and leaves less than $0.02$ width on its outer side. Therefore the width-large box lies on its inner side. If the defining box does not exist the assertion follows from $u=L_s$.

\step{Finding a half with monotone clearance}
We need room in $T_1$ for the width-large boxes from $T_2$. A simple attempt to stack all width-large boxes at the inner end of $T_1$ could fail. A box originally meeting $T_1$ might be wider than $u$, even though it fits at its present height. We isolate exactly these boxes.

For an interior level $y$ of $T_1$ away from horizontal edges, let $f(y)$ be the distance from the inner edge to the first $h_{\rm test}$-high box, using $L_s$ when no such box is present. By construction $f(y)\ge u$. Each $h_{\rm test}$-high box meeting $T_1$ in positive height reaches its lower or upper end because its height is at least $h_{\rm test}$. Denote the minimum horizontal starting coordinate of the active $h_{\rm test}$-high boxes reaching the lower end by $f_-(y)$ and the corresponding minimum for the upper end by $f_+(y)$. Use $L_s$ for an empty set. A box reaching both ends may be counted twice. Then
\[
 f(y)=\min\{f_-(y),f_+(y)\}.
\]
As $y$ increases, lower-end boxes can only disappear and upper-end boxes can only appear. Consequently $f_-$ is nondecreasing and $f_+$ is nonincreasing.

Let $p$ be the midpoint of $T_1$. Compare the left limit $f_-(p^-)$ and the right limit $f_+(p^+)$. If $f_-(p^-)\le f_+(p^+)$, then for every regular level $y<p$,
\[
 f_-(y)\le f_-(p^-)\le f_+(p^+)\le f_+(y).
\]
Thus $f$ is nondecreasing on the lower half. If the comparison is reversed, then for $y>p$ we have $f_+(y)\le f_+(p^+)<f_-(p^-)\le f_-(y)$ and $f$ is nonincreasing on the upper half. Choose the certified half. In the second case reverse the local height coordinate, so that clearance always increases weakly in the direction we call upward. Reversing this coordinate changes only the description of the construction. All final placements are translations of the original boxes.

\step{Choosing two cuts}
At the two ends of the chosen half move the cuts inward just enough to avoid crossing any width-large box strictly. More explicitly, if a cut crosses a width-large box, slide the cut inwards to its far edge and repeat. Each step passes a positive part of the union of the height intervals of the width-large boxes. The cut never goes backward, and the final cut is an endpoint from a finite list. This union within the half has length at most $q$, since every width-large box meets the side outside the margin. Neither cut therefore moves more than $q$. Write $T'$ for the remaining interval. Its length satisfies
\[
 |T'|\ge h_{\rm test}/2-2q>0.00248 .
\]
Every width-large box meeting its interior is now wholly within $T'$ in height. The $h_{\rm test}$-high boxes are left in place throughout.

\step{One ordered list of difficult boxes}
Remove the $h_{\rm test}$-short boxes meeting $T'$ or $T_2$ in positive height. A $h_{\rm test}$-short box cannot meet both since the separation between the original tests was at least $4h_{\rm test}$ and the adjustment of $T_2$ was less than $h_{\rm test}$ in either direction. All estimates on the larger collection meeting $T_1$ or $T_2$ still apply. In particular the sum of the heights of the removed width-large boxes is below $0.0005$.

Consider first the removed boxes of width greater than $u$. They can come only from $T'$. Each is wider than $L_s/2$, because $u\ge L_s-0.002$ and $L_s>0.49$. Thus any two overlap horizontally, and their height intervals have disjoint interiors. Also, each one lies on the inner side of every $h_{\rm test}$-high box active at the same level. Indeed at most $0.002$ of horizontal length is available beyond the start of any such $h_{\rm test}$-high box.

Order these boxes from top to bottom in the chosen coordinate and pack them consecutively against the top of $T'$, with left coordinates zero. To check feasibility, number them in this order, write $h_j$ for their heights, $a_j$ for their old bottoms and $T^{+}$ for the top of $T'$. The disjoint height intervals of boxes $1,\ldots,j$ were entirely above or at $a_j$. Hence
\[
 \sum_{i=1}^{j}h_i\le T^{+}-a_j,\qquad
 a'_j=T^{+}-\sum_{i=1}^{j}h_i\ge a_j .
\]
For each point of this box the new clearance is at least the old one by monotonicity. Moving the box horizontally to zero only decreases its right endpoint. Thus it avoids every $h_{\rm test}$-high box. At a discontinuity of $f$ we need only check the open bands between the finitely many old and new edge levels. Any overlap of interiors would intersect such a band.

Stack the other removed width-large boxes immediately below this list, again at horizontal coordinate zero. Their widths are at most $u$, so they fit at every level of $T'$. The combined height of both lists is below $0.0005<|T'|$. The two cuts prevent any width-large box left outside from intruding. A short narrow box left outside cannot intrude either, since we removed all such boxes meeting $T'$.

\begin{center}
\begin{minipage}{.97\linewidth}\centering
\begin{tikzpicture}[x=.97cm,y=.73cm,font=\small]
\foreach \x in {0,7}{
 \draw[ink] (\x,0) rectangle ++(5,5);
 \filldraw[ink,fill=ink!15] (\x+3.1,0)--(\x+3.1,1.5)--(\x+3.7,1.5)--(\x+3.7,3.1)--(\x+4.4,3.1)--(\x+4.4,5)--(\x+5,5)--(\x+5,0)--cycle;
 \draw[densely dashed] (\x+3.1,0)--++(0,5);
 \node[below] at (\x+3.1,0){$u$};
}
\filldraw[sea,fill=sea!28] (.08,1.65) rectangle (3.53,2.1);
\filldraw[sea,fill=sea!28] (.08,3.25) rectangle (4.17,3.85);
\filldraw[gold!80!black,fill=gold!35] (.35,.4) rectangle (2.9,.85);
\filldraw[sea,fill=sea!28] (7,4.4) rectangle (11.09,5);
\filldraw[sea,fill=sea!28] (7,3.95) rectangle (10.45,4.4);
\filldraw[gold!80!black,fill=gold!35] (7,3.5) rectangle (9.55,3.95);
\filldraw[gold!80!black,fill=gold!35] (7,2.95) rectangle (10,3.5);
\node at (2.5,5.45){before};
\node at (9.5,5.45){after};
\draw[->,ink,thick] (5.35,2.5)--(6.65,2.5);
\node at (8.55,3.21){from $T_2$};
\end{tikzpicture}\par
\raggedright\small
\refstepcounter{figure}\textbf{Figure~\thefigure.} A monotone part of $T_1$ with its wall margin exaggerated. The two green boxes are wider than $u$. They move toward greater clearance in their original vertical order. Every orange box fits at every height in the interval.
\end{minipage}
\end{center}

\step{Recover the narrow boxes in $T_2$}
The remaining removed boxes have widths at most $0.02$ and heights below $h_{\rm test}$. Place those higher than $h_{\rm test}/2$ side by side using total width at most $2(0.000071)/h_{\rm test}<0.03$. In an adjacent interval of width $0.15$ use shelves for the others. Their height is at most $h_{\rm test}/2+0.000071/(0.15-0.02)<h_{\rm test}$. Both intervals fit at the inner end of $T_2$ where the $h_{\rm test}$-high boxes leave at least $L_s-0.002$. This leaves at least $0.1$ width next to them free over the whole interval $T_2$.

All moves were strictly inside $Y$ and changed no tall row box. If $Y$ lies above the donor, its lower endpoint is at least $m$. If it lies below the donor, its upper endpoint is at most $m$. The old and new positions of the repacked objects are therefore on the same side of $m$. In particular no new strict crossing at $m$ has been created. This is needed for the count of right-hand gaps in Section~\ref{r:lift}. In the case above the donor, take the simultaneous upward translation by $d$ with the other boxes above $m$. In the case below the donor the repacked objects stay. The added reserve can be viewed as an extra stationary or moving box wholly on that side. For a point over a tall row box of top $t_0\ge m$, an object above it begins at or above $t_0$. Thus that object moves up by $d$, even when its bottom equals $m$. An object below the row box stays below. The gap directly above any tall row box is still available for the block. The first part alone is lowered and its projection is avoided throughout the construction. This argument concerns the original placeholder heights. A block can extend into the gap above its new row box only after the lift has been carried out.
\end{proof}

\subsection{Finishing the transfer}
Implement Section~\ref{r:relay} and the chosen stack, using Lemma~\ref{r:band} when indicated. When $d\ge0.01$ use Lemma~\ref{r:liftlemma} with $v=d$ at $m$. In the small lift use the rule of Section~\ref{r:lift} at $m$ with height $d$ and no local changes. Keep \emph{every} tall row box stationary, even a row box starting exactly at $m$. Move all other boxes with bottom at least $m$. This convention is essential. For example, a row box $[m,H]$ has height $m$. Moving it up by $d$ leaves just $m$ above its new bottom below the ceiling $H+d$. A block item of height greater than $m$ could not then be placed at that bottom. Keeping the row box down gives $m+d\ge h$ as required. Refill the rows as described in Section~\ref{r:relay}. Put the stack at bottom $H+d$. The following three operations give individual positions.
\begin{enumerate}
\item Above the floor first part, at bottom $h$, place all low leftovers if $E\le R$. Otherwise place the exceptional items and the reserved ordinary prefix. They use width at most $R$ and available height $H+d-h=H-1/2\ge1/2$.
\item In the case $E>R$, for each tested item of height $i$ let $s_0$ be the cumulative width of the tested items through that item, excluding the reserved prefix. Its lower left corner is
\[
  (1-s_0,\ H+d+C-i).
\]
Since $s_0\le r$ and $U(r)+i\le C$, the left edge is at least $1-r$ and the bottom is at least $H+d+U(r)$. These positions fit in the tested corners, and successive horizontal intervals have disjoint interiors.
\item All remaining low items have height at most $d$. Fill the right-hand gaps, excluding the first part and all received block portions. Their total width is below $2\cdot10^{-6}$ and each width is at most $\lambda$. The gap argument of Section~\ref{r:lift} applies.
\end{enumerate}
The total height before the height reserve is at most
\[
 H+d+C=2H-1/2.
\]

\step{The unused stack corner}
It remains to identify an area reserve in the small lift when $q\ge q_*$. The upper right region of width $\mu$ and height $q_*$ in the stack is free before placing the tested items. All tested items together use width at most $E<2\cdot10^{-6}<\mu/2$, measured from the right wall. Use the left half of the stated corner. Its width is $\mu/2$, and the tested items stay in its right half.

\subsection{The direct case and the two reserves}
If there was no unplaced tall item, put all low leftovers side by side at height $H$. This takes width at most $E$. Use a rectangle of width $1/2$ and height $1/2$ next to this row for the area reserve. With a single row box after rounding the same rule applies.

The following table lists the charges to the two reserves. For any switched item use only the destination actually chosen. In particular a split label removed to a reserve does not also consume an object there from its former fractional assignment.
\begin{center}\small
\begin{tabular}{lrr}
\toprule
Source & Area reserve & Height reserve\\\midrule
Two size bands & $2r_0$ & $0$\\
Sweep height band & $a$ & $a$\\
Mixed removals & $r_0$ & $a$\\
Split labels with short choice & $r_0$ & $a$\\
Wide prefixes and stack shortages & $0$ & $5a$\\
Intermediate refusals & $r_0$ & $0$\\
Fine items remaining & $12r_0$ & $0$\\
Removal at the donor run & $0$ & $a$\\
Local repacking inside the lift & $0$ & $0$\\\bottomrule
\end{tabular}
\end{center}
For the combined charge of $5a$ for wide prefixes and stack shortages, add $a$ for larger wide prefixes, $3a$ for smaller wide prefixes and $a$ for unused stack height and refusals. The area column sums to $17r_0+a<18r_0<100r_0$, because $a\le10^{-15}<r_0$. The height column sums to $9a<20a$. Every area reserve object has width at most $\alpha_0$ and height at most $c$. In a large lift all boxes set aside locally are already back inside their own cells. Thus we can devote the entire reserved middle third to the remaining list. The available boxes have total width at least $1/200$, individual width $\ell/2$ and height $v/3$. By the shelf estimate at least
\[
 (1-2\cdot10^{-30})(v/3-c)/200>100r_0
\]
area would be filled on failure, since $\alpha_0/\ell\le10^{-30}$. In all other cases the smallest offered dimensions are $\mu/2$ and $q_*$. Since $(\mu/2-\alpha_0)(q_*-c)>100r_0$, the same argument applies. All reserve placements are of whole objects. An object moved with contents carries each relative lower left coordinate with it.

\section{Correctness and bit complexity}\label{r:time}
\begin{proof}[Proof of Theorem~\ref{r:main}]
All trial computations on possible orientations are performed after normalizing the physical orientations, so turning a rectangle does not interchange normalized lengths unless $W=T$. A feasible reference packing supplies the orientation branch of Section~\ref{r:orient}, the vertical description of Section~\ref{r:exist}, and the types, multiplicities and path of Section~\ref{r:sweep}. Their simultaneous feasibility is justified by keeping the windows fixed throughout the vertical construction. In particular the existence calculation for the outside fine area pays for the tall shift. The search therefore succeeds no later than the first trial at or above the optimum.

Conversely, an accepted branch gives actual rational endpoints. The vertex argument bounds the number of split labels. Section~\ref{r:round} then chooses one allowed orientation per label and accounts for every resulting change in supply. The remaining placements use lists of whole labels. For a row at $(x,y)$ add the preceding widths to $x$ for successive lower left corners. For a stack add the preceding heights to $y$. Only empty capacities and entire boxes change width. At the end shrink each item within its slot to its true dimensions without changing its lower left corner. Multiply abscissae by $W$ and ordinates by $T$. A direct check of all labelled dimensions and all pairs is polynomial in the output length. The height is at most
\[
 (2H-1/2+20a)T\le (3/2+32a)(1+a)\OPT\le(3/2+\eps)\OPT .
\]
The first trial at or above $\OPT$ is at most $(1+a)\OPT$. Any earlier accepted trial has a smaller value of $T$, and the same reconstruction bound holds for every accepted description. Thus early acceptance cannot increase the ratio. This also explains why the search does not require the feasibility test to be monotone in $T$.

\step{Parameter dependencies}
It is useful to read the following table from top to bottom. An entry with polynomial magnitude may occur as an exponent in an enumeration. An entry with only polynomial binary length needs a different treatment.
\begin{center}\small
\begin{tabular}{lll}
\toprule
Quantities & What bounds them & Size in $k$\\\midrule
$1/c,B_{\rm v},D_0,D_1,d_1,d_2$ & absolute constants & constant\\
$1/\delta,p,J,N,1/\alpha_0$ & first list and lift scales & polynomial\\
$s,1/\upsilon,s',P,K^+,1/\sigma$ & fixed number of width steps & polynomial\\
$1/\beta,1/\zeta,1/\gamma_1$ & sweep bands & polynomial bit length\\
$D,G,D_f,D_w$ & logarithms of sweep scales, $s,1/a$ & polynomial\\
$U,F,C_0,C_*,1/\omega$ & fixed powers of polynomial bounds & polynomial\\
$M_s,H/\gamma_1$ & sweep scales & polynomial bit length\\
\bottomrule
\end{tabular}
\end{center}

\step{Parameter sizes}
The first height list has fixed length. Thus $p,J$ and $N$ are polynomial in $k$. The list of lift scales has fixed length and its minimum is a constant multiple of $1/N$. Even a direct scan of all cells at all scales takes at most $10^6 N\sum_{j=0}^{D_1-1}2^j<10^6 N2^{D_1}$ cell visits. For each of these we may scan the complete list of boxes, which is at most singly exponential in a polynomial in $k$ times a polynomial in $L$. Section~\ref{r:implicitlift} avoids the full scan. In either implementation $1/\alpha_0$ is polynomial. Each width step computes $s,1/\upsilon,s',P,1/\lambda_*,K^+,1/\sigma$ by fixed polynomial bounds in $k$ and the current reciprocal scale. The numbers $d_1,d_2$ in the dyadic searches are constants, since only critical items are counted in $B_{\rm v}$. To make the dependence explicit, let $s_{\rm next}=\lceil1/\sigma\rceil$. Since $1/a=10^{15}k$ and $J=O(p)$,
\begin{align*}
 s'&=O\big(k^{40}(p+1)^{40}(s+1)^{40}\big),\\
 K^+&=O(P)=O\big(k(p+1)^3s'\big),\\
 s_{\rm next}&=O\big(k(p+1)s'K^+\big)
 =O\big(k^{82}(p+1)^{84}(s+1)^{80}\big).
\end{align*}
All constants here are independent of the input, including $k$. The number of compositions in the width list is the absolute constant $D_0$. All resulting reciprocal scales are polynomial. The additional sweep band can be much smaller, but $\log(1/\beta)$, $\log(1/\zeta)$ and $\log(1/\gamma_1)$ are polynomial. The number of types, $U$ and every fixed power of $U$ are polynomial as well. These statements permit extremely large absolute degrees.

\step{Search size}
Orientation enumeration concerns at most $1/\omega+J^2C_*$ computed labels, up to the extra known short treatment decisions on large-area items. Known lists, regional indices, nonmicroscopic labels and row box prescriptions are determined by sorting and thresholds or by polynomial-length guesses. A weak endpoint order on $q$ named endpoints is encoded by $q$ ranks in $\{1,\ldots,q\}$. The rare counts take polynomially many bits. The logarithmic dependence on $n$ in the dyadic total guesses is absorbed by the estimate of Section~\ref{r:orient}. For clarity, let $b$ be a polynomial bound in $k$ on the number of dyadic guesses. Their joint contribution is at most
\[
 [C(1+\log U+\log(n+1))]^b
 \le [2C(1+\log U)]^b(1+(b+1)^b(n+1))
\]
for an absolute $C$, by the logarithm estimate above. The polynomial dependence on $n$ here has exponent one. The number of horizontal sign vectors and the sweep work per vector are singly exponential by Section~\ref{r:states}. No step enumerates the locations of all sweep objects simultaneously. The selection in Lemma~\ref{r:protect} needs only a polynomial-size LP. Even after multiplication these bounds give $2^{k^{O(1)}}L^{O(1)}$.

\step{Arithmetic}
There are $O(1+k\log(n+1))$ trials, since the ratio of the two bounds is at most $n$. Trial powers have bit length linear in the exponent times the bit length of the base. Input sums may use the product of the original denominators, whose bit length is at most their combined lengths. Class boundaries and grid comparisons use only polynomially many arithmetic steps on lengths of polynomial bit size in $L$ and the parameters. Sign vectors may give exponentially many inequalities, but the total binary LP length per branch is at most $2^{k^{O(1)}}L^{O(1)}$. Rational linear programming is polynomial in this length~\cite{schrijver}. Each optimum fixed in the vertex procedure is a coordinate of a vertex of the original bounded assignment polytope. Clearing denominators and applying the determinant bound to a basis gives polynomial bit length in that original system. Sorting, adding rational lengths, choosing midpoints, scanning lift rows, comparing projections to the sloping boundaries and sorting the two lists in a band all use polynomial time in the branch length. Coordinate sums in recovery may be formed over the product of the denominators of the LP solution and the original dimensions, with the additional fixed grid factors. This proves the claimed bit-complexity bound.
\end{proof}

\subsection*{Specialization to prescribed orientations}
With one admissible orientation per label the only possible uncertainty about a tall item is its destination. All groups with two critical options disappear, as do the mixed removals. In particular $E_{\rm exc}=0$, $G_0=U^{12}$ and, whenever a repair is required, $M=M_0$. The marked totals are computed from the input choices, and the change in microscopic supply is zero. Splits between a short type and a permitted removal can still occur if these variables are retained. The bound for short splits therefore remains in force. Alternatively, for prescribed orientations make the two prefix removals deterministically as in Section~\ref{r:sweep}. Each surviving short item then has only its usual destination type. In either version the first known list and the second lists still serve different purposes. The first provides the movable block, while the others eliminate protected deficits. The geometric proof is unchanged.

\subsection{The structural theorem with the improved running time}\label{r:faststructure}
The faster algorithm can also be used to obtain the row, stack, and shelf structure of Theorem~\ref{structure}. In the next result we write $a_0=1/(100k)$ to distinguish the height threshold in that theorem from the smaller internal parameter $a$ of Part~\ref{part:fast}.

\begin{theorem}[Number of containers for the faster construction]\label{r:structure}
For any rational feasible trial height $T>0$, given the instance but not a packing at height $T$, the algorithm of Part~\ref{part:fast} constructs a packing of height at most $(3/2+6a_0)T$ in at most $2^{k^{O(1)}}$ pairwise interior-disjoint containers. Each container is a row, a stack or an NFDH packing, and every item of chosen height at least $a_0T$ belongs to a row. Its running time is $2^{k^{O(1)}}(L+\operatorname{bits}(T))^{O(1)}$.
\end{theorem}
\begin{proof}
Run the second algorithm at the supplied height without the outer search. Its witness and reconstruction proofs apply. The normalized height is at most $3/2+32a$, and $32a=32\cdot10^{-15}/k<6a_0$. Thus the height has the required bound. The search and arithmetic bounds in Section~\ref{r:time} hold with the binary encoding length of $T$ included in the input.

\step{Number of initial reservations}
Let $Q=H/\gamma_1$ be the number of sweep intervals. At any horizontal level in the interior of a sweep interval, at most $s'$ sweep objects are active. Each sweep object has positive height which is an integer multiple of $\gamma_1$. Charge it to its first sweep interval. The number of all sweep objects is therefore at most $Qs'$. There are at most $(J+1)K$ vertical boxes and $J(K+s+1)$ outside free boxes. Thus the total number $B_0$ of reservations before the repair is bounded by
\[
 B_0\le (J+1)K+Qs'+J(K+s+1)\le 2^{k^{O(1)}}.
\]
A larger wide object is a single-item container, a wide stack holds its items in a stack, and a larger fine slot holds its items in a row. A smaller fine slot and an outside free box use NFDH. Vertical boxes hold rows. Empty containers are discarded. Whenever a box is moved with its contents, its relative internal placement does not change; it is counted only once. In particular putting several such boxes in a stack or repacking them by shelves does not require counting their contents as additional new containers.

\step{Changes to the rows}
The only boxes into which incompatible tall items are inserted are the donor and the receivers, or the donor and the exchanged lane. For a transfer, split each receiver between its compatible items and its block items. The latter are in a row aligned at the receiver's bottom, and the extension required above them is free by Section~\ref{r:finish}. The corresponding bounding rectangles of the two rows have disjoint horizontal interiors. Split the donor into the consecutive row portions needed before and after lowering its first part. This gives at most three rows for the donor. For an exchange the exchanged lane is split into the remaining low items and the new block, both aligned at the lane bottom, and the donor is split at the two endpoints of the old block. Again there are at most three rows in the donor. All splitting is at whole-item boundaries or after removal of all items crossing a cleared strip, so no rectangle is cut. These operations create at most $2K+3$ new containers.

The low items above the lowered part, or above the layout in the direct case, have a common bottom and form one row. The tested items of the stacking test have a common top and are sorted by nonincreasing rounded height. At any one rounded height they are consecutive in this order, and their bottoms coincide when heights are rounded. Thus each group of the same rounded height is a row, giving at most $J$ such rows. After shrinking to true heights the bottoms remain fixed. The remaining low items are packed into the elementary gap intervals by the same cumulative-width rule, giving at most $100K$ rows. Each of these rows lies in its own reserved gap, disjoint from the other containers.

\step{The reserves}
In the large lift the area reserve is a collection of middle-half cells of a common width $\ell/2$. There are at most $1/\ell_{D_1-1}$ such cells, a polynomial in $k$ with a large absolute coefficient. Each used reserve rectangle is one NFDH container. In the small lift or direct case there is one reserve rectangle. For the height reserve, keep intact the sweep objects removed from the selected donor run by Lemma~\ref{r:run}. These objects were among the original sweep reservations already counted in $B_0$. Stack all other (individual) reserve items in a single stack. Changing the order of these boxes and individual items within the height reserve does not change its total height. The local repacking in the lift or the small-lift bands moves original boxes without splitting their contents, so those original boxes have already been counted in $B_0$.

These counts give a number of containers bounded by $B_0+102K+J+5+1/\ell_{D_1-1}$, which is at most $2^{k^{O(1)}}$. Each container so obtained is contained in the disjoint regions proved feasible during the repair.

\step{Ensuring that all sufficiently high items are in rows}
A stack or an NFDH container might contain an item of true normalized height at least $a_0$. We now refine only these containers, without moving items. Each such container has height at most $3/2+32a<2$.

In a stack, let $t$ be the number of items of height at least $a_0$. The sum of their heights is at least $ta_0$ and at most two, so $t\le 2/a_0$. Use a one-item row for each of these $t$ items; the intervening consecutive groups of smaller items remain stacks. This creates at most $2t+1$ containers. In an NFDH container every shelf containing an item of height at least $a_0$ has shelf height at least $a_0$. The shelves whose starting items have height at least $a_0$ form an initial segment because the list is sorted by nonincreasing height. There are at most $2/a_0$ such shelves. Make each of them a separate row. All the remaining shelves use only items of height less than $a_0$ and form one NFDH container: restarting NFDH with their remaining sorted list at the bottom of the first remaining shelf gives exactly the same packing. Thus this refinement creates at most $2/a_0+1$ containers per NFDH container. In both cases the new containers are subsets of the old container, and their interiors are disjoint. Rows need no refinement. Multiplication of the previous container count by $4/a_0+1$ preserves the bound $2^{k^{O(1)}}$.

The whole construction uses only the saved coordinates, lists and boxes. It can perform the refinement while writing the output and hence retains the time bound. Scaling back to physical dimensions proves the theorem.
\end{proof}

\section{Conclusion}
We have described two constructions with the same absolute approximation ratio $3/2+\eps$, for prescribed orientations, optional quarter turns, and mixtures of the two. The first construction proves the structural result of Theorem~\ref{structure}; Theorem~\ref{r:structure} gives the same structure with the improved running time and an explicit singly exponential bound on the number of containers. Its geometric repair is explained separately from the additional parameter choices, and the examples in Section~\ref{examples} and Appendix~\ref{realbranches} illustrate the transfer and the exchange. The second construction uses the same basic alternatives but adds a fixed-area reserve and a dynamic program for short items. The parameter estimates in Section~\ref{r:time} give the improved bound $2^{k^{O(1)}}L^{O(1)}$. Together with the known lower bound recalled in Theorem~\ref{hard}, our algorithms match the polynomial-time approximation threshold up to $\eps$, unless $\mathrm{P}=\mathrm{NP}$.

Several questions remain. Can the degree of the polynomial in the exponent be made small? Can the selection of horizontal endpoint orders be avoided, at least for prescribed orientations? Can we obtain an exact absolute factor $3/2$ in polynomial time? In addition it would be interesting to obtain the fixed-area construction with much simpler absolute constants. The present constants serve to establish the form of the running time, not practical performance.

\section*{Funding}
Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) under project number \href{https://gepris.dfg.de/project/453769249}{453769249}, \emph{Fine-grained complexity and algorithms for scheduling and packing} (JA 612/25-2).

\section*{AI Use}
After many unsuccessful attempts with ChatGPT Astra 6.1 and 6.2, we finally obtained the absolute $(3/2+\eps)$-approximation algorithm for two-dimensional strip packing using ChatGPT Astra 6.3. Initially, we obtained the structural results and an algorithm with a weaker running-time bound. After asking for an improvement in the running time, we obtained a faster algorithm for two-dimensional strip packing without rotations. Finally, drawing on our previous techniques for strip packing with rotations by Jansen and van Stee~\cite{stee}, we extended the faster algorithm to the general case allowing rotations. 
Earlier versions were also examined using Claude and DeepReview, and the combined manuscript was subsequently examined using Gemini. 

\appendix
\clearpage
\section{Realizing both repairs with the algorithm's thresholds}\label{realbranches}
Figures~\ref{fig:transfer} and~\ref{fig:exchange} used a small number of visibly wide items to show the two moves. We now make those widths as small as the proof requires. Work in normalized units $W=T=1$. Fix $k\ge1$ and the first scale pair $\delta=a$, $\alpha=1/2$. Then $p=10000k^2$, since $1/(a\delta)=10000k^2$ and $10000k^2/(200k)=50k$ is an integer. Also $pm=5000k^2+100k$ is integral. Thus $.4,.5,.6,1$ are all grid points. These examples have only fixed orientations, no short items and area one. A packing of height one is optimal in both.

\step{Choosing the counts}
For a desired number $N$ of fixed low items, compute $K=A_0(1+N)$ and $P=(2K+1)16K^2$. Choose an odd integer
\[
 n_\ell>\max\{5,\, 2PK+1,\,2/\lambda_{\min}\},\qquad s_\ell=(n_\ell-1)/2.
\]
The bound $\lambda_{\min}$ was computed without knowing the items. In each family the narrow low widths sum to one at their height and every one is at most $1/n_\ell<\lambda_{\min}$. None passes the first individual test. Since their class total $q_i^0$ is one, they also satisfy $w\le\lambda_{\min}\le\rho q_i^0$. They therefore use ordinary lanes. This verifies the stated count $N$ once the remaining low items are specified.

\step{The branch corresponding to the first drawing}
Take $N=0$ and use $n_\ell$ tall and $n_\ell$ low items, each of width $w=1/n_\ell$, with heights $.6$ and $.4$ respectively. Two complete rows give an optimum. Try two tall row boxes of width $1/2$ below two low lanes of width $1/2$ with the same boundary. Include a full-width empty cap of height $2a$. Prescribe the first $PK$ tall items to the left row box, possible since $PK\le s_\ell$. Every class total is correct and the lane width constraints force the shared boundary to be $1/2$. The separation optimum is $\Delta$, because vertical grid levels are included and every distinct horizontal separation is at least $\Delta$. The item choices are unique.

Each box receives $s_\ell$ items of total width $s_\ell w=1/2-w/2$. One item of each height is left over. In Lemma~\ref{donor} use the first run in the left row box. It is free of interior endpoints. Break width ties to leave its first $16K^2-8K$ items first. Then
\[
 M=w,\qquad R=(16K^2-8K)w,\qquad b_2=b=4Kw .
\]
The low leftover fits on the first part. Append the remaining tall item to the right row box. We have $u=-w/2$, $S_0=0$ and $t=(4K+1/2)w>b$. The resulting widths are $(s_\ell-4K)w$ and $(s_\ell+1+4K)w$, summing to one. The stack starts at $H+.1$, contains the cap and then the left low lane, and ends at $H+.1+2a+.4=1.5+4a$. Thus the use of the middle part persists for arbitrarily narrow items.

\clearpage
\step{The branch corresponding to the second drawing}
Take $N=1$ and choose $n_\ell$ by the new bound with $K=2A_0$. Let
\[
 Q=(32K^2+1)n_\ell,\qquad v=\frac1{2Q},\qquad w=\frac1{2n_\ell}.
\]
Thus $Q$ is odd and $w=(32K^2+1)v$. Use the following items.
\begin{center}
\begin{tabular}{lccc}
\toprule
Group & Count & Width & Height\\\midrule
Tall & $Q$ & $v$ & $.6$\\
Fixed low & $1$ & $1/2$ & $.4$\\
Narrow low & $2n_\ell-1$ & $w$ & $.5$\\
Half-width low & $2$ & $w/2$ & $.5$\\\bottomrule
\end{tabular}
\end{center}
The fixed low item exceeds $\lambda$ since $\lambda\le c_0/K<1/2$. The two narrow groups have total width $(2n_\ell-1)w+2(w/2)=1$. This verifies $N=1$. For an optimum, put the tall items in the left half below the fixed low item. In the right half put $n_\ell$ ordinary widths in the bottom row and the remaining $n_\ell-1$ ordinary widths and two half-widths in the top row. Each row there has width $n_\ell w=1/2$.

Try the quarter-width row boxes and lanes from the second picture and include the empty cap. The fixed low item is above the two tall row boxes. Prescribe the first $PK$ tall items to the leftmost row box. All width equations and prescriptions hold, since $(Q-1)/2\ge PK$. Use five distinct horizontal coordinates, ordered from the left wall to the right wall with the indicated ties between box sides. The search enumerates the order and ties only. To obtain these exact coordinates one may break ties among maximum-$\xi$ solutions by maximizing the minimum horizontal separation. Indeed the primary optimum is $\Delta$ as before. The four horizontal differences sum to one, so their minimum is at most $1/4$. The proposed layout attains $1/4$, forcing equality in all four. This optional tie break is one further linear program.

Each tall row box takes $(Q-1)/2$ items and one tall item is left. For the lanes use $s_\ell$ widths $w$, then one width $w/2$, then all remaining widths $w$, then the last half-width. The first lane fills exactly since $(s_\ell+1/2)w=1/4$. Each of the next three takes $s_\ell$ full widths. There are $(2n_\ell-1)-4s_\ell=1$ full width and one half-width left. In the leftmost row box the first eligible run has $R=(16K^2-8K)v<w$ and $b=4Kv<w/2$. Thus the first tested leftover has $r=w$. Only the cap contributes, and $2a+.5>2a+.4=C$. The first lane overlaps the donor in height. Clearing its rightmost width $b$ removes the entire last half-width. The transferred block fits, the remaining tall item fits into width $b$, and the two leftovers and removed item have total width $2w$. They fit above the donor outside the block by the gap rule. More directly, the interval from the end of the run to $1/4$ has length $1/4-16K^2v>2w$ since $16K^2v<w/2$ and $n_\ell>5$. All final occupied tops are at most $1.5$.

These examples exhibit successful branches at the supplied optimum. The outer search only needs a trial at or just above it. It need not encounter these particular branches.

\clearpage

\clearpage
\section{Counterexamples to weaker geometric hypotheses}\label{app:counterexamples}
The following small examples test individual implications. They also explain why the hypotheses in the structural proof have been stated explicitly.

\step{Width alone cannot cover several slack targets}
Take two positive slack targets of width $.003$ each and a proposed block consisting of one item of width $.012$. The block has twice the required total width. Sending the item to either row box leaves the other slack target positive. This is why the donor proof bounds the number of pieces consumed in one case and the overshoot per slack target in the other.

\step{The donor cannot always shrink by exactly $b$}
In the numerical calculation after~\eqref{map}, the two other row boxes require increases $.02$ and $.03$. Shrinking by only $.04$ gives total final width $1-.04+.02+.03=1.01$. This is an actual obstruction to that proposed transfer. The signed calculation~\eqref{balance} removes $.05$.

\clearpage\step{A lane near the wall may be useless}
Let $H=1.02$, $r=.001$ and take $D=[.2,.7]\times[0,.6]$. A box $[0,.9996]\times[.6,.7]$ spans the donor and contributes $.1$ to $U(r)$. A lane $[.9997,1]\times[.6,1]$ has height $.4$. Although $.1+.4>1.02-.6$, the lane has no common interior level with $D$. It misses the wide box horizontally. The margin estimate rules out having to rely on such lanes.

\step{Equality in the stacking test is safe}
Let $D=[0,.5]\times[0,.6]$, $L'=[0,.5]\times[.6,1]$ and put a full-width box from $1$ to $1.02$. Then $U(r)+.4=.02+.4=C$. The two rows just touch. There is no common interior level, and the stack fits exactly. Calling equality a failure would make the overlap inference invalid.

\step{A numerical check with unused capacity}
Suppose the total unused width is $.06$, the new tall items have total width $.04$, and the donor initially has $.03$ unused. Append $.01$ to the donor and $.03$ to the only other row box. Thus $u=.01-.03=-.02$ and $S_0=.06-.04=.02$. A transferred block of width $.08$ increases the other row box by exactly $.08$, because the appends have already filled its $.03$ slack. The formula gives
\[
 t=.08-(-.02)-.02=.08.
\]
The donor loses $.08$ of capacity, while its load ends $.10$ below the old capacity. It retains $.02$ unused, exactly $S_0$. Omitting $S_0$ would move the boundary by $.10$ and fail to preserve the total width when the other row box grows by $.08$. This calculation illustrates the balance equation alone.

\end{document}